\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm,headheight=14pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,microtype,enumitem,xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\definecolor{navy}{HTML}{153D5B}
\definecolor{sea}{HTML}{00655B}
\definecolor{gold}{HTML}{985009}
\usepackage[colorlinks,linkcolor=navy,citecolor=sea,urlcolor=navy,
 pdfauthor={Klaus Jansen, Kiel University},
 pdftitle={An improved algorithm for scheduling unit jobs with precedence constraints on a fixed number of machines}]{hyperref}
\setlist{itemsep=3pt,topsep=5pt}
\setlist[itemize]{label=$\bullet$}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\dotu}{\mathbin{\dot\cup}}

\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{doi:#1}}}

\newcommand{\step}[1]{\smallskip\noindent\textit{#1.}\enspace}
\author{Klaus Jansen, Kiel University, Germany}
\makeatletter
\newcommand{\printauthor}{\@author}
\makeatother
\allowdisplaybreaks

\begin{document}
\begin{center}
{\Large\bfseries 
An improved algorithm for scheduling unit jobs with precedence constraints on a fixed number of machines
\par}
\medskip
{\large\printauthor\par}
\smallskip
\href{mailto:kj@informatik.uni-kiel.de}{kj@informatik.uni-kiel.de}
\end{center}
\begin{abstract}
We consider the problem of scheduling $n$ jobs of unit processing time
on $m$ identical parallel machines so as to minimize the makespan,
subject to arbitrary precedence constraints.
Using the 2026 rectangular matrix multiplication bounds of
Uzna\'nski and of Amanov, van den Berg and Zuiddam, we give, for
every fixed integer $m\ge3$ and every fixed $\epsilon>0$, a
deterministic algorithm that constructs an optimum schedule in time
$O(|I|)+O_{m,\epsilon}(n^{8m-6-\sigma_m+\epsilon})$, where $|I|$ is the
binary input length, with $\sigma_3=17/40$ and $\sigma_m=1/2$
for $m\ge4$. In particular, for three machines the running
time is $O(|I|)+O_\epsilon(n^{17.575+\epsilon})$. This reduces the
previous quadratic dependence of the exponent on $m$ to a linear
dependence.
Without using fast matrix multiplication,
we obtain a combinatorial algorithm in time
$O(|I|)+O_m(n^{9m-5}\log(n))$. With published rectangular bounds from
SODA 2024 and 2025, the same accelerated algorithm yields
$O(|I|)+O_\epsilon(n^{17.962+\epsilon})$ for three machines and
$O(|I|)+O_\epsilon(n^{25.98+\epsilon})$ for four machines.
The dynamic program divides a schedule into intervals using individual
time slots. An exchange argument bounds the number of job indices needed
to describe an interval, even when the direction of time changes. We evaluate the resulting dynamic program
by Boolean matrix products. Two additional structural arguments
reduce the number of descriptions: merging consecutive intervals
in one direction and describing predecessors using a few successors
of the next slot in the other direction. The analysis groups
matrix products by the sizes of their inputs, rank thresholds
and intervals on chains of the precedence order.
\end{abstract}

\section{Introduction}

Suppose that we are given a set $J_0$ of $n$ jobs and $m$ identical
parallel machines, given by an instance $I$ of binary input
length $|I|$. Each job requires one unit of processing time on
one machine and has to be processed without interruption. Between
the jobs we have precedence constraints given by a directed acyclic
graph. An arc $(i,j)$ means that job $i$ has to be completed before
job $j$ can start. The problem is to find starting times and an
assignment of the jobs to the machines such that all precedence
constraints are satisfied, no two jobs overlap on the same machine
and the completion time of the last job is as small as possible.
This problem is denoted by $P_m\mid{\rm prec},p_j=1\mid C_{\max}$.

Let us first consider a simple dynamic program for this problem.
For a set $M$ of jobs still to be scheduled we can try all subsets
of at most $m$ available jobs for the next time slot. A job in $M$
is available if it has no predecessor in $M$. Although we have only
$O_m(n^m)$ choices for the next slot, the number of different sets
$M$ can be exponential in $n$. For example, if the jobs are pairwise
independent, every subset can occur as the set of remaining jobs.
Consequently, a bound on the number of choices for one slot alone
does not give a polynomial running time.

\paragraph{Previous results.}
For one machine we can process the jobs in any topological order.
For two machines Fujii, Kasami and Ninomiya~\cite{fkn,fknerr}
and Coffman and Graham~\cite{cg} gave polynomial time algorithms.
If the number of machines is part of the input, the decision problem
is NP-complete even for unit processing times~\cite{ullman}.
For many years the complexity for a fixed number of machines
$m\ge3$ was open. We refer to Lenstra and Rinnooy Kan~\cite{lrk}
for an early discussion of the complexity of scheduling under
precedence constraints.

For the same problem, approximation algorithms with a performance
guarantee arbitrarily close to one were obtained using linear
programming hierarchies and combinatorial techniques.
For example, Garg~\cite{garg} gave a quasipolynomial time
approximation scheme for a fixed number of machines, and
Li~\cite{li} gave a combinatorial algorithm.
For the exact problem, Nederlof, Swennenhuis and
W\k{e}grzycki~\cite{nsw} obtained a running time of
$(1+n/m)^{O(\sqrt{nm})}$, which is subexponential for $m=o(n)$.

The recent preprint of OpenAI~\cite{openai} gives a deterministic
polynomial-time algorithm for three machines, with running time
$O(|I|^{150020})$ on a multitape Turing machine. The exponent in
its analysis is large because the dynamic program enumerates
Boolean formulas of bounded size, with a large bound on the
number of leaves.

Jansen~\cite{jansen} extended polynomial-time solvability to every
fixed number $m\ge3$ of machines, with running time
\[
 O(|I|)+m^{O(m^2)}n^{6m^2+13m+1}\log(n)
\]
on a word RAM. The second version of~\cite{jansen} also gives a direct
multitape Turing machine implementation with running time
$O(|I|)+m^{O(m^2)}n^{6m^2+13m+1}\log^2(n)$.
These constructions use special slots of a schedule to distinguish
the jobs already processed from those to be processed later. In
the construction of~\cite{jansen}, the description of a subproblem
may involve several earlier slots; the number of job indices used
in the description is quadratic in $m$.

An unpublished manuscript of Jansen, Ohnesorge, and
Wambsganz~\cite{lower} studies conditional lower bounds for the same
scheduling problem.

\paragraph{Results.}
Let $n\ge2$ (the smaller instances are trivial), and assume that the jobs
and arcs are listed explicitly using binary job indices.
Throughout, $\log$ denotes the base-two logarithm and $\ln$ the
natural logarithm. We count elementary operations on a word RAM
with $O(\log(n))$-bit words (the number of machines is fixed), sufficient for job indices
and for addresses of the polynomial-size tables. The notation
$O_m$ and $O_{m,\epsilon}$ allows the hidden constants to depend on
the indicated fixed parameters. The parameter $\epsilon$ is used only
in the running-time analysis and not in the objective value.
Put $k_\epsilon=\max\{1,\lceil1/\epsilon\rceil\}$ and define
$\sigma_3=17/40$ and $\sigma_m=1/2$ for $m\ge4$. A computable, though not closed-form, function $f(m,k_\epsilon)$ is specified in
Section~\ref{sec:parameter-dependence}.

\begin{theorem}\label{thm:main}
For every fixed integer $m\ge3$ and every fixed $\epsilon>0$,
using the rectangular matrix multiplication bounds in~\cite{uzn,abz},
there is a deterministic algorithm for $P_m\mid{\rm prec},p_j=1\mid C_{\max}$
which constructs an optimum schedule in time
\[
              O(|I|)+O\bigl(f(m,k_\epsilon)n^{8m-6-\sigma_m+\epsilon}\bigr).
\]
\end{theorem}

\begin{theorem}[Direct combinatorial algorithm]\label{thm:direct}
For each fixed $m\ge3$, an optimum schedule can be constructed without
fast matrix multiplication in time $O(|I|)+O_m(n^{9m-5}\log(n))$.
\end{theorem}
\begin{theorem}[Using published rectangular matrix multiplication bounds]\label{thm:published}
Let $m\ge3$ be fixed and let $\epsilon>0$. Using the published
rectangular matrix multiplication bounds of~\cite{oldmm,adw}, an
optimum schedule can be constructed in time
\[
 O(|I|)+O\bigl(f_{\rm pub}(m,k_\epsilon)n^{d_m+\epsilon}\bigr),\qquad
 d_m=\begin{cases}
 17.962 & m=3,\\
 25.98 & m=4,\\
 8m-6+0.086m-0.2175 & m\ge5.
 \end{cases}
\]
All decimals in the statement are exact rational numbers. The computable function $f_{\rm pub}$ is specified in Section~\ref{sec:parameter-dependence}.
\end{theorem}
Theorem~\ref{thm:direct} uses only the structural proof in Part~I.
In particular the existence of a linear exponent does not depend on
recent results about matrix multiplication. The improvement to the
exponent in Theorem~\ref{thm:main}, including the intermediate bound
$8m-6$, uses the rectangular bound in~\cite{uzn,abz}. These are 2026
preprints. Theorem~\ref{thm:published} uses instead the SODA 2024 and SODA
2025 rectangular bounds. Its proof is given after the analysis of
the accelerated algorithm.
The $\epsilon$ in Theorem~\ref{thm:main} pays for exponent rounding,
logarithmic factors and arithmetic; it does not permit any error in
makespan. Space, measured in RAM words, is bounded by the stated time
bound in each theorem (see the respective implementations).

For three machines we obtain exponent $17.575+\epsilon$, for example
$17.585$ with $\epsilon=1/100$. For four and five machines the
corresponding exponents are $25.5+\epsilon$ and $33.5+\epsilon$. No restriction on the precedence order
is needed. Table~\ref{tab:comparison} compares the new bound with the
previous algorithms.

\begin{table}[ht]
\centering
\caption{Comparison of known running-time bounds for constructing
an optimum schedule. The parameters $n$ and $|I|$ denote the number
of jobs and the binary input length, respectively.}\label{tab:comparison}
\small
\begin{tabular}{@{}lcccc@{}}
\toprule
Word RAM: exponents of $n$ & $m=3$ & $m=4$ & $m=5$ & any fixed $m\ge3$\\
\midrule
Jansen~\cite{jansen} & $94$ & $149$ & $216$ & $6m^2+13m+1$\\
Theorem~\ref{thm:direct} & $22$ & $31$ & $40$ & $9m-5$\\
Theorem~\ref{thm:published} & $17.962+\epsilon$ & $25.98+\epsilon$ & $34.2125+\epsilon$ & $d_m+\epsilon$\\
Theorem~\ref{thm:main} & $17.575+\epsilon$ & $25.5+\epsilon$ & $33.5+\epsilon$ & $8m-6-\sigma_m+\epsilon$\\
\bottomrule
\end{tabular}

\vspace{2pt}
{\footnotesize The first two rows include a factor $\log(n)$; all rows have an additional $O(|I|)$ term. The new bound holds for every fixed
$\epsilon>0$.}

\medskip
\begin{tabular}{@{}lll@{}}
\toprule
Multitape Turing machine & Machines & Running time\\
\midrule
OpenAI~\cite{openai} & $3$ & $O(|I|^{150020})$\\
Jansen~\cite{jansen} (v2) & $3$ & $O(|I|)+O(n^{94}\log^2(n))$\\
\bottomrule
\end{tabular}
\end{table}

The two parts of Table~\ref{tab:comparison} use different models of
computation and, in part, different size measures. The word-RAM
exponent of the new algorithm should therefore be compared directly
with the word-RAM exponent of~\cite{jansen}, rather than with
the multitape exponents of~\cite{openai}.

\paragraph{Methods.}
For a trial makespan $T$, add $mT-n$ isolated jobs if $mT\ge n$.
Thus every feasible schedule can be assumed to have exactly $m$
jobs in each time slot. We fix a topological ordering of the padded
instance. Suppose that we want to describe all jobs scheduled strictly
between two slots $a$ and $b$. Every job succeeding a job of $a$ and
preceding a job of $b$ belongs to the interval. The difficulty is
to decide which jobs incomparable with the boundary jobs also belong
to the interval.

We describe the required intervals by two boundary slots, a threshold
in the topological ordering, a successor-closed set and a
predecessor-closed set. Each real boundary slot has a specified
subset of $m-1$ jobs, called its support. For the two closed sets,
the construction in this paper uses at most $6(m-1)-1$ further
job indices. The exchange argument ensures that when we change
the direction of time, the descriptions do not accumulate job
indices from preceding recursive steps. The number of indices for a description is
therefore at most
\[
       2m+1+6(m-1)-1=8m-6 .
\]
Here the extra index denotes the threshold. In particular, the
number of descriptions is polynomial for fixed $m$. Our goal is
not merely to enumerate all these descriptions, but to show
that a smaller collection of joins suffices. The two sides of a
separating slot have different types of descriptions and require
different arguments to achieve this reduction.

The dynamic program uses two rules. The first selects a separating
slot $v$ within an interval. The second combines smaller intervals
on each side of $v$, inserting an individual slot between them.
To prove completeness we choose a schedule by several lexicographic
priorities, first at the separating slot and subsequently while
processing the two sides. The priorities are used only to prove
that a successful choice occurs among the enumerated descriptions;
the algorithm never searches through the set of feasible schedules.

The number of possible separating slots is $O_m(n^m)$, so an
evaluation that tries every slot independently for every description
would lose the improvement in the number of indices. Instead we
factor the two rules into Boolean matrix products. Their rows
and columns refer to different descriptions, and the common index
is a slot. We evaluate these products in increasing order of the
sizes of the subproblems, using the rectangular matrix multiplication
bound of Amanov, van den Berg and Zuiddam~\cite[Theorem~1.2]{abz},
following Uzna\'nski~\cite{uzn}. In one direction, we merge consecutive intervals whenever the
intermediate boundary supplies no necessary precedence information.
In the other direction, a low-rank successor of a boundary job
may determine which jobs precede the boundary. If suitable
successors are unavailable, the possible boundary slots can be
listed more economically. For the remaining cases, we partition
the precedence order into long chains and a remainder, and group
consecutive positions on the chains into products of intervals.
This allows many matrix products to share the same successor
information. For three machines we also group the exceptional slots
with two low jobs by their unique high job, so that a rank test
restricts one entire outer list at once. Separate frequency thresholds
for one and two low jobs balance this cost with the cost of the
remaining products. The analysis proves that the cost of constructing
the lists, as well as that of evaluating the products, meets
the new time bound.

Concerning the arithmetic subroutine, Uzna\'nski~\cite{uzn} extended
the recent polynomial-multiplication approach to rectangular
products, and Amanov, van den Berg and Zuiddam~\cite{abz} proved
the bound used here over every field. The latter also established
a limitation of these degeneration techniques. Our running-time analysis requires only the upper bound and does not rely on claims of matching lower bounds. Shpilka~\cite{shpilka} gave an explicit
algorithm for square products with exponent $9/4+\epsilon$ and
an explicit bound on its base size; Lee~\cite{lee} established
quadratic bilinear rank for certain thin rectangular products.
These results concern matrix multiplication, not the structural
scheduling problem studied here.

We test deadlines by binary search. At every successful table entry
we record a decomposition that permits us to construct a schedule.
From the smallest feasible deadline we recover an optimum schedule
and delete the added jobs.

\paragraph{Organization of the paper.}
Section~\ref{sec:setup} gives the algorithm and a small example,
and proves soundness of the two rules.
Sections~\ref{sec:invariant}--\ref{sec:closure} establish the basic
structural properties and completeness. Section~\ref{sec:change}
proves the additional reductions of the descriptions.
Sections~\ref{sec:fast}--\ref{sec:private} give the implementation,
including the evaluation order and the full running-time analysis.
Section~\ref{sec:parameter-dependence} makes the parameter dependence
explicit.
Sections~\ref{sec:arithappendix} and~\ref{sec:checks} contain the numerical
checks, computational experiments and notation summary. Section~\ref{sec:conclusion}
concludes with open problems.

\part*{Part I. A direct polynomial-time algorithm}
\section{Algorithm and notation}\label{sec:setup}

For a fixed trial makespan $T$ we either construct a schedule
of length at most $T$ or prove that none exists. The following
preprocessing reduces this to deciding whether the padded job
set can be partitioned into full slots in a precedence-respecting order.

\paragraph{Reduction to full slots.}
It is sufficient to consider schedules with integer starting times.
To see this, take any feasible schedule and add an arc between
consecutive jobs on each machine. Each of the original and added
arcs requires the starting time to increase by at least one.
Consequently the augmented graph is acyclic. Assign to each job
the length (number of arcs) of a longest directed path ending at that
job. These integer starting times satisfy all original and added
constraints and are no larger than their counterparts in the given
schedule. Thus they do not increase the makespan.
A full slot is an antichain of $m$ jobs. A full schedule is an
ordered partition into full slots respecting all precedences strictly.
Add $mT-n$ isolated
jobs for a trial deadline $T$ in $[\lceil n/m\rceil,n]$. There are now
$N=mT$ jobs in $J$. A schedule meeting $T$ fills all slots after
inserting the isolated jobs into its vacancies. Conversely deleting
those jobs gives a schedule of the input meeting $T$. \paragraph{Precedence notation.}
We take the transitive closure of the input graph once and write
$x\prec y$ if there is a directed path of positive length from $x$
to $y$. When restricting to a subset of jobs, we retain this relation,
even if the intermediate jobs of a path have been removed.
For a set $C$ write $P_C,D_C$ for its strict predecessors
and successors, respectively. Write $\widehat P_C=P_C\cup C$
and $\widehat D_C=D_C\cup C$.
An ideal (predecessor-closed set) contains all predecessors of
each of its members; an upset (successor-closed set) contains all
successors of each of its members.
Here $P_C=\{x:\exists y\in C,\ x\prec y\}$ and
$D_C=\{x:\exists y\in C,\ y\prec x\}$, with $\prec$ denoting strict
precedence. We omit braces around singleton subscripts.
\paragraph{Topological ranks and boundaries.}
Fix a bijective topological rank $\rho:J\to\{1,\ldots,N\}$ and put $R_h=\{x:\rho(x)\ge h\}$.
A job is high at $h$ if in $R_h$, and low otherwise. On reversal
replace $\rho$ by $N+1-\rho$ and $h$ by $N+2-h$.
A job \emph{reaches} a slot if it strictly precedes a member of it.
It \emph{descends from} a slot if it strictly succeeds a member of it.
A job is scheduled \emph{through} a slot if its time is at most that
of the slot (including the slot). This last term refers to time, not
precedence. Two jobs in different time slots may be incomparable. A support of a real
slot omits exactly one of its $m$ jobs. Use two
formal slots before and after the entire schedule. At a formal left
end set $D_A=D_a=J$ and $\widehat P_a=\varnothing$, and at a
formal right end set $P_B=P_b=J$ and $\widehat D_b=\varnothing$.
A formal slot has no members and all requirements on its members
are void. Thresholds range from $1$ to $N+1$.

For example, if the only precedence relations are $1\prec 3$ and
$2\prec 3$, then $P_{\{3\}}=\{1,2\}$, $D_{\{1\}}=\{3\}$ and
$\widehat D_{\{1\}}=\{1,3\}$. A topological rank is just the position
of a job in a fixed topological ordering; it is not the time at
which the job is scheduled. An ideal may contain many incomparable
jobs. In particular, we will not enumerate all ideals of the input
precedence order.

\subsection{Lists of sets}
Our objective is to enumerate a polynomial number of job sets that
suffice for an exact dynamic program. The main difficulty is not
testing whether a particular slot can be used, but describing the
jobs that remain on either side of that slot. To this end we use
unions, intersections and differences of predecessor and successor
sets of small sets of jobs. The particular families below are
chosen so that the structural proof in Sections~\ref{sec:invariant}--\ref{sec:closure}
can reuse them after reversing time.

Put $w=m-1$. We enumerate two families of pairs $(F,K)$,
where $F$ is an ideal and $K=F\cap\widehat D_M$ for a set of
generators $M$. The letters $A,B,C,E,M$ within the following
table stand for auxiliary subsets of jobs; they are independent
of the supports of the boundary slots used in a particular join.
\[
\begin{array}{c|l|l|l}
 & F & \text{sizes} & |M| \\ \hline
\mathrm I & P_C\cup(P_B\setminus\widehat D_E)
 & |B|\le w,\ |C|+|E|\le w & \le1 \\
\mathrm {II} & P_C\cup(P_B\setminus D_A)
 & |A|,|B|,|C|\le w & \le m-|C|
\end{array}
\]
Allow $P_B=J$ and $D_A=J$ for formal ends, with the corresponding
closed sets of predecessors of the left end and successors of the right
end empty. An empty generator set otherwise gives the empty set. In the first line we subtract $\widehat D_E=D_E\cup E$, not just
$D_E$: the jobs of $E$ themselves must also be excluded. To motivate
the generators, imagine splitting at a slot $v$ whose jobs belong to
two parts $X,Y$. In class I, $C$ consists of the jobs of $v$ reached
by earlier $X$ jobs, $E$ excludes unwanted jobs of $v\cap Y$ and their
successors, and $M$ retains the one surviving job of $v\cap Y$ in $K$.
The right support $B$ accounts for the $Y$ jobs. In the other direction
(class II), the supports $A,B$ distinguish the two parts, $C$ retains
jobs of the separating slot that earlier jobs reach, and $M$ describes
the remaining jobs at and after it. Section~\ref{sec:invariant} proves
these assertions; the algorithm enumerates the sets without knowing $v$.
In either line of the table, $F$ is an ideal: $P_C$ and $P_B$
are ideals, and deleting an upset from an ideal again gives an ideal.
Also $F\setminus K=F\setminus\widehat D_M$ is an ideal. We call the
jobs in $A,B,C,E,M$ generators, meaning only that the indicated
precedence sets are obtained from them. The set $K$ will account for
jobs in $F$ at and beyond the last slot of a segment; these jobs do
not belong to the segment being scheduled.

For the upset family of class I take the second family of ideals
in the opposite direction. For class II take the first. In that
opposite direction enumerate only
\begin{equation}\label{eq:reduced}
 F\setminus\widehat D_{C'}\quad (|C'|\le w-1),\qquad F\setminus K .
\end{equation}
The respective numbers of distinct upsets are $O_m(N^{4w-1})$ and $O_m(N^{3w-1})$, since
$3w+1\le4w-1$ and $2w+1\le3w-1$. To see the counts, class II ideals use up to $3w$ generators,
and class I ideals use up to $2w$. Deleting the cones of $C'$
adds at most $w-1$ generators. In the $F\setminus K$ option
the class II bound uses $|C|+|M|\le m$, and class I uses
$|M|\le1$. These lists need no threshold.

The ideals $V$ for Rule 1 are all the $F$ of the indicated class,
ignoring $K$. In particular both ideal families and both upset
families contain $J$. In class II take $P_B=J$ and
an empty ordinary $A$.

For later reference the following table records the bounds for
the numbers of descriptions (duplicate descriptions are harmless):
\[
\begin{array}{c|cc}
 & \text{ideals }V=F & \text{upsets }Q\\ \hline
\mathrm I & O_m(N^{2w}) & O_m(N^{4w-1})\\
\mathrm {II} & O_m(N^{3w}) & O_m(N^{3w-1})
\end{array}
\]
The number of pairs $(F,K)$ is counted separately when we analyze
Rule~2. It is important that the lists are constructed from the input
precedence relation alone; they do not require a feasible schedule.

\subsection{Two rules for joining schedules}
A full schedule will be divided at a central slot by Rule 1.
Rule 2 will assemble each side from smaller intervals, called
gaps, separated by individual slots. The two sides can be
assembled in opposite time directions. Each join will therefore
be described in the direction in which its inputs are concatenated.

We first describe the full set of possible joins. The fast
implementation will generate only a sufficient subset.
For each job set $W$ generated by the rules, a Boolean table entry
$\operatorname{Full}(W)$ indicates whether we have found a full
schedule for the precedence order restricted to $W$. Initially
only $\operatorname{Full}(\varnothing)$ is true. We use \emph{identification by job set}: entries for the same set of jobs
are identified, even when their descriptions differ. This is crucial in
Section~\ref{sec:change}, where a shorter description is substituted for
an original one without changing the table entry.
\paragraph{Rule 1: split an interval at one slot.}
Use slots $a,b$ with supports $A,B$, an upset $Q$,
an ideal $V$ of the same class as $Q$, and threshold $t$.
The parameters used in generating $Q,V$ are independent of the
two supports. Put
\[
 H'=(Q\cap R_t)\setminus\widehat P_a,\quad
 L'=(V\setminus R_t)\setminus\widehat D_b,\quad
 U=D_A\cup H',\quad Z=P_B\cup L'.
\]
The intersection $U\cap Z$ has three possibly nonempty terms:
$D_A\cap P_B$, $H'\cap P_B$, and $L'\cap D_A$.
The fourth term $H'\cap L'$ is empty because a job cannot have rank
both at least $t$ and below $t$. We require the first term to be
covered by the other two. Thus use $W=U\cap Z$ only if
$W=(H'\cap P_B)\mathbin{\dot\cup}(L'\cap D_A)$.
For class I the enumeration direction is called primary time.
For class II reverse the roles of the ends and the time direction
before the split, interchanging $U,Z$ and the boundary labels
$(a,A),(b,B)$ and transforming the threshold. In primary time let
$Y=W\cap P_B$, $X=W\setminus Y$. For each possible full antichain
$v\subseteq W$ put $\Lambda=v\cap Y$, $\Xi=v\cap X$. Join schedules for
\[
 (Y\setminus\widehat D_\Lambda)\cup(X\cap P_\Xi)
 \quad\text{and}\quad
 (X\setminus\widehat P_\Xi)\cup(Y\cap D_\Lambda)
\]
with slot $v$ between them.

The two input sets, in the order displayed, will be denoted by
$S_v$ and $E_v$. Rule~1 reads their entries and, if both are
true, sets $\operatorname{Full}(W)$ to true, storing the two inputs
and the slot $v$ for reconstruction. The set $Y$ consists of the
jobs of $W$ preceding the right support. The purpose of the split
is to schedule the jobs of $Y$ as early as possible and the jobs
of $X$ as late as possible, subject to precedence. The structural
proof will establish that at least one separating slot permits
exactly this split.

\paragraph{Rule 2: insert one slot between two intervals.}
Choose a class, an upset $Q$ and a pair $(F,K)$
from that class, and threshold $h$. For each description of the
first position $p$ write
\[
 T_h(p)=F\cap\big[(U_p\setminus R_h)\cup
 ((Q\cap R_h)\setminus\widehat P_p)\big].
\]
Here $U_p=D_p$ at an internal slot and $U_p=D_A$ at the exterior
slot with support $A$. Include also shorter rows,
which use $U_p=D_{A'}$ for $|A'|\le w$ or $U_p=J$ and replace
$\widehat P_p$ by $\varnothing$.
For a full slot $q\subseteq F$, use $U_q=D_q$ and require
$q\cup T_h(q)\subseteq T_h(p)$ and $K\subseteq T_h(q)$.
Then join schedules for
$T_h(p)\setminus(q\cup T_h(q))$ and $T_h(q)\setminus K$ with $q$
between them to obtain a schedule for $T_h(p)\setminus K$.

The formula has two clauses. Among the low jobs in $F$, keep
those descending from the specified support (or full slot). Among
the high jobs in $F\cap Q$, keep precisely those outside the closed
predecessor set of $p$. In the witness schedule these two clauses
select exactly the future jobs of $F$. Thus $T_h(p)$ is the set of
jobs still to be considered after a position $p$; it includes $K$, which is excluded from the
output. If a valid join is found, the first input
$G=T_h(p)\setminus(q\cup T_h(q))$ is followed by $q$ and the remaining
input $T_h(q)\setminus K$. Figure~\ref{fig:decomposition} shows both
rules schematically.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\foreach \x/\lab in {0/{$a$},9/{$b$}} {
\draw[fill=gray!15] (\x,0) rectangle +(0.6,.7);
\node at (\x+.3,.35) {\lab};
}
\draw[fill=navy!8] (.65,0) rectangle (4.15,.7);
\node at (2.4,.35) {$S_v$};
\draw[fill=sea!15] (4.2,0) rectangle (5.4,.7);
\node at (4.8,.35) {$v$};
\draw[fill=navy!8] (5.45,0) rectangle (8.95,.7);
\node at (7.2,.35) {$E_v$};
\node[anchor=east] at (-.2,.35) {Rule 1};
\draw[fill=gray!15] (0,-1.3) rectangle +(.6,.7);
\node at (.3,-.95) {$p$};
\draw[fill=navy!8] (.65,-1.3) rectangle (3.4,-.6);
\node at (2,-.95) {$G$};
\draw[fill=sea!15] (3.45,-1.3) rectangle (4.45,-.6);
\node at (3.95,-.95) {$q$};
\draw[fill=navy!8] (4.5,-1.3) rectangle (7.65,-.6);
\node at (6.075,-.95) {$T_h(q)\setminus K$};
\draw[dashed,fill=gray!10] (7.7,-1.3) rectangle (9.6,-.6);
\node at (8.65,-.95) {$K$};
\node[anchor=east] at (-.2,-.95) {Rule 2};
\end{tikzpicture}
\caption{The two rules. The shaded input intervals must already be
known to have full schedules. The separating slot is inserted
between them. The dashed set $K$ is not part of the output. The
diagram depicts the order of the sets, not their cardinalities.}
\label{fig:decomposition}
\end{figure}

\paragraph{Direct dynamic program.}
Both joins have output size equal to the sum of the two input sizes
plus $m$. In particular both inputs have strictly smaller cardinality
than the output. The following simple algorithm explains the
evaluation order, before introducing the faster implementation.
\begin{enumerate}
\item Generate all descriptions in both rules, in both directions
of the precedence order. For Rule~1 try all full slots $v$; for
Rule~2 try all full slots $q$. Discard joins failing the stated set
tests. Group the remaining joins by output size.
\item Initialize $\operatorname{Full}(\varnothing)$ to true. For
$s=m,2m,\ldots,N$, inspect all joins with output size $s$. If
both input entries of a join are true, set its output entry to true
and save this join. All entries not set to true remain false.
\item Accept if and only if $\operatorname{Full}(J)$ is true.
Recover the schedule in the original time direction using
Lemma~\ref{lem:reconstruction} below. For a reversed-time join,
interchange its two recursively recovered input schedules; do not
reverse the slots inside those schedules.
\end{enumerate}
Any input of size not divisible by $m$ has value false.
The direct evaluation is polynomial for fixed $m$, but it is not the
implementation attaining the stated running time. In particular,
the explicit enumeration of all slot choices for each output
description will be replaced by Boolean matrix multiplication.
The proof of completeness is independent of this implementation.

\paragraph{Pseudocode.}
The following listing specifies the unrestricted algorithm. A join
is a record $(W,L,v,R,d')$, where $L,R$ are the two input sets, $v$ is
the inserted slot, and $d'$ indicates the direction of their concatenation.
For both rules the recorded sets are translated to the original job names.
\begin{center}
\begin{minipage}{0.96\linewidth}\small
\hrule\smallskip
\textbf{Algorithm 1: Direct decision at deadline $T$}\par
\textbf{Input:} Precedence DAG, $m,T$. \textbf{Output:} A schedule or infeasible.
\begin{enumerate}[label=\arabic*., nosep,leftmargin=2em]
\item If $mT<n$, return infeasible. Pad, compute transitive closure and ranks.
\item For each direction and class, generate the listed $Q,V,(F,K)$.
\item For each Rule-1 choice of $a,A,b,B,t,Q,V$:
  \begin{enumerate}[label=(\alph*),nosep]
  \item Compute $H',L',U,Z,W$. If the set equality fails, continue.
  \item For each full antichain $v\subseteq W$, compute $S_v,E_v$ in primary time.
  \item Store the join if both input sizes are divisible by $m$.
  \end{enumerate}
\item For each Rule-2 choice of $p,h,F,K,Q$:
  \begin{enumerate}[label=(\alph*),nosep]
  \item Compute $T_h(p)$, including the permitted shorter rows.
  \item For each full antichain $q\subseteq F$, compute $T_h(q)$.
  \item If both inclusions hold, store the two inputs and output if their sizes are divisible by $m$.
  \end{enumerate}
\item Set $\operatorname{Full}(\varnothing)=1$. For $s=m,2m,\ldots,N$, traverse the stored joins of size $s$; if both inputs are true, set the output true and retain the first successful join.
\item If $\operatorname{Full}(J)=0$, return infeasible. Otherwise apply Lemma~\ref{lem:reconstruction} and delete isolated padding jobs.
\end{enumerate}
\smallskip\hrule
\end{minipage}
\end{center}
The two loops may generate duplicate joins. This is harmless; it is
not necessary to test whether two descriptions are equal before
constructing the sets in the record. The time bound of this listing is
proved after completeness.

\begin{lemma}[Reconstruction in original time]\label{lem:reconstruction}
If $\operatorname{Full}(W)$ is true, the stored successful joins
recover a full schedule of $W$ in the original precedence order.
\end{lemma}
\begin{proof}
We show by induction over $|W|$ that a routine
$\operatorname{Recover}(W)$ always returns a feasible list of slots
in \emph{original} time. For $W=\varnothing$, it returns the empty list.
For a nonempty true entry read the stored join $(W,L,v,R,d')$.
Both $L$ and $R$ have fewer jobs than $W$. Therefore the two recursive
calls return feasible original-time schedules $\pi_L$ and $\pi_R$.
If $d'$ is the original direction, return $\pi_L\circ(v)\circ\pi_R$,
where $\circ$ means concatenation. If $d'$ is the reversed direction,
return $\pi_R\circ(v)\circ\pi_L$ instead. Indeed in reversed time the
valid order of the three sets is $L,v,R$; the order of the sets in
original time must therefore be $R,v,L$. The soundness proof of the
join ensures that all arcs between the three sets respect this order.
All arcs within $L$ and within $R$ are respected by the two inductively
obtained schedules; their internal slot orders are left unchanged.
Finally the three sets partition $W$ into disjoint sets, and $v$ is
an antichain of size $m$. Thus every job is scheduled once and all
precedences are satisfied. This completes the induction.
\end{proof}
The direction recorded for a Rule-1 join is its primary direction,
not necessarily the direction in which the interval was described.
For Rule 2 the recorded direction is its local direction. In particular,
a recursive call never needs to know the direction in which its own
job set was first discovered. This is precisely why identification
by job set is safe.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.35cm,y=.75cm]
\node[anchor=east,font=\small] at (-.15,1.35){stored join (reverse)};
\foreach \x/\lab/\shade in {0/$L$/navy!12,1/$v$/sea!20,2/$R$/gold!18}{\draw[fill=\shade] (\x,1) rectangle +(.95,.65);\node at (\x+.475,1.325){\lab};}
\node[anchor=east,font=\small] at (-.15,.325){correct output};
\foreach \x/\lab/\shade in {0/$r_1$/gold!18,1/$v$/sea!20,2/$a_1$/navy!12,3/$a_2$/navy!12}{\draw[fill=\shade] (\x,0) rectangle +(.95,.65);\node at (\x+.475,.325){\lab};}
\draw[->,thick] (2.8,-.13)--(3.15,-.13);
\node[font=\scriptsize] at (3,-.48){internal order retained};
\end{tikzpicture}
\caption{Reconstruction of a reversed-time join when the original-time
schedule of $L$ consists of slots $a_1,a_2$, and the original-time
schedule of $R$ consists of $r_1$. Only the order of the two
subintervals changes. Reversing all four slots would place $a_2$
before $a_1$ and could violate a precedence.}
\label{fig:reconstruct}
\end{figure}

\subsection{An example on three machines}\label{sec:example}
Let $m=3$ and let the job set consist of three groups
$L_1=\{1,2,3\}$, $L_2=\{4,5,6\}$ and $L_3=\{7,8,9\}$.
Every job in $L_1$ precedes every job in $L_2$, and every job in
$L_2$ precedes every job in $L_3$; there are no other arcs.
The transitive closure also makes every job in $L_1$ a
predecessor of every job in $L_3$. Use the job indices as
topological ranks.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.35cm,y=.72cm,>=Stealth]
\foreach \col/\lab in {0/1,1/2,2/3} {
  \node[font=\small] at (\col,3.8) {Slot \lab};
  \foreach \row in {0,1,2} {
    \pgfmathtruncatemacro{\j}{3*\col+\row+1}
    \node[draw,rounded corners=2pt,minimum width=8mm,minimum height=5mm,
      fill=navy!8] (j\j) at (\col,2.7-\row) {$\j$};
  }
}
\foreach \i in {1,2,3} {\foreach \j in {4,5,6} {
  \draw[->,gray!70,thin] (j\i.east)--(j\j.west);
}}
\foreach \i in {4,5,6} {\foreach \j in {7,8,9} {
  \draw[->,gray!70,thin] (j\i.east)--(j\j.west);
}}
\end{tikzpicture}
\caption{A feasible schedule consisting of three full slots.
The arrows show the arcs of the input precedence graph.}
\label{fig:example}
\end{figure}

For $T=3$, no padding is necessary. For Rule~1 at the root, take class I,
formal boundary slots, $Q=V=J$ and $t=1$. Then $W=Y=J$ and
$X=\varnothing$. The choice $v=L_2$ gives $\Lambda=L_2$ and
$\Xi=\varnothing$. The first input is $S_v=L_1$ and the second is
$E_v=L_3$. For $L_1$, take a formal left boundary, right boundary $L_2$
with support $\{4,5\}$, $Q=V=J$ and threshold $1$. For $L_3$,
take left boundary $L_2$ with support $\{4,5\}$, a formal right
boundary, $Q=V=J$ and threshold $10$. In each case Rule~1 can
use the three jobs of the interval as the separating slot and
two empty input sets. Thus the
root entry becomes true once the two entries of size three
are true.

To illustrate Rule~2 independently, take $F=Q=J$, $K=\varnothing$,
$h=1$, $p=L_1$ and $q=L_2$. We have
$T_h(p)=L_2\cup L_3$ and $T_h(q)=L_3$.
The first input $G$ is empty and the second is $L_3$.
Inserting $q$ yields the schedule $(L_2,L_3)$ for $T_h(p)$.
Alternatively use $q=L_3$ and the same $p,F,Q,h,K$. Then
$T_h(q)=\varnothing$, $G=L_2$, and Rule~2 obtains the same
entry by joining a nonempty first interval and an empty second one.
The existence of a full schedule for the input sets, not equality
of their descriptions, is what the dynamic program tests.
In this example every arrow crosses slots from left to right.
The general soundness proof below establishes the same property
for every accepted join, even when the data do not come from a
schedule of the entire job set. The example illustrates valid
choices of the rules, not necessarily the particular choices
used in the completeness proof.

\paragraph{A split with both $X$ and $Y$ nonempty.}
Consider a second instance on three machines with the feasible
sequence of slots
$(\{1,2,3\},\{4,5,6\},\{7,8,9\},\{10,11,12\},\{13,14,15\})$.
There are arcs from job 1 to every job with index from 4 to 12,
the path $4\prec7\prec10\prec13$, and the arcs $5\prec13$
and $6\prec8$. These are all the arcs (with the path specified by
its three consecutive arcs). Use the first and last slots as
boundaries $a,b$ with supports $A=\{1,2\}$ and $B=\{13,14\}$.
Take $Q=V=J$ and $t=16$. Then $H'=\varnothing$,
$L'=J\setminus b$, $W=\{4,\ldots,12\}$,
$Y=\{4,5,7,10\}$ and $X=\{6,8,9,11,12\}$.
Choosing $v=\{7,8,9\}$ gives $\Lambda=\{7\}$ and $\Xi=\{8,9\}$.
\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.65cm,y=.62cm,>=Stealth]
\foreach \col/\lab in {0/$a$,1/left,2/$v$,3/right,4/$b$}{\node at (\col,4.0){\lab};}
\foreach \col in {0,1,2,3,4}{\foreach \r in {0,1,2}{
 \pgfmathtruncatemacro{\j}{3*\col+\r+1}
 \def\shade{gray!12}\ifnum\j>3\ifnum\j<13\def\shade{sea!15}\fi\fi
 \foreach \y in {4,5,7,10}{\ifnum\j=\y\xdef\shade{navy!16}\fi}
 \node[draw,fill=\shade,minimum width=8mm,minimum height=5mm] (n\j) at (\col,3-\r){\j};}}
\foreach \i/\j in {4/7,7/10,10/13,5/13,6/8}{\draw[->,thick,gray!85] (n\i.east)--(n\j.west);}
\draw[->,gray,dashed] (n1.north east) to[bend left=22] node[above,font=\scriptsize]{1 precedes all jobs 4--12} (n10.north west);
\node[font=\scriptsize] at (1,.15){blue: $Y$};\node[font=\scriptsize] at (3,.15){green: $X$};
\end{tikzpicture}
\caption{The 15-job example: boundary slots are gray; blue jobs belong
to $Y$ and green jobs to $X$. The dashed arrow summarizes the nine
arcs from job 1; the solid arrows are the other input arcs.}
\label{fig:mixedexample}
\end{figure}

The first input of Rule~1 consists of the jobs $4,5$ of $Y$
not in $\widehat D_7$ and job $6$ of $X$ in $P_{\{8,9\}}$.
The second input consists of jobs $11,12$ of $X$ not in
$\widehat P_{\{8,9\}}$ and job $10$ of $Y$ in $D_7$.
Thus the two inputs are exactly $\{4,5,6\}$ and $\{10,11,12\}$.
The slot $v$ separates not only the two sides of the schedule but
also the portions of $X$ and $Y$ that occur on those sides.
This is the case addressed by the separator lemma below.

\subsection{Soundness of the rules}
Both rules are used in each direction of time. A schedule for a set
in one direction gives a schedule in the other by reversing the slots.
In particular we can identify all entries with equal sets of jobs.
Only sizes divisible by $m$ can be feasible.

It suffices to show that in each join no precedence relation
points from a later part to an earlier part. Equivalently, the first
part must be predecessor-closed within the output, and all
predecessors of the inserted slot must lie in the first part.

\begin{lemma}[Soundness of Rule 1]\label{lem:sound1}
If the Rule-1 set test holds and both input sets have feasible full
schedules, their concatenation with the separating antichain is a
feasible full schedule of $W$.
\end{lemma}
\begin{proof}
For Rule 1, $Y$ is an ideal within $W$, because $Y=W\cap P_B$
and $P_B$ is an ideal. Write $S_v,E_v$ for
the displayed inputs, in order. The three sets $S_v,v,E_v$
partition $W$ by splitting $Y$ at $\Lambda$ and $X$ at $\Xi$.
Every predecessor of $v$ within $W$ belongs to $S_v$. Such a
predecessor in $Y$ cannot be in $\widehat D_\Lambda$ by the
antichain property, and one in $X$ must reach $\Xi$.
Predecessors of $Y\setminus\widehat D_\Lambda$ within $W$
stay there, and predecessors of $X\cap P_\Xi$ reach $v$.
Thus $S_v$ is an ideal in $W$ and the concatenation is feasible.
In summary, (i) $S_v,v,E_v$ partition $W$, (ii) $S_v$ is an ideal
of $W$, and (iii) every predecessor of $v$ within $W$ is in $S_v$.
These three statements imply that no precedence is violated across
the parts, while each input schedule respects all precedences inside it.
\end{proof}
\begin{lemma}[Soundness of Rule 2]\label{lem:sound2}
If the Rule-2 inclusion tests hold and both input sets have feasible
full schedules, their concatenation with $q$ is a feasible full
schedule of $T_h(p)\setminus K$.
\end{lemma}
\begin{proof}
For Rule 2 put $G=T_h(p)\setminus(q\cup T_h(q))$. The partition
is disjoint since $T_h(q)$ misses $q$ and contains $K$.
No member of $T_h(q)$ precedes $q$. A successor of $q$ in $T_h(p)$
would be in $T_h(q)$, by the low clause if low and by the high
clause otherwise, since it cannot reach $q$. In the high case, a preceding member of $q$ has smaller rank,
but need not itself be high: we already know the successor belongs
to $Q$ from its membership in $T_h(p)$. Hence no successor of $q$
is in $G$.
If $y\in T_h(q)$ precedes $x\in G$, then low $y$ makes $x$ a
successor of $q$. High $y$ makes $x$ high and outside
$\widehat P_q$, hence in $T_h(q)$. Both alternatives are impossible.
Consequently $G,q,T_h(q)\setminus K$ partition the output,
no member of the last part precedes either earlier part, and no member
of $q$ precedes a job of $G$. This proves soundness even for descriptions
unrelated to any schedule of the entire instance.
\end{proof}
\begin{lemma}[Sound extensions]\label{lem:extensions}
Rule~1 is sound with an arbitrary ideal $V$ and shortened boundary
lists, provided its original intersection test holds. Rule~2 is sound
with any row set whose high members lie in $F\cap Q$ and whose low
members lie in $F$, provided its two original inclusions hold and its
common-slot tail is unchanged.
\end{lemma}
\begin{proof}
For Rule~1, the proof just given is still valid if we use any ideal $V$ and discard
some members of a boundary slot or its support, while keeping
the test defining $W$ and interpreting all set expressions using
the remaining members. Indeed its proof needs only the ideal
property of $Y=W\cap P_B$ within $W$ and the antichain property
of $v$. In Rule~2 we may use a different description of $T_h(p)$
provided all its high jobs belong to $F\cap Q$ and all its low
jobs belong to $F$. We retain the two inclusions in Rule~2 and
the definition of $T_h(q)$ without change. These assumptions
are exactly the properties of $T_h(p)$ used in the proof:
for example any high successor of a job of $q$ lying in $T_h(p)$
must belong to $F\cap Q$, regardless of the description used for
$T_h(p)$. Therefore the extended rules are sound as well.
\end{proof}
Section~\ref{sec:change} will specify the particular extensions
that we actually enumerate; we do not enumerate arbitrary ideals.

\subsection{Exchange of two jobs}\label{sec:exchange}
We will repeatedly use the following elementary observation.
It is useful because all slots are full, so moving a single job
would otherwise leave a vacancy.

\begin{lemma}\label{lem:exchange}
In a feasible full schedule let $x$ be in slot $r$ and $y$ in slot
$s$, where $r$ is strictly before $s$. Suppose all predecessors of
$y$ occur strictly before $r$ and all successors of $x$ occur
strictly after $s$. Exchanging $x$ and $y$ gives another feasible
full schedule.
\end{lemma}
\begin{proof}
The moved job $y$ still follows all its predecessors and, since it
moves earlier, still precedes every successor. The moved job $x$
still follows its predecessors and by assumption still precedes all
its successors. The assumptions imply that $x,y$ are incomparable:
$x\prec y$ would contradict the first assumption, and $y\prec x$
would contradict feasibility before the exchange. Every relation
not involving $x$ or $y$ is unchanged. The two slots still contain
$m$ jobs, so the resulting schedule is full.
\end{proof}
We will use this lemma also after feasible rearrangements of a
subinterval. Such a rearrangement cannot violate a precedence
relation between a job of the interval and a job outside it, since
their relative order is maintained.

\section{Descriptions of schedule intervals}\label{sec:invariant}
The preceding rules can only produce feasible schedules. We must
now establish the converse: whenever there is a feasible full
schedule, at least one sequence of the enumerated joins certifies it.
A proof for all feasible intervals, without restrictions on their
descriptions, would require exponentially many sets. Instead we
specify a condition that is sufficiently strong to permit the two
rules and sufficiently weak to hold at the root and all recursively
constructed subproblems.

Consider a full schedule, with an interval $W=(a,b)$ strictly
between its two boundaries. An interval denotes its set of jobs. Its boundary slots
may be formal. We will prove by induction that every interval with
an admissible description can be certified by the dynamic program. Choose a class, data of Rule 1 and a direction.
We call the description admissible if it meets the conditions
below. Recall that high means rank at least $t$, and low means
rank less than $t$ in the given direction. The conditions on the
given direction are:
\begin{enumerate}[label=(\roman*)]
\item Every high job in $W$ belongs to $Q$ and reaches a job of $B$ (or the formal right end);
every low job in $W$ belongs to $V$ and descends from $A$.
\item Every member of $Q\cap R_t$ scheduled at or before $a$
belongs to $\widehat P_a$.
\item Every low member of $V$ scheduled at or after $b$ belongs
to $\widehat D_b$.
\end{enumerate}
The first condition includes all interval jobs in the two
contributions of Rule~1. The next two exclude jobs outside the
interval. The remaining conditions concern the boundary slots. In the given
direction define $Q_t=Q\cap R_t$. Let $\mathcal S(W)$ denote the set
of all feasible full schedules of the jobs of $W$, with the ambient
schedule outside $W$ fixed. For $S\in\mathcal S(W)$, write
$\operatorname{swap}_S(x,y)$ for the schedule obtained by exchanging
$x$ and $y$ (without any other changes).
\begin{enumerate}[label=(\roman*),start=4]
\item If $a\cap Q_t\ne\varnothing$, then $a\setminus A$ consists of
      the maximum-rank job in $a\cap Q_t$.
\item For every $S\in\mathcal S(W)$, every $x\in a\cap Q_t$, and every
      $y\in W\setminus D_A$ with $\rho(y)<\rho(x)$, the schedule
      $\operatorname{swap}_S(x,y)$ is infeasible.
\item There is an upset $Q^{\rm rev}$ from the opposite class of
      \eqref{eq:reduced}, in reversed time. In the original coordinates,
      $(Q^{\rm rev}\setminus R_t)\setminus\widehat D_b=L'$.
      It contains all old low jobs of $W$ and satisfies (ii), (iv), and
      (v) in reversed time at the left boundary $b$, with support $B$.
\end{enumerate}
These last two boundary requirements are universal over all possible
rearrangements, not merely the schedule in which the interval was
first discovered. This distinction is essential: in the tracing
argument a new schedule of the interval is chosen before an exchange
with its boundary is ruled out.
Every rearrangement here means replacing the interval by
a feasible full schedule of its jobs. All outside jobs stay fixed,
and all relations crossing the ends retain their order. The
conditions are invariant under replacement, since the exchange
condition quantifies over every replacement. The root takes class I,
formal ends, $Q=V=J$, opposite upset $J$ and threshold $1$.

\paragraph{Recovering the interval.}
The invariant implies the equality tested by Rule 1. No job through
$a$ can be in $U$, by the through-boundary condition and the
definition of $D_A$. No job at or after $b$ can be in $Z$.
Conversely a high job of $W$ belongs to $H'\cap P_B$, and a low
one to $L'\cap D_A$. Both terms are contained in $U\cap Z$.
On reversing the order we interchange high and low, rename
$(a,A)$ and $(b,B)$, and use the specified opposite upset.
Its left set is the old $Z$ by the equality required of that upset.
Thus, in primary time, high jobs reach $B$ and low jobs descend from
$A$ in either class. When working from the opposite end we again
rename the ends and reverse ranks. We use only the left data in
each direction. The first side always uses a class I upset and
the second a class II upset.

\paragraph{Dictionary for reversal.}
The following table gives the substitutions used throughout the proof.
The primes in the right column denote the coordinates after reversal,
not new jobs. The object $Q^{\rm rev}$ is supplied by (vi).
\begin{center}\small
\begin{tabular}{@{}ll@{}}\toprule
Original & Reversed\\\midrule
$x\prec y$ & $y\prec' x$\\
$P_C,\ \widehat P_C$ & $D'_C,\ \widehat D'_C$\\
$D_C,\ \widehat D_C$ & $P'_C,\ \widehat P'_C$\\
$(a,A),(b,B)$ & $(b,B),(a,A)$\\
$\rho,t$ & $\rho'=N+1-\rho,\ t'=N+2-t$\\
$\rho<t,\ \rho\ge t$ & $\rho'\ge t',\ \rho'<t'$\\
ideal, upset & upset, ideal\\
class I, class II & class II, class I\\
$U,Z$ & $Z,U$\\
primary $Y=W\cap P_B$ & $W\cap D'_{A'}$ where $A'=B$\\
primary $X=W\setminus Y$ & $W\setminus D'_{A'}$\\
$F,K$ on a side & new local ideal and its excluded future set\\\bottomrule
\end{tabular}
\end{center}
The last row is not a set equality between the two side descriptions.
The sets $F,K$ are constructed afresh on each side. In particular
an ideal $F$ of the first side is an upset in reversed coordinates,
but is not the ideal constructed on the second side. For the threshold
identity, $\rho(x)<t$ is equivalent to $N+1-\rho(x)\ge N+2-t$,
using integrality of ranks. This explains the offset of two.

\subsection{A separating slot}
Assume $W$ nonempty. Use primary time and normalize its schedule
by minimizing lexicographically the concatenated sorted slots,
giving priority to $Y$ over $X$ and then to smaller rank within
each part. Formally, for a feasible schedule $S$ of $W$, a slot $v$ is a
\emph{separator} if both conditions hold:
\[
 X\cap\{j:S(j)<S(v)\}\subseteq P_v,\qquad
 Y\cap\{j:S(j)>S(v)\}\subseteq D_v .
\]
Here $S(j)$ is the position of job $j$, and $S(v)$ the position of
slot $v$. The first condition covers earlier $X$ jobs; the second
covers later $Y$ jobs.
Since $Y$ is an ideal in $W$, these relations use $\Xi$ and
$\Lambda$, respectively. Consequently $S_v,E_v$ are exactly the
two sides of this schedule. Call a separator \emph{eligible} if there are $u,z\in v$ such that
$P_u\cap X=\varnothing$ and
$Y\cap\{j:S(j)>S(v)\}\subseteq D_{v\setminus\{z\}}$. The two
members need not coincide.

Why do we need eligibility in addition to the separator property?
We shall use the jobs of $v$ to construct the next ideal $F$.
Eligibility allows us to omit at least one job of $v$ from the
generating sets without losing the coverage of the jobs on the
appropriate side. The saving of one generator in each of these
constructions is needed for the eventual linear exponent.

The chosen lexicographic order compares slots from left to right.
Within a slot order jobs by the pair (membership in $X$, rank),
with the membership indicator equal to zero on $Y$. Thus changing
an earlier slot by replacing an $X$ job by a $Y$ job, or replacing
a job by a smaller-rank job of the same part, strictly improves
the order, regardless of changes at later slots.

\begin{lemma}\label{lem:separator}
An eligible separator exists. At the earliest such $v$, if there is a high job among the jobs of
$W$ scheduled at or before $v$, the maximum rank among those jobs
occurs in $v\cap Y$.
\end{lemma}
\begin{proof}
When $Y$ is empty use the first slot. Otherwise start at any slot
$r$ meeting $Y$ from which all later $Y$ jobs descend even after
one deletion. The last slot meeting $Y$ is a possible start.
A member of $r\cap Y$ has no predecessor in $X$. If an earlier
$X$ job fails to reach $r$, take a latest such job $z$ at $s$.
It has no successor through $r$: a successor in $r$ would mean
that $z$ reaches $r$, and a successor before $r$ would lie in $X$
(since $Y$ is an ideal) and would be a later failure in $X$.

Every $Y$ job after $s$ through $r$ descends from $s$. Indeed,
a first exception $u$ has all predecessors before $s$. A predecessor
in $s$ would make $u$ descend from $s$; an intervening predecessor
in $Y$ would either make $u$ descend from $s$ by transitivity,
or itself be an earlier exception. No intervening predecessor
can lie in $X$ because $Y$ is an ideal. Therefore
Lemma~\ref{lem:exchange} permits exchanging $u$ with $z$.
Since $u\in Y$ and $z\in X$, the exchange improves the sorted
list at $s$, a contradiction.
All later $Y$ jobs also descend from $s$: by the choice of $r$,
they descend from some member of $r$ in $Y$, and that member
descends from $s$. Moreover $z$ cannot be the member of $s$
responsible for this coverage, since $z\in X$ and $Y$ is an ideal.
The slot $s$ therefore meets $Y$ and one can delete $z$ without
losing coverage.
Restarting at $s$ retreats strictly, so there is an eligible separator
at or before any such starting slot.

Now suppose the maximum in question is high and occurs as $y$ in
$r$ strictly before the earliest eligible $v$. It belongs to $Y$ by admissibility (it is high).
Since ranks strictly increase along precedences, it cannot have a
successor through $v$. Apply the same first-exception argument
to $Y$ jobs after $r$ through $v$: a first exception $u$ has all
predecessors strictly before $r$, and its rank is smaller than
that of $y$. The exchange of Lemma~\ref{lem:exchange} would
improve the lexicographic choice. All later $Y$ jobs therefore descend from
$r\setminus\{y\}$, using coverage from $v$ for jobs beyond $v$.
Starting at $r$ contradicts the choice of $v$.
\end{proof}

\subsection{The ideal on each side}
From now on $v$ is the earliest eligible separator of the normalized primary schedule. In the local direction of a side put $W_s=(a,v)$,
where $a$ is the boundary at which the side starts. We construct
a pair $F,K$ from the corresponding list satisfying
\begin{equation}\label{eq:side}
 \{x\in F:x\text{ is strictly after }a\} =W_s\mathbin{\dot\cup}K,
 \qquad K=F\cap\widehat D_v\subseteq W .
\end{equation}
All positions refer to the ambient schedule. Here $W_s$ denotes
the interval on the side currently being treated; it does not
include the boundary slots $a,v$. The desired identity says that,
if we know $F$ and $K$, the entire side is precisely the part
of $F$ after $a$ with $K$ deleted. We use class I for the side
before $v$ and class II for the side after $v$ in reversed time.

On the first side, for nonempty $\Lambda$ choose its maximum-rank
job $x$. Take $C=\Xi$, $E=\Lambda\setminus\{x\}$,
$M=\{x\}$ and $h_*=\max(t,\rho(x))$. Earlier $X$ jobs reach
$\Xi$ and earlier $Y$ jobs survive the exclusion of
$\widehat D_E$. A member of $F$ at or beyond $v$ cannot be in $P_C$, since $C\subseteq v$.
It must therefore lie in $P_B\setminus\widehat D_E$. Such a job is
in the parent interval: it lies no earlier than $v$ and strictly
before $b$. At $v$ the jobs in $P_B$ are precisely $\Lambda$; subtracting
$E$ leaves exactly $x$. Every later survivor is in $Y$ and therefore
has a predecessor in $\Lambda$ by the separator property. It cannot
descend from a job of $E$ (it survived their exclusion). Hence it
descends from $x$. Conversely, any member of $F\cap\widehat D_x$
is at or beyond $v$. This proves that the future portion to remove
is exactly $K=F\cap\widehat D_x=F\cap\widehat D_v$, giving
\eqref{eq:side}. If $\Lambda$ is empty, omit a job without an
$X$ predecessor from $\Xi$ to obtain $C$ and take $E=M=\varnothing$,
$h_*=t$. Coverage of earlier $X$ jobs persists and no $Y$ job is
at or beyond $v$. In both cases Lemma~\ref{lem:separator} makes $W_s$ low at $h_*$.
If $h_*>t$ then all of $K$ is still high at $h_*$.

On the second side reverse time, interchanging the ends and supports
and transforming the threshold. In these coordinates, with the boundary labels renamed as in the reversal dictionary, the primary
$Y$ equals $W\cap D_A$ and the primary $X$ is contained in $P_B$
because it was low in primary time. Set $C=v\cap D_A$ and
$M=v\setminus D_A$. If $C=v$, delete the job allowed by the
second eligibility condition from $C$, keeping $M$ empty.
Each job of $W_s\cap D_A$ reaches the retained $C$. The other jobs
of $W_s$ lie in $P_B\setminus D_A$. At or beyond $v$ only members
of the latter difference can be in $F$, and they are in $W$.
They meet $v$ exactly in $M$, and beyond $v$ each descends from
$M$ by separation of earlier primary $X$ jobs. Thus
\eqref{eq:side} holds and $K$ is high at the local starting
threshold. Take $h_*=N+1$.

We analyze the sides independently from the normalized schedule.
While treating the second side we keep the primary prefix through
$v$ fixed. A replacement within a side is feasible in the ambient
schedule, since every precedence crossing a boundary retains its
time order.
The two constructions use exactly the allowed generator bounds.
For the first construction $|C|+|E|\le m-1$ and $|M|\le1$;
for the second, $|C|\le m-1$ and $|C|+|M|\le m$. The unchanged
boundary supports supply the other generators. This is the reason
for the different definitions in the two lines of the table in
Section~\ref{sec:setup}.

Our remaining goal is to represent $W_s$ by a sequence of gaps
and full slots. We will move a left boundary $p$ towards $v$,
occasionally increasing the rank threshold without moving the
boundary. A move records a gap that is admissible and hence can
be solved recursively. Raising the threshold eventually makes all
the remaining jobs low, at which point we record one final gap.

\paragraph{Current position.}
Start with $p=a,h=t$. At a position before $v$ maintain
\begin{enumerate}
\item[(H)] all jobs of $Q\cap R_h$ globally through $p$ are in
$\widehat P_p$,
\item[(L)] every low member of $F$ strictly after $p$ descends
from the chosen support of $p$,
\item[(E)] the omission and exchange conditions at $p$ for the
remaining interval $(p,v)$ at $h$.
\end{enumerate}
More explicitly, (E) requires omission of the highest member of
$p\cap Q\cap R_h$ if nonempty, and asserts for all feasible full
schedules $S$ of $(p,v)$, all $x\in p\cap Q\cap R_h$, and all
$y\in(p,v)\setminus D_{A_p}$ with $\rho(y)<\rho(x)$, that
$\operatorname{swap}_S(x,y)$ is infeasible. The remainder of the
ambient schedule is fixed for this quantification. The exterior conditions, including \eqref{eq:side}, initialize these
assertions. If $p$ has no member of $Q\cap R_h$, there is none
through $p$ by upward closure and (H). At every position
\begin{equation}\label{eq:tail}
 T_h(p)=(p,v)\mathbin{\dot\cup}K.
\end{equation}
Indeed, every job of $F$ after $p$ lies in $W_s\cup K$ by
\eqref{eq:side}. Such jobs belong to the parent interval. If
high at $h$, they were high at the starting threshold and
therefore belong to $Q$; being after $p$, they are not in
$\widehat P_p$. Conversely (H) excludes all high jobs in the
formula at or before $p$. For low jobs, (L) ensures membership
in $D_p$ (or $D_A$ at the exterior boundary); the converse
follows since successors of $p$ are strictly after it.
For internal $p$ the full slot or its support gives the same set.
We only need redundancy of the omitted member for the low coverage.
It may have low successors that are also covered by other members.

If $h=h_*$, finish with the gap $(p,v)$, which is all low.
Otherwise use the procedures below. All changes to the schedule
are confined to $(p,v)$ and leave earlier recorded gaps intact.

The next construction changes the particular witness schedule inside a side.
The later reductions in Part II may also replace parts of a witness schedule;
neither change is a computation on an unknown feasible schedule. The algorithm
does not maintain $p,h$ by finding an actual schedule. It simply
enumerates joins. The purpose of the following construction is
to exhibit among them a chain of successful joins if a feasible
schedule exists.

\section{Choosing the next position}\label{sec:move}
End with the remaining gap if it contains only low jobs.
Otherwise, as long as $h<h_*$, try to keep $p$ and its support
at threshold $h+1$. If (L) holds there, increase $h$ by one.
The other conditions persist because the high set shrinks and
any remaining maximum is the original one. On such an increase
$T_h(p)$ does not change, since the argument for \eqref{eq:tail}
applies at both thresholds. Write $A_p$ for the
current support. Call $p$ active if $p\cap Q\cap R_h\ne\varnothing$.

\paragraph{The job whose rank crosses the threshold.}
In going from $h$ to $h+1$ precisely one job changes from high to
low. No other low-coverage condition changes. Thus, when (L) fails,
the unique rank-$h$ job $j_h$ is in $F$ strictly
after $p$ and outside $D_{A_p}$. Every predecessor of $j_h$
is at or before $p$. Indeed, any later predecessor would be an
old low member of $F$ and hence a descendant of $A_p$ by (L).
If $p$ is active, even a predecessor in $p$ is impossible,
since the omitted job has rank at least $h$. At an inactive
$p$ the omitted job may precede $j_h$. No exchange with a
member of $p$ is needed in that case.

The job $j_h$ lies no later than $v$. On the second side, a
member of $K$ beyond $v$ has an earlier predecessor in $K\cap v$,
and on the first side $K$ stays high at $h_*$ whenever a search
is necessary. Put $k=h+1$.

Call jobs with rank below $k$ small, and all others
large, for this search only. Here and in the rest of the proof, \emph{old low} and \emph{old high}
mean low and high at $h$; small and large mean low and high at $k=h+1$.
Explicitly, old low means $\rho<h$, old high means $\rho\ge h$,
small means $\rho\le h$, and large means $\rho>h$. The small jobs
are exactly the old low jobs together with $j_h$; the large jobs
are exactly the old high jobs other than $j_h$. We distinguish these terms because
we must certify the next gap at threshold $h$, but continue the
construction at threshold $h+1$. An internal slot $s$ of $(p,v)$
\emph{passes} if every small job of $F$ strictly after $s$ descends
from $s$. In particular this test includes $K$.
Choose among all feasible full schedules of the fixed job set $(p,v)$,
with the ambient schedule outside it fixed. On the second side the
primary prefix through $v$ remains fixed as well. Apply the following
priorities in order: restrict to the minimizers of priority 1, then to
the maximizers of priority 2 within that set, and finally maximize
priority 3 within the remaining set.
\begin{enumerate}
\item Replace every small rank by $0$, leaving the large ranks
distinct. Minimize the concatenation of the sorted slot lists in
lexicographic order. In particular all these ties leave the large
jobs fixed in their slots.
\item Let $q$ be the first passing slot.
Use $q=v$ if none exists. Maximize the position of $q$.
\item For $q\ne v$, maximize lexicographically the decreasing list
of small ranks in $q$.
\end{enumerate}
All choices are over a finite set and are only for the proof.

There are two objectives for the new boundary $q$. First, the
high jobs in the gap must reach the right boundary. Second, the
low jobs beyond the right boundary must descend from it, so they
are excluded when the gap is described. The passing test gives
the second objective. The first is a consequence of the
lexicographic priorities, as proved next.

\paragraph{Example of the tracing step.}
The all-low interval of the 15-job example in Section~\ref{sec:example}
terminates immediately on each side. To show a nontrivial change
of threshold, consider instead twelve jobs, $m=3$, and the following
local schedule (the labels are topological ranks):
\[
 p=\{1,5,6\},\quad r=\{2,4,7\},\quad q=\{3,8,9\},\quad v=\{10,11,12\}.
\]
Take $F=Q=J$, $K=v$ and the arcs $1\prec 2,1\prec3,5\prec7,6\prec7,
7\prec8,4\prec8$. These data illustrate a local search, rather than
asserting that this schedule is the primary lexicographic minimizer.
At $h=4$ the support $\{1,5\}$ omits job 6. The old low future jobs
2 and 3 descend from job 1. Job 4 has no predecessor, so raising the
threshold to 5 would violate (L) at $p$.
\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=2.15cm,y=.62cm,>=Stealth]
\foreach \col/\lab/\jA/\jB/\jC in {0/$p$/1/5/6,1/$r$/2/4/7,2/$q$/3/8/9,3/$v$/10/11/12}{
 \node at (\col,3.8){\lab};
 \foreach \row/\j in {3/\jA,2/\jB,1/\jC}{
 \ifnum\j<4\def\myfill{navy!12}\else\ifnum\j=4\def\myfill{gold!30}\else\def\myfill{sea!15}\fi\fi
 \node[draw,fill=\myfill,minimum width=9mm,minimum height=5mm] (z\j) at (\col,\row){\j};}}
\foreach \i/\j in {1/2,1/3,5/7,6/7,7/8,4/8}{\draw[->,gray!80] (z\i.east)--(z\j.west);}
\draw[->,very thick,gold] (0,.4)--node[below,font=\scriptsize]{exception 4}(1,.4);
\draw[->,very thick,gold] (1,.4)--node[below,font=\scriptsize]{exception 3}(2,.4);
\node[font=\scriptsize] at (0,-.55){old low: blue};
\node[font=\scriptsize] at (1.5,-.55){crossing job: ochre};
\node[font=\scriptsize] at (3,-.55){large: green};
\end{tikzpicture}
\caption{A local tracing example at $h=4$. The thick arrows connect
positions of successive exceptions; thin arrows are precedences.
The final slot $q$ passes the small-job test at $h+1=5$.}
\label{fig:trace-example}
\end{figure}
The first exception is job 4, in $r$. Slot $r$ fails because the
small job 3 lies after it and does not descend from it. The next
exception is job 3, in $q$. No small job is scheduled after $q$, so
$q$ passes. Jobs 5 and 6 reach job 7, and job 7 reaches job 8 in $q$.
Thus the large jobs at and before $r$ reach $q$ by transitivity.
The crossing job 4 also reaches 8. At threshold 4 the gap is
$G=\{2,4,7\}$. Direct substitution gives
$T_4(p)=G\dotu q\dotu v$ and $T_4(q)=v$.
So Rule 2 uses $G$ and the empty tail, and inserts $q$ to certify
$\{2,3,4,7,8,9\}$. This calculation illustrates why the search tests
small jobs at threshold 5 but records a join at threshold 4.

\begin{lemma}[Tracing large jobs]\label{lem:trace}
At the chosen $q$, every large job of $Q$ globally before $q$
reaches $q$. If $q$ is internal, it contains a small job,
and at an active $p$ it also contains a large job. The last small job used in the trace has no predecessor of
rank at least $h$.
\end{lemma}
\begin{proof}
\step{1. Define the tracing step and prove the predecessor property}
We trace a sequence of positions, starting at $p$.
Except for the initial step, the following is the tracing step:
from a slot $r$ failing the test, go to the first later
slot $s$ containing a small job $u\in F$ outside $D_r$.
Thus $r<s$, and $u$ witnesses failure of the coverage test at $r$.
The trace is an auxiliary sequence used only in the proof;
none of its edges is an added precedence constraint.
One never needs to pass $v$. On the first side,
\[K\cap(J\setminus R_{h+1})=\varnothing\qquad(h<h_*).\]
This follows from the construction of $K$ and $h_*$ in the first side.
Consequently there is no small exception in $K$, and in particular
the destination $s$ of a tracing step is strictly before $v$ on this side. On the second side an exception beyond $v$
has a predecessor in $K\cap v$ which is an earlier exception.
Every predecessor of $u$ is strictly before $r$. A predecessor in
$r$ or descended from it would put $u$ in $D_r$, and a predecessor
strictly between $r$ and $s$ would otherwise be an earlier exception.

\step{2. Prove coverage for one tracing step}
Every large member of $Q$ in $r$ or between $r$ and $s$ must reach
$s$. Otherwise a latest counterexample $y$ has no successor through
$s$ by upward closure, and can be exchanged with $u$ by Lemma~\ref{lem:exchange},
whenever both are internal. In detail, $u$ has no predecessor
at or after $r$, hence none at or after the position of $y$.
The choice of the latest counterexample and upward closure of
$Q\cap R_k$ ensure that $y$ has no successor through $s$.
For internal
jobs with $s<v$ this improves the first priority. If $y\in p$ and $s<v$, condition (E) excludes precisely this exchange:
$y$ is high and in $Q$, the smaller $u$ lies outside the support's
successor set, and the proposed internal schedule is among those
quantified over in (E). In this case the initial step below has
$u\notin D_{A_p}$ and all predecessors of $u$ strictly before $p$. If $s=v$ and $y$ is at
the exterior $p=a$, use the exchange condition on the parent
interval, which includes $v$. In the remaining case $s=v$ and
$y\in W_s$ (including $y\in p$ for internal $p$), we are on the
second side and the swap improves the fixed primary prefix at $v$.
Indeed $u$ is in the primary $X$, and $y$ is in the primary $Y$
or has smaller primary rank in $X$. This contradiction applies after every
rearrangement on this side because the primary prefix through $v$
has been kept fixed. These arguments also propagate the assertion
through all earlier slots: a large job reaching $r$ reaches a
large member of $Q$ in $r$, and that member must reach $s$.
The same reasoning applies to every successive step of the trace.
For the exterior starting slot, (H) supplies the initial coverage
of earlier large jobs.

\step{3. Initialize at $p$}
The initial move, from $p$ to the slot of $j_h$, uses the same
argument. The first exception is relative to $A_p$ here. It
is $j_h$ by (L). For an inactive $p$ no member there or
earlier belongs to $Q\cap R_h$, and the predecessors of
$j_h$ are strictly before every internal slot preceding it.
At an active $p$ all its active members are large and the
traced successors stay large. Every large job of $(p,v)$
belongs to $Q$ since it was high initially. \step{4. Identify the endpoint with $q$}
Each skipped slot fails the test, because the destination exception has
no predecessor there or later. The trace therefore ends
exactly at $q$, including $v$ if reached. The last exception
has rank at most $h$ and hence no old high predecessor.
\end{proof}

\begin{lemma}[Moving a small job]\label{lem:move}
For the schedule chosen by the three priorities at threshold $h+1$,
let $q$ be its first passing internal slot. Suppose $x\in(p,q)$ is small, has no
successor through $q$, and has rank exceeding every small rank
in $q$. This is impossible.
\end{lemma}
\begin{proof}
Let $r$ be the slot of $x$. Since $r<q$, it fails. Its first exception
$u$ occurs at some $s\le q$. Otherwise all small jobs after $r$
through $q$ would descend from $r$, and all later small jobs
of $F$ would too, by the test at $q$.
Exchange $x$ with $u$: the predecessor property proved in Step 1 of
Lemma~\ref{lem:trace} puts every predecessor of $u$ strictly before $r$,
and the assumption on $x$ puts every successor of $x$ strictly after $q$,
hence after $s$. Lemma~\ref{lem:exchange} applies. Both are small. This preserves the first
priority.

We check carefully how the passing test changes.
For a slot before $r$, the set of small jobs after it is unchanged,
and its own members are unchanged. For a slot after $s$, neither
the members of the slot nor the jobs after it change.
Every slot from $r$ to just before $s$ fails after the exchange:
$x$ is now a later small job in $F$ and cannot descend from any
of these slots. At $r$ this follows from the antichain property
and incomparability with $u$. At the intervening slots this
follows from feasibility before the exchange, when $x$ was
scheduled earlier than those slots.
If $s<q$ and $s$ now passes, the retained members of $s$ cover
all small jobs after $s$ through $q$, as $x$ has no successor
through $q$. The unchanged test at $q$ then shows that $s$
already passed: all later small jobs through $q$ are covered
by retained jobs of $s$, and every small job beyond $q$ has
a small predecessor in $q$, so is covered by transitivity. If $s=q$, losing the test at $q$ would improve
the second priority, and retaining it would improve the third.

Thus each possible move ends strictly before $q$ and
preserves all three priorities. Repetition is impossible,
since the position of $x$ increases strictly each time.
\end{proof}

\begin{lemma}[The job crossing the threshold]\label{lem:promoted}
In the search at $h+1$, if $j_h$ lies strictly before $q$, then it
reaches $q$. In particular every old high job in the gap reaches its
right boundary.
\end{lemma}
\begin{proof}
The job $j_h$ is at or before $q$. If strictly
earlier and not reaching $q$, it has no successor through $q$
by Lemma~\ref{lem:trace}, since every successor is large.
For internal $q$ this contradicts Lemma~\ref{lem:move}.
For $q=v$ use the same moves of $j_h$ through earlier failing
slots. Every small job of $F$ beyond $v$ descends from a small
member of $F\cap v$ by the property of $K$ on the second side,
and there are no such jobs on the first side. This replaces the
test at $q$ in the transitivity argument. The internal moves
preserve the first priority and create no earlier passing slot. Since no internal slot passes, eventually the
exchange would move $j_h$ into $v$. This is impossible by the
primary-prefix comparison. In detail the exchange at $v$ replaces
an old local small exception $u$ of rank less than $h$ by $j_h$,
whose local rank is $h$. On the second side $u\in K\cap v$ belongs
to the primary $X$. If $j_h$ belongs to primary $Y$, placing it in
$v$ improves the membership priority. Otherwise both belong to $X$,
and $N+1-h<N+1-\rho(u)$, so the primary rank priority improves.
The prefix before $v$ in primary time has not changed. Either
comparison contradicts the original lexicographic minimum.
On the first side the destination $v$ is impossible by Step 1 of
Lemma~\ref{lem:trace}. Thus all old high jobs of $Q$ through $p$ and
in the gap reach $q$ when required.
\end{proof}
For $q=v$ record the ending gap at $h$ and stop.

The purpose of the preceding two lemmas is now apparent. The
passing test involves only small jobs. Tracing supplies the missing
high-job coverage, including the job $j_h$ that changed its status.
The next boundary therefore meets the coverage requirements at
the old threshold, even though we found it using the test at
the new threshold.

\paragraph{An internal right boundary.}
There are two ways to protect a low member of $q$ in reverse
time. Here and below, protection means that after any feasible
rearrangement of the preceding gap it cannot be exchanged with
an earlier job of larger rank.
\begin{enumerate}
\item If $j_h\notin q$, at least one old low lies in $q$, by
the last exception. Let $z$ have the largest old low rank in
$q$. Every job of $(p,q)$ outside $P_q$ has rank below $\rho(z)$.
Indeed the job of largest rank among these has no successor
through $q$, and is small by tracing. Apply
Lemma~\ref{lem:move}. This proves protection of $z$, since an
earlier candidate for an exchange could have no successor
through $q$.
\item If $j_h\in q$ and $q$ contains no large job, every job
in the gap is old low by tracing. Every old low in $q$ is
protected. Rearranging the gap and performing such an exchange
would leave the first priority intact. No earlier slot could
pass because the unchanged job $j_h$ has no predecessor in
$(p,v)$. Losing coverage at $q$ would improve the second priority,
and keeping it would improve the third.
\end{enumerate}
If neither case applies, $q$ contains $j_h$ and a large job.
There are at most $m-2$ old lows there.

\paragraph{Continuing.}
Record $(p,q)$ at $h$, then move to $p=q$ at $k=h+1$.
If $q$ contains a large job, omit the large job of largest
rank. Otherwise omit $j_h$, which is present by tracing.
In either case the omitted job has no small successor, so (L)
holds. Any improving exchange of a large job at $q$ after
rearranging the remaining suffix would improve the first
priority at $q$ itself. This proves (E), and (H) follows
by tracing. Each iteration increases the threshold or ends
the construction.

The construction terminates because there are only $N+1$ possible
thresholds and each iteration either increases $h$ or terminates.
Whenever an internal slot $q$ is recorded, it is strictly after
$p$. Consequently the recorded gaps and intervening slots are
disjoint and partition the side. The two directions are treated
separately, from their respective outer boundaries towards $v$.

\paragraph{Summary of the witness construction.}
This is a proof procedure assuming a feasible side is already given;
it is not a subroutine of Algorithm~1.
\begin{center}\small
\begin{minipage}{.94\linewidth}\hrule\smallskip
\textbf{Witness procedure for one side of $v$}\par
\begin{enumerate}[nosep,leftmargin=2em]
\item Initialize $p=a$, $h=t$, and (H), (L), (E).
\item If all remaining gap jobs are low, record the terminal gap and stop.
\item If (L) still holds at $h+1$, increase $h$ and go to step 2.
\item Otherwise identify $j_h$ and normalize the fixed remaining interval
by the three priorities. Find its first passing slot $q$, or set $q=v$.
\item Record the old-threshold gap $(p,q)$, using Lemmas~\ref{lem:trace},
\ref{lem:move} and~\ref{lem:promoted}. If $q=v$, stop.
Otherwise choose the support at $q$, set $p=q$, increase $h$ and go to step 2.
\end{enumerate}\smallskip\hrule\end{minipage}
\end{center}

\section{Closure under reversal and completeness}\label{sec:closure}
For a recorded gap $(p,q)$ use the direction and class of
its side. Keep the current upset $Q$, take the ideal $V=F$
and use the recorded threshold $h$.
Keep the left support maintained at $p$. Every old high job in
the gap belongs to $Q$ and reaches $q$, and each low job belongs
to $F$ and descends from the left support. The through-boundary
condition at $p$ holds by (H). At $q$ every old low member of $F$
at or beyond $q$ is in $\widehat D_q$, by the passing test or
\eqref{eq:side}. In the ending cases with all jobs of the gap
low no high coverage is needed. The left exchange condition
persists since every gap rearrangement is allowed in the remaining
suffix. These establish the interval conditions once the
following right support is specified.

\begin{itemize}
\item At the terminal $q=v$ use the reversed upset $F\setminus K$.
There are no new high jobs through that boundary by
\eqref{eq:side}. Omit the last exception if entered by a move,
and otherwise omit any job, since then the gap is all low.
\item At an internal $q$ not containing $j_h$, retain the
largest old low $z$ and remove from $F$ the closed successor
sets of all other old lows in $q$. Omit $z$ from the right
support.
\item At an internal $q$ containing $j_h$ and a large job,
remove the closed successor sets of all old lows there.
Omit $j_h$ from the support.
\item At an internal $q$ containing $j_h$ and no large job,
retain all old lows. Omit the one of highest reversed rank.
\end{itemize}
The four possibilities are summarized below. All ranks are at the
old threshold $h$, and $z$ is the largest old low job in the indicated slot.
\begin{center}\small
\begin{tabular}{@{}p{.30\linewidth}p{.29\linewidth}p{.23\linewidth}@{}}\toprule
Destination & Reversed upset & Omitted job\\\midrule
$q=v$ & $F\setminus K$ & last exception (or any if all low)\\
internal, $j_h\notin q$ & $F\setminus\widehat D_{q_-\setminus\{z\}}$ & $z$\\
internal, $j_h\in q$, large job & $F\setminus\widehat D_{q_-}$ & $j_h$\\
internal, $j_h\in q$, no large job & $F$ & lowest original rank among old lows\\\bottomrule
\end{tabular}
\end{center}
Here $q_-$ denotes the old low members of $q$. In the last row there
are $m-1$ such members, so the indicated job exists. In the second
row, $j_h$ reaches $q$ by Lemma~\ref{lem:promoted}; a member reached
by it has rank strictly larger than $h$ and is therefore large.
This is the reason at least one large member is present.

Let us verify the generator bounds and the omitted-job condition.
If $j_h\notin q$, at least one old low is retained, and at least
one large job is present (otherwise tracing of $j_h$ could not
hold); hence at most $m-2$ old lows are deleted. If $j_h$ and
a large job are present, there are at most $m-2$ old lows to
delete. In the remaining case no generators are deleted.
Thus the internal reversed upset has the form
$F\setminus\widehat D_{C'}$ with $|C'|\le m-2=w-1$,
while the terminal upset is $F\setminus K$. These are exactly the
two forms in \eqref{eq:reduced}, not sets with a growing number of
generators.

The omitted member cannot have an old high predecessor in the
gap: in the internal cases it has rank at most $h$, and in the
terminal move it is the last small exception. In the all-low
terminal case there is no old high job in the gap at all.
Therefore deleting the omitted job from the right support leaves
the required high coverage of the gap unchanged. Every retained old low in the slot has the required
exchange protection. In the reversed direction every new high
through the boundary reaches or belongs to it by the old low
coverage. Removing cones generated by boundary jobs removes
no job of the gap. After also removing the closed successor
set of the whole slot, the reversed high contribution is
exactly $(F\setminus R_h)\setminus\widehat D_q$.
This proves the invariant of Section~\ref{sec:invariant}.

For the tracing example of Figure~\ref{fig:trace-example}, $j_4=4$
is not in $q$, whose unique old low member is 3. Thus the second row
of the table applies with $z=3$, no deleted generators and reversed
upset $F$. Reversed ranks are $13-\rho$, so the old low job 3 now has
rank 10 and the reversed threshold is $14-4=10$. The old high gap
jobs 4 and 7 reach 8 in $q$, which remains in the support after
omitting 3. The old low job 2 descends from 1. These are precisely
the two coverage conditions checked at the old threshold.

For clarity, the left support used when departing from $q$ at
threshold $h+1$ and the right support just chosen for the gap
ending at $q$ need not coincide. Rule 2 uses the entire internal
slot in $T_h(q)$, so neither support must be passed between the two
computations.

At any internal move the old-threshold identity
\[
 T_h(p)=(p,q)\mathbin{\dot\cup}q\mathbin{\dot\cup}T_h(q)
\]
holds by \eqref{eq:tail} and the same identity at $q$.
In particular the tracing at $q$ holds at the old threshold too,
including for the promoted job. Low coverage at $k$ implies low
coverage at $h$. Thus every recorded internal move has a Rule 2
application, with $K$ subtracted only on the tail side. At an
ending gap the remaining set is the gap itself. If the left slot has
no active high job, the shorter row with its support
gives the same set. Every internal move has $j_h\in(p,q)\cup q$.
These facts will be used to select the joins in the faster
evaluation. In particular, the string comparison used for small
gaps in Section~\ref{sec:time} relies on tracing at the old
threshold and on the displayed identity.

\subsection{Induction over the number of jobs}
The preceding construction is existential, not an algorithm for
finding an unknown feasible schedule. We use it to prove the
following exact induction statement.

\begin{theorem}[Structural completeness]\label{thm:structure}
For every full schedule of $J$, every interval $W$ of that schedule,
and every admissible description of that interval as in
Section~\ref{sec:invariant}, the entry $\operatorname{Full}(W)$
is true after the entries of size $|W|$ have been evaluated by
the direct dynamic program. In particular, if $J$ has a feasible
full schedule, then the entry for $J$ becomes true.
\end{theorem}
\begin{proof}
The empty
interval is initialized. Suppose the statement holds for all
intervals of fewer than $|W|$ jobs. Each recorded gap is strictly
smaller than the parent, which includes $v$, and the preceding
argument establishes its admissible description in both directions.
By the induction hypothesis its entry is true.
For example, if one side consists, in local time, of gaps
$G_0,\ldots,G_l$ and intervening slots $q_1,\ldots,q_l$,
first the entry for $G_l$ is true. Rule~2 then certifies
$G_{l-1}\dotu q_l\dotu G_l$, and so on, until it certifies
the entire side. Each such application has exactly the required
parameters by the old-threshold identity above. The only sets
used as recursive inputs are strictly smaller than $W$.
When the two sides have been certified, Rule~1 at the parent's
separator certifies $W$. Repetitions need no
rule, since their remaining sets do not change. This proves completeness at the root for the direct dynamic
program. The root is admissible by Section~\ref{sec:invariant}.
\end{proof}
The theorem is the structural result underlying all three running-time
bounds. For the improved running time we must additionally prove
that a smaller collection of joins suffices. This is the topic
of the next section. Soundness continues to follow from the
composition rules, including their extensions.

\subsection{Running time of the direct algorithm}\label{sec:directcost}
\begin{proof}[Proof of Theorem~\ref{thm:direct}]
Let $w=m-1$ and $d=8m-6$. For a fixed deadline $N=mT\le mn$.
The transitive closure costs $O(N^3)$ operations. Store job sets
as binary strings of length $N$ and identify them in a binary trie
(a rooted tree in which each edge is labeled 0 or 1). A set operation,
comparison or insertion into this trie costs $O(N)$ elementary
operations. We count the join records as follows.

\emph{Rule 1.} In either class the product of the numbers of ideal
and upset descriptions is $O_m(N^{6w-1})$. A threshold and two full
boundary slots, including the choice of supports, contribute
$O_m(N^{1+2m})$. The separating slot contributes another $O_m(N^m)$.
Thus there are $O_m(N^{6w-1+1+3m})=O_m(N^{9m-6})$ choices.
Each requires $O_m(N)$ time for the set operations and dictionary
lookups, including identifiers of its two inputs and its output.

\emph{Rule 2.} In class I the pair $(F,K)$ needs at most $2w+1$
generators. In class II it needs at most $2w+|C|+(m-|C|)=3w+1$.
After including the upset, each class uses at most $6w$ generators.
The two slots and threshold contribute $2m+1$ more indices. Thus
there are $O_m(N^{6w+2m+1})=O_m(N^{8m-5})$ choices, including shorter
rows and formal boundaries. Again each costs $O_m(N)$ time.

The first count dominates for $m\ge3$. Store each valid join in a
bucket indexed by its output cardinality, and store a Boolean flag
for each distinct set. Traversing the buckets takes time linear in
the number of stored records. By soundness and the induction proved
above, the answer is correct. Reading an arbitrary input once costs
$O(|I|)$; binary search takes $O(\log(n))$ deadlines. Reuse the memory
for each deadline. This proves the claimed time and, for example,
space $O(|I|)+O_m(n^{9m-5})$ words for this straightforward implementation.
\end{proof}

\part*{Part II. Reducing the exponent by fast evaluation}
\section{Reducing the number of interval descriptions}\label{sec:change}
The direct induction proof has established that we may solve
an admissible interval by solving its gaps and combining them
with the intervening slots. But enumerating all pairs of consecutive
positions, all ideal and upset descriptions, and all thresholds
would be unnecessarily expensive. The key observation is that
the dynamic program stores the job set itself, rather than a
description of that set. Therefore, if two descriptions give
the same job set, a schedule certified using the first can be
used as an input of a join using the second.

We use this observation twice. On the second side of the
separator (class II), we may coalesce consecutive gaps and
their intervening slot, or describe one boundary by fewer jobs.
On the first side (class I), we use a simpler description of
the ideal needed to recover an individual gap. When such a
description cannot be found, we restrict the lists of possible
slots. We prove these structural assertions before analyzing
the running time.
Write $d=8w+2=8m-6$. In a direction of a recorded gap let $r,s$
denote the exponents for $Q,F$, respectively. The two pairs are
$(4w-1,2w)$ and $(3w-1,3w)$, with $r+s=6w-1$.
Thus enumerating two slots, both labels and a threshold costs exponent
$r+s+2m+1=d$. We will avoid this simultaneous enumeration.
The changes below are in an existence proof. No normalization
of an unknown schedule is performed by the algorithm.

Recall from Section~\ref{sec:move} that an internal move
records a gap $(p,q)$ at threshold $h$ and then departs from
$q$ at threshold $h+1$. We use $p,q$ for these internal moves,
allowing $p$ to be the exterior end.
Write $G=(p,q)$, $g=|G|$, $u=|T_h(q)\setminus K|$.
A plus or minus subscript on a slot means its high or low part
at $h$, respectively. For active $p$ we use the full closed
predecessor set and $D_p$ at low ranks, including at the exterior
end, since the omitted job is high. For inactive $p$ use the shorter
row from Rule 2. In general we will also allow descriptions with
a list of high jobs for the closed predecessor exclusion and a
list of low jobs for the successor test. The high list uses only
members of $Q$. Removing high jobs outside $Q$ from the exclusion has no effect:
if a job of $Q$ were a predecessor of a removed job, the
upward closure of $Q$ would imply that the removed job also
belongs to $Q$. Moreover low jobs cannot exclude a high
predecessor because ranks increase along directed paths. Keep the two tests of Rule 2 and
also require
\[
 Q\cap R_h\cap\widehat P_p\subseteq P_q
\]
with the actual high exclusion on the left. Tracing supplies this
test. These descriptions meet the conditions for the extension
of Rule 2 in Section~\ref{sec:setup}. Here and below
a shorter description can be used without knowing the omitted jobs.

\begin{lemma}[Moving a maximal job]\label{lem:free}
At an original internal move, every $x\in G$ with no successor
through $q$ can be placed in $q$ in exchange for some member $y$
of its small part, allowing a rearrangement of $G$. The new slot
passes at $h+1$. The first two priorities are preserved.
\end{lemma}
\begin{proof}
Tracing at the old threshold implies that $x$ is old low:
otherwise it reaches $q$. In the proof of Lemma~\ref{lem:move},
start from the slot containing $x$. Move $x$ to the first
subsequent slot containing a small exception, exchanging it
with that exception. The proof of Lemma~\ref{lem:move} shows
that this exchange is feasible, keeps the first priority and
does not make any earlier slot passing. When the destination
is strictly before $q$, the passing test at $q$ is unchanged.
The position of $x$ increases each time, so eventually the
destination must be $q$; it cannot move past $q$ because
$q$ was passing and every later small job of $F$ has a
predecessor in $q$, so transitivity would make the current
slot pass if all small jobs through $q$ were covered. The argument before reaching $q$ used no
hypothesis on the rank of $x$ relative to the small jobs of $q$. At the final
exchange no earlier slot can pass, and losing the test at $q$
would improve the second priority. Only the comparison of the
third priorities is now omitted.
\end{proof}

For example, one can think of a gap followed by a full slot
$q$. If a job in the gap is incomparable with all jobs of $q$
and has no successor elsewhere before $q$, Lemma~\ref{lem:free}
permits moving it into $q$ without worsening the first two
lexicographic priorities. The replacement need not preserve
the third priority, which is why we use the alternative schedule
only to certify an alternative description or to deduce a
necessary precedence relation.

\subsection{Skipping boundaries in class II}\label{sec:skip}
We first keep the original sequence of moves on the second side.
Leave the terminal gap unchanged. Work backwards from the last internal destination.
We call a consecutive sequence of original moves a block if
we replace it by one join. For instance, two original moves
with gaps $(p',p)$ and $(p,q)$ and slots $p,q$ may be replaced
by the gap $(p',q)$, which consists of $(p',p)$, the slot $p$
and $(p,q)$, followed by $q$. No job is deleted. The end of
one block is the beginning of the next. At that common position we need only agree on the
remaining job set.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.35cm,y=.66cm]
\foreach \x/\lab in {0/$p'$,2/$p$,4/$q$}{\draw[fill=sea!15] (\x,0) rectangle +(0.45,.65);\node at (\x+.225,.325){\lab};}
\draw[fill=navy!8] (.48,0) rectangle (1.97,.65);\node at (1.2,.325){$(p',p)$};
\draw[fill=navy!8] (2.48,0) rectangle (3.97,.65);\node at (3.2,.325){$(p,q)$};
\draw[fill=sea!15] (0,-1.3) rectangle +(.45,.65);\node at (.225,-.975){$p'$};
\draw[fill=navy!8] (.48,-1.3) rectangle (3.97,-.65);\node at (2.22,-.975){$(p',q)$};
\draw[fill=sea!15] (4,-1.3) rectangle +(.45,.65);\node at (4.225,-.975){$q$};
\draw[->,thick] (2.23,-.05)--(2.23,-.6);
\end{tikzpicture}
\caption{Merging two consecutive original moves. The intermediate slot
$p$ becomes part of the enlarged gap. The end slot $q$ remains a
separate slot, so the join preserves the overall set of jobs.}
\label{fig:block}
\end{figure}
For a block currently running from $p$ to $q$ at cut $h$, use
the departure data of its first move. We maintain the same
two tails and all gap conditions of Section~\ref{sec:closure}.
The rank-$h$ job is in $q$ or the gap and is outside $D_p$
when $p$ is active. The block invariant includes the original
tail identities, the left conditions (H), (L), (E), the right
low-coverage condition and the exchange protection of its
omitted low job. We prove the invariant for each extension
of the block, not only for a single original move. If the rank-$h$ job $j_h$ belongs to $q$, stop extending the block.
Otherwise $q$ has a largest low $z$, all jobs of the block gap
outside $P_q$ have rank strictly below $\rho(z)$, and we omit
$z$ on reversal. These conditions hold for a single move.
We also stop at the exterior position or an inactive position.

Suppose $p$ is internal and active. Define $t$ to be the threshold
of the \emph{incoming recorded gap}, before its crossing job becomes
low, not the threshold after arrival. The construction in
Section~\ref{sec:move} sets the threshold to $t+1$ immediately on
arrival at $p$. Subsequent changes only increase it. Therefore
$t+1\le h$, so $t<h$ even if there was no intervening increase.
If one instead calls the post-arrival threshold $t+1$ the entry
threshold, equality with $h$ is possible and is included in this
inequality. No additional case is needed. The exterior position has
no incoming move and is already a stopping case.
If some low job of $p\cup q$ has rank at least $t$, let $b$
be the maximum rank of all low members of $p\cup q$. In this
case use the new threshold
\begin{equation}\label{eq:anchor}
                      h'=b+1
\end{equation}
and stop. Otherwise use $h'=t$. In both cases the new threshold is at least $t$ and at most
$h$. In the first case $b$ is the largest rank below $h$ of
a member of either slot, so raising the threshold above $b$
excludes all those members from the high set. In the second
case there is no low member of rank at least $t$. Thus in
both cases no member of $p,q$ changes class when we lower
the threshold from $h$ to $h'$.
In particular in the second case $j_t$ reached $p$ and was
not in it. The threshold of the block can be lowered to $h'$.
At $p$, tracing at entry
covers the newly high jobs through $p$ and those after it in $F$
belong to $Q$ by the original threshold of the side. At $q$ the
additional high jobs in the gap reach $q$ by the bound using $z$.
Those through $p$ reach a high member of $p$ and so also reach $q$.
No slot member changes class, and low coverage persists. The left
exchange condition is unchanged since the active slot jobs are
unchanged. Neither tail changes: at each boundary the high clause of
the tail still selects exactly its high future members of
$F$, and the low clause selects exactly its low future
members. The union is the same set of future members of $F$
as before. This also proves that the modified join can use
the remaining job sets already certified by adjacent blocks.

In the first case the threshold is determined by the rank of
one low boundary job, eliminating a free threshold choice.
In the second case the threshold is $t$ and we still have
to save a position.
Let $p'$ be the previous position. If a job in $(p',p)\cup p$
does not reach $q$ and has no successor through $q$, choose one
such job $x$. It is low at $t$ by the two tracing properties.
If $x\in p$, delete $x$ from the low list at $p$.
This loses no coverage through $q$ because $x$ has no successor
there.
If $x\in(p',p)$, apply Lemma~\ref{lem:free} to that original
incoming move. The job $y$ it can replace in $p$ is low at $t$
because $j_t\notin p$. Delete $y$ from the low list, keeping
the original schedule for Rule 2. Indeed the alternative passing slot shows
that every low job of $F$ after $p$ through $q$ descends from
the retained list, since $x$ has no successor there. This remains
true if the interval after the original arrival was rearranged,
as the passing assertion concerns its set. Every later low member
of $F$ descends from a low member of $q$, so coverage holds
everywhere. This gives a description with at most $w$ total
positions. Stop extending the block and use this description at $t$.
\step{Verify that shortening also suffices for Rule 1}
The preceding reasoning only preserves the tail sets for Rule 2.
For Rule 1 a further argument is essential. The original deleted
job $y$ might have high successors in the gap, which would affect
the primary partition after reversal. To justify this gap alone,
use the ambient schedule with $x$ in the slot, writing $\tilde p$
for that slot. If $x$ was already there nothing changes.
Otherwise use the rearranged incoming gap and exchange from
Lemma~\ref{lem:free}, then append the current suffix unchanged.
This is feasible since the job set through the slot is unchanged.
The high members of the slot are the same, and the set of high
jobs strictly before it is unchanged, since the exchanged jobs
$x,y$ are low at $t$. Thus (H) still holds. The usual support
$\tilde A$ omits the same maximum high job. Low coverage holds by
the preceding argument. Condition (E) holds after every rearrangement
of the block gap. Indeed, the first priority of the original incoming
search through the slot was preserved by the exchange. Every active
job there is large for that search, since $j_t$ was earlier.
An improving exchange at this slot would therefore strictly improve
the original first priority, regardless of the subsequent suffix.
The conditions at $q$ still hold by the rank bound and unchanged
gap. This supplies a full invariant for induction.

In the actual Rule 1 descriptor discard $x$ from $\tilde A$ and
from the slot. This does not change $D_{\tilde A}$ inside the gap,
since $x$ has no successor there. It cannot change the high exclusion
either, since $x$ is low. The tested intersection can only shrink
and still contains every gap job. Thus both the gap and its primary
partition are reproduced. The incoming join is free to use the
original slot, because Rule 2 passes only a set of remaining jobs.

If no such $x$ exists, start at any job of $(p',p)\cup p$
outside $P_q$. If it has a successor through $q$, that successor
is also outside $P_q$ by transitivity, and is not in $q$.
Follow such successors as long as they remain in $(p',p)\cup p$.
The ranks strictly increase, so the sequence cannot stay in
that finite set indefinitely, by the assumption that no such
$x$ exists. It must enter $(p,q)$ outside $P_q$.
Its last job there has rank below $\rho(z)$. Therefore the
starting job also has rank below $\rho(z)$. 
Concatenate the two gaps and $p$. At $p'$ the old departure
conditions at $t$ hold, and all high jobs through the enlarged
gap reach $q$ as just proved. The bound using $z$ gives the
reversed exchange condition under every rearrangement of the
larger gap. The job $j_t$ is in the enlarged gap. This proves
the block assertions with $p',t$ in place of $p,h$ and we repeat.
The procedure ends since each extension removes a position.
Working backwards partitions the original sequence of internal
moves into blocks. At a shared boundary the old and new
descriptions produce the same remaining job set, which is
all that the dynamic program requires.

In summary, a class II block uses a shorter row, an exterior
position, a destination containing $j_h$, or \eqref{eq:anchor}.
The original incoming move is always available when applying
Lemma~\ref{lem:free}, because we work backwards. A new gap in a
block still excludes the original separator $v$, so induction on
the size of the parent still applies.

\subsection{Describing a gap by jobs after it in class I}\label{sec:cover}
Use the original moves on the first side. We only need new
descriptions when $p$ is active and $j_h\notin q$. In particular
$K$ is high and $q$ has at least one high and one low job.
Write $Y_0=q_-$ for the low members of $q$. A low member
$c$ of $F$ is a \emph{private successor} of $y\in Y_0$ if
$y\prec c$ and no other job of $Y_0$ precedes $c$.
Such a $c$ is strictly after $q$. The word private refers
only to the low jobs in this one slot, not to all predecessors
of $c$. Since ranks increase along precedences, no high job
can precede a low job. Therefore, if $y$ is replaced in $q$,
the only way for $c$ to remain covered by the new slot is
for the replacement job to precede it.

For instance if $q=\{y_1,y_2,b\}$, with $y_1,y_2$ low and
$b$ high, and a later low job $c_1$ succeeds $y_1$ but not
$y_2$, then $c_1$ is private for $y_1$. If $x$ replaces $y_1$
and the new slot still passes, $x\prec c_1$ is necessary.
\begin{lemma}\label{lem:private}
Suppose some members of $Y_0$ have been assigned one private
successor each. If $x\in G$ is outside $P_q$, and all members
of $Y_0$ of higher rank than $x$ have been assigned private
successors, then $x$ precedes one of those successors.
\end{lemma}
\begin{proof}
Follow successors of $x$ in $G$ until arriving at some $x'$
with no successor through $q$. By Lemma~\ref{lem:free}, $x'$
can replace a small member $y$ of $q$ while retaining the
first two priorities. Since $j_h\notin q$, $y$ is old low.
The third priority implies $\rho(y)>\rho(x')$, so a private
successor has been assigned to $y$. This low job must still
descend from the modified slot. Thus it descends from $x'$. Since $x=x'$ or $x\prec x'$,
transitivity gives the required precedence from $x$ to that
private successor.
\end{proof}
In particular if one private successor per low slot member
is chosen, forming the set $C$, then
\begin{equation}\label{eq:compress}
 G\setminus R_h = D_{p_-}\cap(P_C\cup P_q)
           \setminus (R_h\cup\widehat D_q).
\end{equation}
For the forward inclusion take a low job in $G$. It descends
from $p_-$ by (L), and is neither in $q$ nor a successor of
$q$. If it reaches $q$, it belongs to $P_q$. Otherwise
Lemma~\ref{lem:private} supplies a successor in $C$.
For the reverse inclusion, $P_C\cup P_q\subseteq F$ since
$F$ is an ideal. A low job on the right hand side is in
$T_h(p)$ by its membership in $D_{p_-}$, and it is not in
$q$ or $T_h(q)$ by exclusion of $\widehat D_q$. Thus it
lies in the gap by the two tail identities. In particular $V=P_C\cup P_q$ is an ideal contained in $F$.
Replacing $F$ by $V$ in Rule 1 can only shrink its intersection.
The high contribution is unchanged and the displayed identity
keeps all low jobs of the gap. The right support is unchanged,
so the primary partition is also the same. The actual $F$ is
available for the existence proof of the children.

\paragraph{Obtaining private successors or a short list.}
A chain is a set of jobs totally ordered by precedence; the
height of a set of jobs is the maximum cardinality of a chain
contained in that set. For a real parameter $0<\tau\le1/2$,
greedily remove chains of $T=\lceil N^{1-\tau}\rceil$ jobs
from the precedence order until the remainder has height below
$T$. The extracted chains are disjoint, and the jobs in their
union together with the remainder partition $J$. Use the transitive closure,
so later removal of intervening jobs causes no difficulty.
There are at most $N^\tau$ chains and this takes at most
$O(N^4)$ time by repeated longest paths. We will use the
same argument with different $\tau$ for the two rules.

Inspect the low jobs $y$ of $q$ in decreasing rank order.
On an extracted chain assign the immediate next chain job
if it exists and is a private successor. At the first
failure we can list the slot with a saving.
\begin{lemma}\label{lem:exception}
For a specified failing position, the choices of $q$ are
covered by lists of $O_m(N^{m-\tau})$ slots per $F,h$
and one specified low member $a$ of $p$. There are at most
$m$ choices of which row position to use. No list uses $Q$.
\end{lemma}
\begin{proof}
Fix $q\setminus\{y\}$. If $y$ is on an extracted chain, the possible low jobs there
in $F$ incomparable with the fixed members form an interval:
membership in the ideal and the low ranks are prefix conditions;
incomparability with each fixed job removes a prefix and a suffix.
Intersecting these intervals again gives an interval. Any rank-position
restrictions can be imposed after listing its last member. Any member except the last has
a next chain job in this interval, which is private. This costs at most one possible failure per chain: the failing job
must be the last member of the interval. There are at most $N^\tau$
chains, and $N^\tau\le N^{1-\tau}$ because $\tau\le1/2$. This gives
at most $N^{1-\tau}$ choices for the failing position once the other
$m-1$ jobs of $q$ are fixed.

If $y$ lies in the remainder choose $a\prec y$ in $p_-$ by
low coverage. The assignments for all higher low members
are determined by the fixed jobs and the specified rank
position. Require candidates to be in $F\cap D_a$, low,
incomparable with the fixed members, in the specified rank
position, and not to precede any of the assigned private
successors. For a candidate $y$ require that every higher
candidate $y'$ descend from $y$. This test is necessary.
Indeed $y'$ is after $p$ and cannot precede $q$. If in
the gap it would reach an assigned private successor by
Lemma~\ref{lem:private}, which is excluded. If later than $q$
it descends from $q$ by the passing test, necessarily from
$y$. A candidate distinct from $y$ cannot occur in the slot.
For two distinct survivors $y,y'$ with $\rho(y)<\rho(y')$,
the test for $y$ implies $y\prec y'$. Hence the survivors
are totally ordered by precedence. They lie in the remainder,
whose height is less than $T$, so there are fewer than $T$
survivors. Enumerating the other $m-1$ jobs proves the bound.
\end{proof}

\begin{lemma}[A bipartite graph without short cycles]\label{lem:shortcycles}
A simple bipartite graph with at most $2N$ vertices and no cycles of
length four or six has $O(N^{4/3})$ edges.
\end{lemma}
\begin{proof}
For completeness a graph on at most $2N$ vertices with $e>0$
edges has a nonempty subgraph of minimum degree at least
$e/(2N)$, by deleting vertices of smaller degree. In the bipartite graph all paths of length three that do not
immediately traverse an edge in the opposite direction have
distinct endpoints when started at the same vertex. Indeed a
path cannot revisit its start (the graph is bipartite) or revisit
its first neighbor (the path does not immediately backtrack).
If two distinct such paths share an endpoint, remove their
maximal common initial and final segments. Their union then
contains a cycle of length at most six, which in a simple
bipartite graph must have length four or six. Both lengths
have been excluded. Thus for minimum degree $d'\ge2$,
$d'(d'-1)^2\le2N$. This gives $e=O(N^{4/3})$ also for smaller
degrees. \end{proof}

\subsection{A stronger list bound for the separator rule}
For $m=3,4$ we need a slightly stronger restriction than the
chain decomposition at $\tau=1/2$. We use the fact that a full
slot with a high job has at most three low jobs, so there
are few cases to distinguish. The improvement in the number
of slots will be $N^{2/3}$ rather than $N^{1/2}$; this extra
saving is used to pay for rectangular matrix multiplication.
\begin{lemma}\label{lem:girth}
Fix $F,h$ and the low members $A$ of the departing slot in
class I. Consider the active moves with $j_h$ in the gap.
For $m=3,4$, either every low member of $q$ has a private
successor, or the slot is in a list of size
$O_m(N^{m-2/3})$ independent of $Q$.
\end{lemma}
\begin{proof}
Use only antichains $q\subseteq F$ with at least one high
member and all their low members in $D_A$. Throughout this proof
successor sets $S_i$ mean $D_i\cap(F\setminus R_h)$.
Keep only slots satisfying the following test. For each
$x\in (F\cap D_A)\setminus(R_h\cup\widehat P_q\cup\widehat D_q)$
there must be a higher low member $i$ of $q$ such that
\[
 S_i\setminus\bigcup_{j\in q_-\setminus\{i\}} S_j
 \ \subseteq\ S_x .
\]
This test is necessary. Such an $x$ belongs to the gap by the
tail identities. Follow it to a maximal gap job as in
Lemma~\ref{lem:private}. The member replaced by that job is
higher, and all its private successors must descend from $x$.
This also covers the case of an empty private set.

Fix the rank positions of the low members in decreasing order.
Let $y$ be the first member with no private successor and fix
its position. Use the family of all slots passing the tests with
this choice of position. A higher position $i$ is extendible at
a slot if replacing $i$ alone by a strict successor in that same
position gives another slot of this family. All comparisons
below use the whole family.

First suppose every position above $y$ is extendible.
For fixed other members at most one $y$ is possible among
these slots. In fact if $y,y'$ are two choices with $y'$ higher,
$y'$ cannot descend from $y$, since this would be a private
successor of $y$. It is incomparable with all fixed members.
Apply the test with $x=y'$ in the first slot. If $y$ occupies the
highest low position, the test would require a higher low member,
which does not exist. Therefore at most one $y$ is possible in that
case, with no extendibility argument needed. Otherwise, for some higher
position $i$, writing $B$ for the other low members apart from
$i,y$, we get
\[
 S_i\setminus\bigcup_{j\in B}S_j\subseteq S_y\cup S_{y'} .
\]
Let $c,c'$ be the extensions of $i$ in the two slots.
Both belong to the left side, while $c$ is incomparable with
$y$ and $c'$ with $y'$. Thus $y'\prec c$ and $y\prec c'$.
In the slot extended by $c$, the job $y$ still has no private
successor. Since $c'$ is not covered by $B$, we have $c\prec c'$.
The other extension similarly gives $c'\prec c$, a contradiction.
This counts $O_m(N^{m-1})$ slots.

For clarity, the contradictions used above only compare slots
from the family defined by the necessary tests. They do not
presume that an alternative slot is part of an optimum
schedule. Thus the family can be computed without $Q$ or
the schedule. It remains to count slots with a nonextendible
higher position.
When the highest low position is nonextendible there is at most
one choice there with all other members fixed. Any larger
alternative must descend from the current highest member, since
otherwise the test would require an even higher member.
As $|q_-|\le3$, only the order $z,b,y$ with $b$ nonextendible
remains. Fix all positions except $b,z$. Draw a bipartite graph
on two copies of the jobs, with one edge $bz$ per such slot.
At fixed $b$ the neighbors $z$ form a chain by the same test.
If $b_1,b_2$ share a neighbor $z$, they are incomparable by
nonextendibility. Apply the test to the higher of them in the
slot of the lower. It gives
\[
                        S_z\subseteq S_y\cup S_{b_1}\cup S_{b_2}.
\]
Thus every higher neighbor of $b_1$ above $z$ descends from
$b_2$, since it descends from $z$ and is incomparable with
$y,b_1$. This excludes a four-cycle: if $b_1,b_2$ shared two
neighbors $z,z'$ with $\rho(z)<\rho(z')$, the relation
just proved would imply $b_2\prec z'$, although $b_2z'$
is an edge corresponding to an antichain.
In a six-cycle let its
three vertices on the $z$ side be $z_1,z_2,z_3$ in increasing
rank order. They form a chain because each pair shares a
neighbor. Write $b_{ij}$ for the common neighbor on the cycle
of $z_i,z_j$. At $z_1$ the preceding implication gives
$b_{13}\prec z_2$, hence $b_{13}\prec z_3$, which is impossible.

Lemma~\ref{lem:shortcycles} gives $O(N^{4/3})$ edges.
Multiplying by $N^{m-2}$ proves the lemma.
\end{proof}

Apply these changes at the current node of the induction.
For the smaller intervals start the same construction afresh,
using their respective ambient schedules. For any newly required gap the invariant supplies
a smaller induction problem with its original family of labels.
An alternative description of that gap needs only reproduce its
job set and its primary partition $Y,X$ to use the same two
inputs in Rule 1. This observation separates the labels used to
evaluate a join from those establishing existence of its children.

\subsection{Summary of structural alternatives}\label{sec:structsummary}
A later analysis need not know which choice a witness schedule makes.
It enumerates the union of the following families. A saving of one
position means reducing the number of free job indices by one, and
thus saving a factor of order $N$ in that particular enumeration.
\begin{center}\small
\begin{tabular}{@{}p{.28\linewidth}p{.43\linewidth}p{.20\linewidth}@{}}\toprule
Case & Change or list restriction & Justification\\\midrule
Terminal or exterior boundary & Some generators fixed by the boundary; formal ends have no free jobs & Section~\ref{sec:invariant}\\
Inactive $p$ & Omit one free position on the row, no high exclusion & Section~\ref{sec:closure}\\
Class II block & Shorten departing list, prescribe a boundary rank, or merge until a stopping case occurs & Section~\ref{sec:skip}\\
Class I with private successors & Replace low-gap description by $P_q\cup P_C$; use shared successor data & Lemma~\ref{lem:private}\\
Class I with an exception & List at most $O_m(N^{m-\tau})$ candidates once the designated positions are fixed & Lemma~\ref{lem:exception}\\
Class I separator, $m=3,4$ & Stronger independent list of $O_m(N^{m-2/3})$ candidates & Lemma~\ref{lem:girth}\\\bottomrule
\end{tabular}
\end{center}
The first three rows concern reduced descriptions, the last three
concern restrictions of candidate lists or alternative low-gap data.
The next sections account for the actual cost of constructing and
combining those lists, including their dependence on input sizes.

\section{Evaluation and common data structures}\label{sec:fast}
Our target exponent is $d-\sigma_m$. For the rest of the
time analysis write $\sigma=\sigma_m$. Unless stated otherwise,
population bounds suppress factors depending only on $m$,
polylogarithmic factors and positive exponent slack that
will be paid for explicitly at the end.
The word \emph{population} means the number of descriptors
in a list; an area is the product of the numbers of rows
and columns in a given pair of lists. These are counts of
objects, not geometric areas of the precedence order.

The general method is to express a join using a row
description $i$, a column description $j$ and a common index
$v$ (the inserted slot). Suppose the first input and its tests
depend only on $i,v$, and the second only on $v,j$. Make
Boolean matrices $A,B$ of the truth values of these tests and
whether the corresponding input sets have been certified.
Then
\[
 (AB)_{ij}=\bigvee_v(A_{iv}\wedge B_{vj}).
\]
We also check any remaining validity conditions on the pair
$(i,j)$ before accepting a positive entry. The common index
need not be known when the Boolean product is computed:
the witness can be recovered by scanning its common indices.
A further restriction is that both input entries must have
been finalized before the product is evaluated. We will
schedule the products by cardinalities to ensure this.
\subsection{Arithmetic and set representation}
For positive rational $a,b,c$ with $a,b\ge c$, the rectangular matrix multiplication theorem of
Uzna\'nski~\cite[Theorem~1.1]{uzn}, also stated by
Amanov, van den Berg and Zuiddam~\cite[Theorem~1.2]{abz},
gives the following upper bound over the rationals on the rank exponent
for dimensions $x^a,x^b,x^c$ in any order,
\begin{equation}\label{eq:omega}
 \omega(a,b,c)\le a+b+
 \frac{\max\{(a+b)c-ab,0\}^2}{4abc}.
\end{equation}
Indeed, the trace form $\operatorname{tr}(ABC)$ is cyclically
symmetric, and transposing all three matrices reverses the order.
These operations permute the factors of a trilinear decomposition,
whose coefficients in the third factor recover a bilinear formula.

In particular, setting $a=b=c=1$ gives $\omega\le 2+1/4=9/4$;
setting $(a,b,c)=(1,1,1/2)$ gives $\omega(1,1,1/2)\le2$.
These are consequences of the cited preprint, not results proved
by our scheduling arguments. In contrast, the direct algorithm
in Part I involves no arithmetic matrix multiplication.

The piecewise form in Theorem~1.1 of~\cite{uzn} has second branch
$(a+b+c)/2+(ab/c+ac/b+bc/a)/4$. To see its equivalence to our
formula when $(a+b)c>ab$, expand the square:
\begin{align*}
 a+b+\frac{((a+b)c-ab)^2}{4abc}
 &=a+b+\frac{(a+b)^2c}{4ab}-\frac{a+b}{2}+\frac{ab}{4c}\\
 &=\frac{a+b+c}{2}+\frac14\left(\frac{ac}{b}+\frac{bc}{a}+\frac{ab}{c}\right).
\end{align*}
When $(a+b)c\le ab$, the positive part is zero and both formulas
give $a+b$. This is the exact bound used, with arbitrarily small
positive slack in the exponent.

For dimensions $x^a\times x^c$ and $x^c\times x^b$, the
right hand side of \eqref{eq:omega} is $a+b$ whenever
$ab\ge(a+b)c$. In that case the exponent bound is exactly
the exponent needed to write the $x^{a+b}$ output entries.
Otherwise its last term bounds the additional arithmetic
cost. We refer to this term as the arithmetic excess.
For any permutation of the dimensions, we put the smallest
one in the role of $c$ before applying the formula.
This is justified by the trace identity and is necessary
when the common dimension is not the smallest.

The result of Uzna\'nski is stated for the asymptotic rank of the matrix multiplication tensor over $\mathbb C$
and extends to characteristic zero by invariance of asymptotic
tensor rank under field extension. In particular it supplies the
rank bound over $\mathbb Q$ that is needed here. We use this
form of the theorem.
Here are details on using the rank bound for Boolean products.
Write $\theta$ for the right side of \eqref{eq:omega}. For fixed
slack $\delta>0$ take a sufficiently large constant base $B$ with
$B^a,B^b,B^c$ integral and a rational bilinear formula of rank at most
$B^{\theta+\delta/2}$. The rank exponent guarantees such a base,
by choosing a large perfect power and absorbing constant factors.
One may search simultaneously over bases and rational formulas,
checking all bilinear coefficients, at constant cost in $x$.
Multiply the coefficients of both input maps and the output map
by a common positive denominator $D$. Recursing on blocks after
padding $x$ to $B^l$ with $l=\lceil\log_B x\rceil$ gives the ordinary
integer product scaled by $D^{3l}$. Each linear map increases
the maximum magnitude by at most a constant factor. There are $l$
input levels, a scalar multiplication and $l$ output levels, so
all integers are bounded by $B^{O(l+1)}$ on Boolean inputs.
Testing for a nonzero result gives the Boolean product.
Linear work at an instance of parameter $y$ costs $O_B(y^{a+b})$.
Summing the recursion therefore costs $O_\delta(x^{\theta+\delta})$
word operations. Padding rounded dimensions by a constant factor
does not affect these bounds.

A direct lookup of a set represented by a bit vector would
cost $O(N)$ time if the vector had to be compared afresh.
To avoid this factor, we assign canonical identifiers to job
sets. Represent a set by a binary tree on its incidence vector
padded to a power of two. Give each distinct ordered pair of child identifiers
at each height a unique identifier by balanced search trees,
starting with identifiers for zero and one. Store cardinality at
each node. By induction equality of roots tests equality of sets.
Changing one bit copies only a path of $O(\log(N))$ nodes,
retaining the old root. All unaffected subtrees keep the same
identifiers. The dictionaries are balanced search trees, so
the unique identifier of any pair of children can be obtained
in logarithmic time. In particular, after replacing one leaf,
only the identifiers on its path to the root may change.
All dictionaries are polynomial in size, so identifiers fit in a
word and an update costs $O(\log^2(N))$. The schedule table is
indexed by root identifier, and an absent key has value false.

\paragraph{Set lookups.}
Store the leaves in rank order. Two roots, one to be used below
a cut and the other above it, give their combined root by copying
only a path. Reversing time exchanges the prefix and suffix
conventions without changing the order of the stored leaves.
Compute the transitive closure in $O(N^3)$ time. Scanning the
jobs for a fixed tuple of labels and slots suffices to precompute
all cut versions of a fixed set expression, because only one bit
changes per step. The same sweep works for coordinatewise tests
by maintaining the number of failing coordinates.

Recall that for Rule~2 the gap is
$G=T_h(p)\setminus(q\cup T_h(q))$.
For Rule 2, the part of $G$ at high ranks is
\[
 Q\cap R_h\cap(P_q\setminus\widehat P_p)
\]
using the row's exclusion, since $q\subseteq F$.
To see the equality, the high part of $T_h(p)$ is
$(F\cap Q\cap R_h)\setminus\widehat P_p$.
A high job in this set is removed by $q\cup T_h(q)$ unless
it is a strict predecessor of $q$. Conversely every such
predecessor lies in $F$, since $q\subseteq F$ and $F$ is
an ideal. The two observations give the expression above. The low part is
$(F\cap U_p)\setminus (R_h\cup\widehat D_q)$, where $U_p$
is the row's low successor set. Test high tracing, membership
of the high jobs of $q$ in the row's high expression, and low
membership in the row's low expression. Test $q\subseteq F$
separately. These imply $q\cup T_h(q)\subseteq T_h(p)$, since
a low tail member descends from a low member of $q$, and the
high inclusion follows from tracing. Thus the two halves and
their tests are precomputed separately. The cost exponent is at
most $\max(r,s)+2m+1$ by sweeping. For joint data $Q,F,K$ and
one slot, including tails, inclusion and output keys, the exponent
is at most $6w+m+1$, since the total exponent of the three
labels is at most $6w$. Both bounds are at most $d-1$.
In computing a gap entry, only the final assembly of its two
parts and the table lookup require a pair of slots and both
labels together. All later filters with additional local
data are accounted for below.

\paragraph{Order of evaluation.}
Prepare the groups and their evaluation times using only set
data. For one deadline start with $\operatorname{Full}(\varnothing)$
true and all other entries false. For $s=0,\ldots,N$ in order
perform the following steps.
\begin{enumerate}
\item Incorporate all deferred certificates of size $s$.
\item Evaluate the separator products assigned to $s$, using
only inputs of size strictly below $s$. Record all successful
outputs of size $s$ and defer larger outputs to their sizes.
\item Finalize size $s$. Evaluate the Rule 2 products assigned
to run just after $s$, deferring their outputs to larger sizes.
\end{enumerate}
A factor entry is the conjunction of its local tests with the
table lookup for its input. A nonzero entry of the Boolean
product gives a certificate only if the output tests pass.
If an input is unfinished we set its factor entry to zero.
Redundant certificates may be discarded. The following sections
show that for every necessary join there is an evaluation with
both inputs ready and the output still open. Product descriptions
may be prepared by enumerating their parts and sorting by time.
Each nonempty part pair has cost at least one, so this sorting
adds only a logarithmic factor. Accept when
$\operatorname{Full}(J)$ is true after finalization.

\begin{lemma}[Padding and evaluating lists]\label{lem:padding}
Let a collection of $C$ nonempty rectangles have list lengths $P_i,R_i$.
Write $A=\sum_i P_iR_i$, $L_P=\sum_iP_i$ and $L_R=\sum_iR_i$.
Partition the first list into parts of length $B_1$ and the second
into parts of length $B_2$, padding the last part with zeros. Then the
sum of padded areas is at most
\[
 A+B_2 L_P+B_1 L_R+C B_1B_2.
\]
Suppose that $B_1=\lceil X^a\rceil$ and $B_2=\lceil X^b\rceil$ for fixed nonnegative exponents $a,b$ and base $X\ge 1$,
and a third list has length $O(X^c)$.
If the product of these three dimensions costs
$O_\eta(X^{a+b+E+\eta})$ operations for each part pair, where
$a+b$ is the exponent of the padded area, then the total arithmetic
cost is bounded by the summed padded area times $O_\eta(X^{E+\eta})$.
Additional repetitions at different evaluation sizes or additional
common-index parts multiply this cost by their numbers.
\end{lemma}
\begin{proof}
A rectangle has $\lceil P_i/B_1\rceil\lceil R_i/B_2\rceil$ pairs of
parts. The padded area per pair is $B_1B_2$, hence the total padded
area in that rectangle is at most $(P_i+B_1)(R_i+B_2)$. Expanding
and summing proves the first inequality. Each pair is evaluated
once and incurs the stated arithmetic cost per padded area; summing
proves the second assertion. The same argument applies separately
inside bins, with their individual part sizes, by summing their
bounds. Zero padding does not add any new valid witness.
\end{proof}
The purpose of this calculation is to distinguish three separate
sources of work: the original areas, the summed lengths of the lists,
and the number of rectangles. A small area alone does not ensure
that the padded product costs are small. Below we repeatedly bound
these three quantities, and separately count the evaluation times.

\section{Cost of the separator products}\label{sec:splitcost}
Fix the two supports, class, direction and threshold as in
Rule 1. In primary coordinates the two populations have exponent
bounds $a+1,b+1$ with
\[
 (a,b)=(4w-1,2w)\quad\text{or}\quad(3w,3w-1).
\]
We sometimes interchange these numbers. In class I the row
specifies $Q$ and the remaining member of the left slot, the
column specifies $V$ and the remaining member of the right slot.
Class II uses the opposite assignment after reversal. Formal
ends need one choice. The test on the output separates because
$U\cap Z=(D_A\cap P_B)\cup(H'\cap P_B)\cup(L'\cap D_A)$:
the fourth intersection $H'\cap L'$ is empty by the rank
threshold. Hence the equality required by Rule~1 holds
exactly when the high and low parts of $D_A\cap P_B$ are
covered by $H'\cap P_B$ and $L'\cap D_A$, respectively.
The two tests can be computed separately on a row and a
column. For a valid
pair the two contributions $H'\cap P_B,L'\cap D_A$ give the
output identifier by a rank cut. They are computed separately,
so sparse pairs require no full scan at output.

\paragraph{Populations that suffice.}
We describe the restrictions before reversal, at a gap $(p,q)$.
In each case use rectangles of row and column descriptors.
Put $\lambda=2/3$ for $m=3,4$ and $\lambda=1/2$ otherwise.
This is the saving in the number of output descriptions before
we account for arithmetic. The following alternatives correspond
to the structural cases in Section~\ref{sec:change}.
The sum of their areas over all supports and thresholds is
$O_m(N^{d-\lambda})$ up to logarithms. An individual descriptor
appears only logarithmically often for fixed supports and
threshold, except for constant choices of roles. Here are the details.
\begin{itemize}
\item The root has the prescribed formal boundaries and labels,
so costs one pair. At a terminal gap the right
slot is the original separator $v$. In class I the extra
generators $C,E$ of $F$ are in $v$, and in class II $C$ is in
$v$. Thus the label of exponent $s$ needs at most $2w$ free
positions in class II and $w$ in class I, saving at least $w$.
In class II at the exterior left end the support is among the
generators of $F$, again saving $w$ for a real end. A formal
end itself saves $m$.
\item An inactive position uses no extra job beyond its support
and no high exclusion. At a shortened active position discard
the job $x$ from the alternative support, retaining the usual
one extra job. This saves one support position. High jobs of the support are retained. At $j_h\in q$
one of the $m$ positions is prescribed by the threshold.
Each of these alternatives saves at least one exponent unit.
\item For \eqref{eq:anchor}, prescribe a specified slot member
to have rank one below the threshold, again saving a unit.
\item In class I with $p$ active and $j_h$ in the gap use
Lemma~\ref{lem:girth} for $m=3,4$ and Lemma~\ref{lem:exception}
at $\tau=1/2$ otherwise. The low part of $p$ is determined by
its support since the omitted member is high. Thus the list
restriction is on the $q,F$ side once supports are fixed.
Distribute the listed slots to support groups after enumeration.
The saving is at least $\lambda$. Otherwise use
\eqref{eq:compress} with $V=P_q\cup P_C$. The free positions
of $C$ number at most $w$, again sufficient.
\end{itemize}
These lists can be made by quadratic scans for each
$F,h,p_-,q$, costing exponent at most $2w+1+w+m+2$.
For Lemma~\ref{lem:girth}, first tabulate the family of
slots satisfying the predecessor tests, including their first
nonprivate position. Testing a candidate requires only scans
over jobs and their precedence sets, hence $O_m(N^2)$
time. Then determine extendibility of each position by
trying each possible strict successor and querying membership
in this stored family. This second step requires only
$O_m(N\log(N))$ per candidate. Thus neither testing
extendibility nor counting the smaller families requires
enumeration of pairs of full slots.
The same applies when the parameter of the chains is changed
for Rule 2. Remove duplicate descriptors within each rectangle
by sorting.

\paragraph{Products and sizes.}
In primary time use $Y=U\cap P_B$ on the row and
$X=Z\cap(D_A\setminus P_B)$ on the column. On valid outputs
these are the required sets. For common index $v$ take
$\Lambda=v\cap P_B$, $\Xi=v\setminus P_B$.
Test $\Lambda\subseteq Y$ on the row and $\Xi\subseteq X$
on the column. By upward closure of $U$ and downward closure
of $Z$, the two input sets are
\[
 (Y\setminus\widehat D_\Lambda)\cup
 ((D_A\setminus P_B)\cap P_\Xi),\qquad
 (X\setminus\widehat P_\Xi)\cup(P_B\cap D_\Lambda).
\]
Their sizes are $|Y|-m-b_v, |X|+b_v$, respectively, where
$b_v=|P_B\cap D_\Lambda|-|(D_A\setminus P_B)\cap\widehat P_\Xi|$.
These follow by counting the two disjoint contributions to the
second input and subtracting from $|Y|+|X|-m$.
Scanning the jobs for all factor entries, once per descriptor and
index before partitioning, costs exponent at most
$2w+1+4w+m+1\le d-1$.

\paragraph{Grouping by input sizes.}
Try both choices of the smaller input, allowing ties in both.
For each power of two $k$
put that input in $[k-1,2k-2]$ and require the other to be at
least $k-1$. Use bins of width $l=\max(1,\lfloor k/4\rfloor)$
for $|Y|,|X|$. Run at the sum of the two lower bin endpoints.
For valid pairs both input sizes are strictly below that sum.
Indeed if the bin lower endpoints are $u_0,z_0$, the output
size is $|Y|+|X|\le u_0+z_0+2(l-1)$. Either input size
is at most $|Y|+|X|-m-(k-1)$, which is less than
$u_0+z_0$ because $2(l-1)<m+k-1$. Any valid output is
of size at least $u_0+z_0$, so no output is produced too
late. Zero any entry whose
size is too large before looking it up. For the bin on the
chosen smaller side list only those $v$ allowed by the size formula.
Each $v$ appears on constantly many lists.

In a rectangle let the smaller side have $C_i$ descriptors and
$M_i$ listed slots at bin $i$. Write $D_0$ for the opposite
population. Set $B_i=\lceil M_i^{1/m}\rceil$, skipping zeros,
and take parts within the respective bins of sizes
$\lceil B_i^{a+1-\lambda}\rceil$ and
$\lceil B_i^{b-\lambda}\rceil$,
using $a,b$ in the indicated order. For each nonempty list of $M_i$ common slots we use $B_i$
as the base in the rectangular exponent bound: the two
outer dimensions are padded separately by the sizes of the
parts. The excess in \eqref{eq:omega} for these two
exponents and $m$ is less
than $1/5$ for $w=2$, $1/20$ for $w=3$, and zero for larger
$w$. Indeed the outer sum is $6w-2\lambda$, with smallest
product $(4w-\lambda)(2w-\lambda)$. For $w=2,3$ substitute
the pairs $(22/3,10/3)$ and $(34/3,16/3)$, respectively.
For $w\ge4$ even this smallest product is at least
$(6w-1)(w+1)$.
For example, the padding estimates below use
$\sum_i B_i^t=O_m(N^t)$ for every part exponent $t\ge m$,
by $\sum_i M_i^{t/m}\le(\sum_i M_i)^{t/m}$ and $M_i\ge1$
on nonempty lists.
Since $\sum M_i=O_m(N^m)$ and the part exponents are at least
$m$, the padded smaller population is
$O_m(\sum C_i+N^{a+1-\lambda})$. For each $i$ the opposite padding
over all bins is $O_m(N^{b+1-\lambda})$. For a fixed $i$, each pair of parts has arithmetic cost
$O_m(B_i^{a+1-\lambda+b-\lambda+\eta})$ up to slack.
The number of row parts and column parts is at most the
padded populations divided by their corresponding part
sizes. Multiplying cancels these part sizes and leaves a
factor $B_i^\eta\le O_m(N^\eta)$. Summing over $i$ gives
the stated padded population bound. The cost is thus bounded by
\[
 O_m\big(N^{\eta}(\textstyle\sum C_i+N^{a+1-\lambda})
                  (D_0+N^{b+1-\lambda})\big).
\]
Here $\eta$ is the corresponding excess bound.
There are only $O_m(N^{2w+1})$ rectangles, since the roles
of slot members have constantly many choices. The true areas
sum to exponent $d-\lambda$ and every term with padding saves at
least $\lambda$ before the excess. Since $\lambda-\eta\ge\sigma$,
this proves the claimed cost for Rule 1.

\section{Time and sizes in the second rule}\label{sec:time}
Fix the sizes of all generators and fix all but one generator
of $K$ in addition to $Q,F$. Null generators are allowed. There
are $O_m(N^{6w-1})$ such groups, because in class II the exponent
for $F$ is $2w+|C|$ and the number of positions for $K$ is
$m-|C|$. In class I there is one position. At a fixed threshold the reference budget per group is
$N^{2m}$ before the saving. Multiplying by the number
$O_m(N^{6w-1})$ of groups and by $N+1$ thresholds gives
$N^{6w+2m}=N^{d}$. Our task is thus to reduce the
per-group, per-threshold budget by a factor $N^\sigma$,
or achieve the same total by sharing work across thresholds.
The first factor has rows $p$, common indices $q$ and the gap
tests of Section~\ref{sec:fast}. The second uses $q$ and the
last generator, checking $K\subseteq T_h(q)$ and the feasibility
of $T_h(q)\setminus K$. The output is $T_h(p)\setminus K$.

For either order of the sizes $g,u$ choose a dyadic $\Delta$
putting the smaller in $[\Delta-1,2\Delta-2]$ and the other
in $[i\Delta-1,(i+1)\Delta-2]$, $i\ge1$. Both tests are
on the individual factors. Run just after size $(i+1)\Delta-2$
is finalized. The actual output $g+u+m$ is strictly larger.
In particular, repeating a product for all relevant times costs
a factor $O(N/\Delta)$. Put $\delta=\log_N(N/\Delta)$, clipped
to $[0,1]$ with harmless constant factors. Thus
$\Delta=N^{1-\delta}$ up to a constant factor. The parameter
is large if the smaller input is small. A factor $N/\Delta$
in the number of evaluation times becomes a factor $N^\delta$.
We divide the analysis into the cases where the gap $G$ is
the smaller input, where the remaining schedule is the smaller
input, and where both are sufficiently long to use a shared
description on chains. All shape choices
depending on $\delta$ can use rational rounding of mesh
arbitrarily small compared with the exponent slack. This works
by rounding dimensions upwards, by continuity of \eqref{eq:omega}
on the compact ranges in use. The decisions can use comparisons
of integer powers. Use the following
constants. The label $k$ in this table is the number of variable
row positions in the final product for the long-input cases.
The constants $\delta_0$ determine the switch to the
small-input analysis, and $\tau$ specifies the chain length
$\lceil N^{1-\tau}\rceil$ used in the long-input analysis. All decimal constants are exact.
\[
\begin{array}{c|c|ccc|ccc}
 & &\multicolumn{3}{c|}{g\text{ smaller}}&
 \multicolumn{3}{c}{u\text{ smaller}}\\
 m&\sigma&\delta_0&\tau&k&\delta_0&\tau&k\\\hline
 3&17/40&.242&.4925&3&.45&.46&3\\
 4&1/2&1/4&1/2&2&1/2&1/2&3\\
 \ge5&1/2&1/4&1/2&3&1/2&1/2&3
\end{array}
\]
For three machines we also use $\kappa=.5886$ when $g$ is
smaller and $\kappa=.62$ when $u$ is smaller. This parameter
controls a second list size in Section~\ref{sec:private}.
\subsection{Small gaps}
Suppose $\delta\ge\delta_0$ and $g$ is the smaller input.
We use at most two designated jobs (called marks here) to
restrict the row and common-index lists. The marks are
ordinary jobs of the corresponding slots, not additional jobs
or additional precedence constraints.
\begin{itemize}
\item For a full active row let $f$ be its maximum-rank
active job. It is among the last $2\Delta$ jobs of
$Q\cap P_q\cap R_h$ in rank order. Indeed it reaches $q$,
and higher jobs in this set cannot be through $p$ by (H)
and maximality, so they are gap jobs. For shorter rows
use no mark on this side.
\item If $q$ has a low job let $e$ be its lowest rank job.
It is among the first $2\Delta$ jobs of
$F\cap U_p\setminus R_h$ because every smaller one is a gap
job. If $q$ has no low member it contains $j_h$ and so already
has just $w$ free positions. This last assertion holds also
for the block construction, where every changed destination
has a retained low job.
\end{itemize}
For example a row with an active job $f$ and a destination
with a low job $e$ can occur in the rectangle for $(f,e)$:
the row must contain $f$ and pass the test for $e$, whereas
the destination must contain $e$ and pass the test for $f$.
Fixing a job saves one free position on its own list.
For fixed marks use rectangles, testing $f$ on the $q$ list
and $e$ on the $p$ list, and prescribing the corresponding
members on their own lists. Each list has size at most $O_m(N^w)$.
We now count the list lengths and the number of row--common-index
pairs separately. For a fixed slot $p$, its designated job $f$ has
at most $m$ choices, and the test for $e$ allows at most $2\Delta$
choices. The same argument for $q$ and its designated job $e$
gives at most $2\Delta$ choices for $f$. Since there are
$O_m(N^m)$ slots, the sum of all list lengths is $O_m(N^m\Delta)$.

To count pairs, put $p_0=p\setminus\{f\}$ and
$q_0=q\setminus\{e\}$. Both sets have $w$ jobs. For fixed $p_0,q_0$,
the two designated-job tests are independent. Indeed a high job $f$
cannot precede a low job, and a low job $e$ cannot have a high
predecessor, because $\rho$ is a topological ordering. Therefore
\begin{align*}
 D_p\setminus R_h&=D_{p_0}\setminus R_h,\\
 P_q\cap R_h&=P_{q_0}\cap R_h.
\end{align*}
The $e$-test depends only on $p_0,F,h$, while the $f$-test depends
only on $q_0,Q,h$. The two tests allow at most $2\Delta$ choices each.
For a full row there are $O_m(N^w)$ choices of $p_0$ and
$O_m(N^w)$ choices of $q_0$. Multiplying all four bounds yields
$O_m(N^{2w}\Delta^2)$ permissible pairs, which is exactly an upper
bound on the sum of the areas of the rectangles. Slot-validity
and rank tests can only reduce that sum. If a designated job is
absent or prescribed, use a singleton choice in its place.
For a shortened row use its at most $w$ free positions directly.
All these lists can be generated using precomputed rank orders.

Taking parts of size $B=\lceil N^{w-\delta}\rceil$ gives the same
padded area bound by Lemma~\ref{lem:padding}: the area exponent is
$2w+2(1-\delta)=2m-2\delta$, the list-length term has exponent
$(m+1-\delta)+(w-\delta)=2m-2\delta$, and the last term has exponent
$2+2(w-\delta)=2m-2\delta$.
The shape $(w-\delta,w-\delta,1)$ has excess at most
$\delta^2/4$, so the saving after the time factor is at least
$\delta-\delta^2/4$. This suffices for $\delta\ge1/2$, since for $m\ge4$ the excess is zero.
If a mark is missing, $j_h\in q$, or a position is
prescribed by \eqref{eq:anchor}, one can do better directly.
For a prescribed job omit the mark on its side and fix that
job instead.
For a missing mark the corresponding list has only $w$ positions.
If $j_h\in q$ ignore $e$ and prescribe $j_h$. With just one
remaining mark there are $O(N)$ rectangles with summed area
$O_m(N^{2w}\Delta)$ and summed populations $O_m(N^{w+1})$.
The same part size preserves this bound, saving at least
$1-\delta^2/4$ with times included. With neither mark the
shape $(w,w,1)$ suffices.

\paragraph{Selecting thresholds for two marked slots.}
It remains to consider $\delta_0\le\delta<1/2$ when both marks
are used and $j_h$ lies in the gap. Make the two lists for
each $f,e$ independently of $h$. In testing $e$ take the first
$2\Delta$ members of $F\cap D_{p\setminus\{f\}}$, and in
testing $f$ the last $2\Delta$ members of
$Q\cap P_{q\setminus\{e\}}$. To justify dropping $R_h$ from the tests, if a low job $e$ is among
the first $2\Delta$ low jobs of $F\cap D_{p_0}$, then every job of
smaller rank in this same set is low, so $e$ is among the first
$2\Delta$ jobs of the entire set. Likewise every job of larger
rank than high $f$ is high, so its last-$2\Delta$ test can be
performed in $Q\cap P_{q_0}$ without a threshold. Thus the enlarged
lists contain every required pair at every threshold. They have
the same counting bounds by the independent two-choice argument. The roles of slot positions can be
specified in advance. The preceding population counts now
hold before summing over thresholds.

For one such rectangle let $P,R$ be the populations, both
nonzero. Associate to each row the incidence string of
$Q\cap\widehat P_p$, and to each common index that of
$Q\cap P_q$, with coordinates in rank order. At threshold
$h$ keep only pairs differing at $h$ with at most $2\Delta$
differences in the suffix beginning at $h$. Indeed by tracing
the first suffix is contained in the second, and every
difference is in $G$, including $j_h$.

\begin{lemma}[Covering close pairs of suffixes]\label{lem:suffixcover}
Let two lists contain $P,R$ binary strings of length $N$, with duplicates
retained as separate elements, and let $\Delta\ge1$. For each rank $h$,
consider pairs differing at $h$ and in at most $2\Delta$ coordinates
from $h$ onwards. These pairs can be covered by rectangles of total
area $O(PR\Delta\log(2PR))$ over all ranks. Such a cover is found
deterministically using $O(NPR)$ elementary operations.
\end{lemma}
\begin{proof}
For empty lists the conclusion is trivial, so assume $P,R\ge1$. For each rank $h$ construct
a bipartite graph on these two lists, with an edge for a pair
of strings differing at $h$ and in at most $2\Delta$ coordinates
of the suffix. A vertex cover is a set of vertices meeting
every edge. Selecting the rows of a vertex cover against the
entire opposite list, and selecting its common indices against
the entire row list, gives two rectangles covering all edges.
We prove that their total area over all $h$ is
$O(PR\Delta\log(2PR))$.
To see this, give a row capacity $R$ and a common index
capacity $P$, separately at each rank. Capacities serve
only to count the area of rectangles: selecting one row
costs $R$ possible pairs, and selecting a common index
costs $P$ possible pairs. On scanning a qualifying
pair, use the smaller remaining capacity at both ends.
Select all exhausted vertices. Every edge has an exhausted
endpoint: on examining it we either exhaust an endpoint,
or one was already exhausted. If $b_h$ units were matched,
the sum of the capacities of exhausted rows is at most $b_h$
and likewise for exhausted common indices. Thus the selected
rectangles have area at most $2b_h$.

For the bound, regard capacities as distinct copies. Sample
coordinates independently with probability $1/(4\Delta)$.
Form a binary trie of the $2PR$ copies at sampled coordinates
in decreasing rank order. At each branching mark all copies
on the smaller side with that rank. Each copy receives at most
$\log_2(2PR)$ marks. For each unit of the fixed matching
at $h$, with probability at least $1/(8\Delta)$ we sample
$h$ and none of its at most $2\Delta-1$ higher differences.
At least one endpoint then receives a mark at $h$. To see this probability, conditioned on sampling $h$, the
probability of sampling any of the at most $2\Delta-1$
higher differences is at most $(2\Delta-1)/(4\Delta)<1/2$.
On the stated event the copies agree on sampled coordinates
above $h$ and branch at $h$, so at least one receives a mark.
Such marks are distinct by matching within a rank and distinct
rank labels otherwise. Taking expectations proves the bound. This is a counting proof using a random experiment; the
algorithm does not sample any coordinates. The algorithm
only scans pairs from right to left with a difference count
and separate capacities at each rank. It costs $O(NPR)$ per
rectangle, saving $2\delta$ overall.

\end{proof}
In our application the lists have polynomial size in $N$ for fixed
$m$, so $\log(2PR)=O_m(\log(N))$. Apply Lemma~\ref{lem:suffixcover} to
each marked pair of lists. Before considering thresholds, the summed
area is $O_m(N^{2w}\Delta^2)$ and the summed list lengths are
$O_m(N^m\Delta)$. The covering lemma multiplies the first bound by
$O(\Delta\log(N))$. Each of its two rectangles per rank uses only
subsets of the original lists (possibly the entire opposite list).
There are $N$ ranks, so the second bound increases by at most $2N$.
There are $O(N^2)$ initial designated-job pairs, and at most two
rectangles for each rank and pair. Thus, suppressing logarithmic factors,
\[
 \begin{array}{c|c}
 \text{Quantity after covering all thresholds}&\text{Upper bound}\\\hline
 A=\sum_i P_iR_i & O_m(N^{2w}\Delta^3)=O_m(N^{2m+1-3\delta})\\
 L=\sum_i(P_i+R_i)&O_m(N^{m+1}\Delta)=O_m(N^{m+2-\delta})\\
 C=\text{number of rectangles}&O_m(N^3).
 \end{array}
\]
In particular the population exponent after summing over ranks is
$m+2-\delta$, not the exponent before summing over ranks.
Partition both sides into parts of size $B=\lceil N^{w-2\delta}\rceil$.
By Lemma~\ref{lem:padding}, the padded area is at most $A+BL+CB^2$.
The three respective exponents are $2m+1-3\delta$,
$(w-2\delta)+(m+2-\delta)=2m+1-3\delta$, and
$3+2(w-2\delta)=2m+1-4\delta$. All are at most $2m+1-3\delta$.

For $m=3$ the two outer exponents of a part are $2-2\delta$
and its third exponent is one. Substitution in \eqref{eq:omega}
gives excess $\delta^2$. For $m\ge4$ both outer exponents are at
least two and the excess is zero. The $O(N^\delta)$ evaluation
times therefore give cost exponent $2m+1-2\delta+\delta^2$ for
$m=3$ and $2m+1-2\delta$ otherwise. This already includes all thresholds,
so adding the $6w-1$ group exponent gives $d-2\delta+\delta^2$
or $d-2\delta$, respectively. At $\delta=.242$ the saving is
$2(.242)-(.242)^2=.425436>.425$; for $m\ge4$ it is at least
$2(1/4)=1/2$. This proves the claimed saving.

\subsection{Short rows and prescribed jobs}
For the rest of the proof we can handle a row with at most $w$
positions or a prescribed job on either side directly. The
class II exterior case also has at most one free row position
at fixed $F$ with its generators, because the exterior support
is among them. For the latter case one can pad to $w$ positions.
If $\delta<\delta_0$ repeat the product at all times. Its shape
is at most $(w,m,1)$ in some order and has no excess.

When $u$ is smaller and $\delta\ge\delta_0$, use bins of
width $\Delta$ for $|T_h(p)|$ and $|T_h(q)|$. Since
\begin{equation}\label{eq:diff}
                      g=|T_h(p)|-|T_h(q)|-m,
\end{equation}
only constantly many $i$ are needed per bin pair. For populations
of exponent bounds $a,b\ge 1$ use parts of sizes $N^{a-\delta}$
and $N^{b-\delta}$ within bins, so the total padded populations
remain within their bounds. Here we may take $a=w,b=m$
or the reverse. Both part exponents are at least one, so
the excess with a third dimension of exponent one is at most
$1/4$. This leaves a saving of at least $3/4$. These cases
include all remaining class II joins.

\subsection{Small remaining schedules in class I}
Now $p$ is active and $j_h\notin q$. Suppose $u$ is smaller
and $\delta\ge\delta_0$. Choose a member $a\in p_-$ preceding
the largest low $z$ in $q$, possible by (L). Fix $a$ and
$q\setminus\{z\}$ temporarily. List possible $z\in F$
of low rank descending from $a$, incomparable with the other
slot members, and above its other low ranks. Impose the test
that every higher low job of $F$ descending from $a$ and
incomparable with the other members of $q$ descends from $z$.
Indeed such a job cannot be in the gap outside $P_q$, by the
rank bound, and cannot precede $z$. If later, it descends from
$q$ by coverage. 

These candidates form a chain by applying the test to the
higher of any two. Every later candidate contributes a job to
the low tail of the earlier one. Since $K$ is high, at most
$2\Delta$ final candidates are needed. Thus at fixed $a$ use
rows of exponent $w$ and common slots of exponent $m-\delta$.
For $m\ge4$ use the bin method of \eqref{eq:diff}.
The part exponents $w-\delta,m-2\delta,1$ give zero excess:
their two larger exponents are at least two when $m\ge4$
and $\delta\le1$, and for numbers $a,b\ge2$ we have
$ab\ge a+b$.
For $m=3$ use the same method through $\delta=.715$.
On $[.45,.49]$, $[.49,.55]$ and $[.55,.715]$ the excess is
less than $.02$, $.04$ and $.09$, respectively, by substitution at the
right endpoints. The saving after counting $a$ is thus at
least $\sigma$.
For $m=3$, $\delta>.715$, enumerate the last generator
directly from the first $2\Delta$ members of $T_h(q)$ by
increasing rank, and the empty option. The generator is in
the tail before subtraction if $K$ is nonempty, and earlier
jobs survive subtraction. This uses exponent at most
$1+w+m-\delta+1-\delta=2m+1-2\delta$.
Each individual join can be queued at the larger input size.
The candidate tests can be precomputed without $Q$, using
even quadratic scans per $F,h,a,q$ within exponent $d-\sigma$.

\section{Long inputs in class I}\label{sec:private}
The preceding sections cover the cases with a short row, a
prescribed boundary job or a sufficiently small input.
The remaining cases need to use the private-successor
description from Section~\ref{sec:cover}. We first give
the running-time bound for all lists of exceptional slots.
Then we describe how to evaluate the other joins together
by grouping positions on extracted chains.
We have $\delta<\delta_0$, an active $p$, and $j_h$ in the gap.
We use the constants for the appropriate size order in the table. Throughout this section
write $r=4w-1$, $s=2w$.
\subsection{Exceptional lists}
We give the accounting for exceptional lists first. All lists consist of candidate
slots $q$, and the ordinary Rule-2 tests are still applied to each
candidate. The parameter $k$ counts the variable row positions in the
long-input products; fixing $k-1$ of them for a list leaves the maximum
active member and the $m-k$ outside positions free. For three machines
we distinguish two types of lists:
\begin{enumerate}
\item Lists with $O(N^{3-\tau})$ candidates when a single low job of $p$
is fixed. These handle the failures of Lemma~\ref{lem:exception},
short cubes, and the infrequent values of slots with one low job.
\item Lists with $O(N^{3-\kappa})$ candidates when both positions of $p$
other than its maximum active member are fixed. These handle
infrequent values of slots with two low jobs.
\end{enumerate}
The second type has smaller lists but fixes an extra position. Its
cost cannot be estimated by simply treating the fixed positions as
free; we must group by the unique high job of the destination slot.
For $m\ge4$ fix $k-1$ row positions other than the maximum
active job, including at least one low member. For $m=3$
fix just one low member for the first type of list.
Lists of $O_m(N^{m-\tau})$ common slots per such choice and
$F,h$ are allowed. A list depending on fewer positions may
be repeated over the other fixed positions if needed.
Let $a_0=m-k+1$ for $m\ge4$ and $a_0=2$ for $m=3$.

If $u$ is smaller, take parts within the size bins of
\eqref{eq:diff}, of exponents $a_0-\delta,m-\tau-\delta$
respectively. The excess with third exponent one is zero for
$m\ge4$ and below $.013$ for $m=3$, by substitution at the
largest $\delta$ in each range. This saves at least $\sigma$
after counting the fixed positions.
If $g$ is smaller, prescribe the maximum active member $f$
and use its last-$2\Delta$ test. This gives summed common
population $O_m(N^{m-\tau+1-\delta})$ over $f$ since the
test is independent of the other row jobs. Bin $|T_h(q)|$
and $|K|$ at width $\Delta$ so that only constantly many
times are needed per bin pair by $u=|T_h(q)|-|K|$.
For each $f$ take parts of the common list of exponent
$m-\tau-2\delta$, and column parts of exponent $1-\delta$.
There are at most $O(N^{1+\delta})$ pairs of a mark $f$ and
a common-list bin. The additional padding over these pairs is at most
$O(N^{1+\delta}N^{m-\tau-2\delta})=O(N^{m-\tau+1-\delta})$,
which fits the summed population bound. Thus there are
$O(N^{1+\delta})$ common parts and $O(N^\delta)$ column parts
over all bins per common part. The shape
\[
              (a_0-1,m-\tau-2\delta,1-\delta)
\]
has cost before the excess at most exponent
$(a_0-1)+(m-\tau-2\delta)+(1+\delta)+\delta=a_0+m-\tau$,
where the two largest dimensions are used for the arithmetic cost. The excess is zero for
$m\ge4$. For $m=3$ and $\delta\le.0675$ instead use the
unmarked shape $(2,3-\tau,1)$ at all times, paying at most
$.0675$. For $.0675\le\delta\le.242$ the marked shape has
excess at most $.0675$. Indeed for $b=2.5075-2\delta$ it is
$(1-(1+b)\delta)^2/(4b(1-\delta))$ on this range.
For $L=1-(1+b)\delta$ we have $0<L\le1$ and
$L'\le-2.53$ throughout this interval. Hence the logarithmic
derivative $2L'/L+2/b+1/(1-\delta)$ is negative.
At the left endpoint the excess is less than $.06741$.
This leaves a saving of $\tau-.0675=17/40$.

\paragraph{Pooling lists for three machines.}
The second type has $O(N^{3-\kappa})$ entries per $F,h$ and
two specified positions of $p$ other than the maximum active
job $f$. It is used only when $q$ has two low jobs and a
single high job $\beta$. Pool (take the union of) the slots from all chain products
at the given scale before grouping them by $\beta$. Remove duplicate slots by sorting; this only decreases the list length. In these
products use the ordinary gap tests with the actual $F$,
so there is no need to remember which chain product supplied
a slot. An uneven distribution over $\beta$ is allowed. For example, suppose
$q_1=\{a_1,a_2,\beta\}$ and $q_2=\{b_1,b_2,\beta\}$ have the same high
member $\beta$ and four possibly different low members. Above threshold
$h$, the strict predecessor sets of $q_1$ and $q_2$ agree, because no
high job precedes any of the four low members. Therefore the same
list of possible maximum active members can be used for both slots,
even if they were generated from different chain tuples.

If $g$ is smaller and $\delta\le.0598$, keep the list together.
Use shape $(1,3-\kappa,1)$ at all times. The loss is at most
$.0598+1/(4(3-\kappa))<.1636$, leaving a saving above $.425$.
Otherwise group by $\beta$. The following two restrictions
are the reason to do this.
\begin{itemize}
\item For $g$ smaller, all possible $f$ for the group occur
among the last $2\Delta$ jobs of $Q\cap P_\beta\cap R_h$.
Indeed a high job cannot precede a low job of $q$.
Bin $|T_h(q)|$ and $|K|$ at width $\Delta$. Only constantly
many times are needed per bin pair by the formula for $u$.
\item For $u$ smaller, the high part of $T_h(q)$ is fixed
throughout the group, for fixed $Q,F,h$: a high job cannot
precede a low member of $q$, so the high part depends only on
$\beta$, rather than the two low members. Since $K$ is high, its generator, if
nonempty, is among the first $2\Delta$ jobs of this part
in increasing rank. Thus there are $O(\Delta)$ columns,
including the empty option. Bin $|T_h(p)|$ and $|T_h(q)|$
at width $\Delta$ and use \eqref{eq:diff} for the times.
\end{itemize}
For clarity, the unrestricted outer list is the column list (choices
of $K$) when $g$ is smaller, and the row list (choices of $f$)
when $u$ is smaller. In both cases the other list has at most
$O(\Delta)$ entries. The common list consists of the candidate slots $q$.
Use bins of width $\Delta$ as above to determine the evaluation sizes.
There are constantly many compatible evaluation times per pair of bins.
In either case take parts of exponents
\[
  1-\delta,\qquad 2-\kappa-\delta,\qquad 1-\delta .
\]
There are at most $O(N^{1+\delta})$ bins of common indices
over all $\beta$. The sum of their padded lengths is
$O(N^{3-\kappa}+N^{1+\delta}N^{2-\kappa-\delta})
=O(N^{3-\kappa})$.
Thus the number of common-list parts is $O(N^{1+\delta})$,
even if the list lengths vary greatly with $\beta$.
For each common part, the unrestricted outer side has
$O(N^\delta)$ parts over its bins and the restricted side
has constantly many. Since $2-\kappa-\delta\ge1-\delta$,
the excess relative to the two largest dimensions is
\[
 E=\frac{(1-\delta)^2}{4(2-\kappa-\delta)}.
\]
To check monotonicity, set $y=1-\delta$. Then
$E=y^2/(4(1-\kappa+y))$ increases with $y>0$,
since the derivative has the sign of
$2y(1-\kappa)+y^2>0$. Hence $E$ decreases with $\delta$. It is below $.1636$ at
$\delta=.0598$ for $\kappa=.5886$ and below $.182$ at zero
for $\kappa=.62$. The padded product cost per common-list part and unrestricted
outer part is bounded by the product of the two largest dimensions
times $N^E$. There are $O(N^2)$ choices of the two fixed row jobs.
Multiplying this count, the number of common parts, the number of
unrestricted outer parts per common part and the arithmetic cost
gives total exponent at most
\[
 2+(1+\delta)+\delta+(1-\delta)+(2-\kappa-\delta)+E
 =6-\kappa+E\le6-.425 .
\]
In particular, the cost is charged to the pooled list,
even if a few values of $\beta$ account for nearly all slots.

\subsection{Common witnesses on products of chain intervals}
Apply Lemma~\ref{lem:exception} at the stated $\tau$. Its
lists are covered by the preceding calculation. For the other
slots, let $l=|q_-|$, $1\le l\le w$, and put $\beta=q_+$.
All $l$ low members are on distinct extracted chains, and each
immediate next chain job is private. Choose an ordered tuple of these chains. Number the jobs of
each chosen chain in precedence order, starting at one. A
point $z=(z_1,\ldots,z_l)$ specifies one position on each
chosen chain; let $L_z$ be the set of its $l$ jobs.
Thus a point stands for the low part of a candidate slot,
while $\beta$ specifies its high part. There are $O_m(N^{l\tau})$
chain tuples. Put $T=\lceil N^{1-\tau}\rceil$ as before.

\paragraph{Why a product of chain intervals is useful.}
The direct rule uses the full low list $q_-$, which may have many
possible choices. A point $z$ in a product of chain intervals
chooses one low job per chain. If all jobs on different extended
intervals are incomparable, then the job immediately beyond each
interval remains a private successor of the chosen job for every
point in the product. Therefore one fixed set $C$ serves all these
points. The only part of the equality that depends jointly on the
row and the ideal can be tested at the lower corner. We will group
rows by the value of this test. If a value occurs rarely on the
common-index list, its matches can be explicitly listed; if it
occurs frequently, there cannot be many different such values.
This dichotomy is the reason for the final saving, not a geometric
property of the schedule itself.
\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.68cm,y=.65cm]
\draw[step=1,gray!35] (0,0) grid (6,5);
\draw[fill=navy!12,draw=navy,thick] (1,1) rectangle (3,3);
\foreach \x in {1.5,2.5}{\foreach \y in {1.5,2.5}{\fill[navy] (\x,\y) circle (.075);}}
\draw[fill=gold!30] (3,1) rectangle (4,2);\draw[fill=gold!30] (1,3) rectangle (2,4);
\node[font=\small] at (3.5,1.5){$c_1$};\node[font=\small] at (1.5,3.5){$c_2$};
\node[anchor=east,font=\small] at (1,1.5){$z_0$};
\draw[->] (0,-.3)--(6,-.3) node[right]{chain 1};
\draw[->] (-.3,0)--(-.3,5) node[above]{chain 2};
\end{tikzpicture}
\caption{Two chain intervals of length two. The four blue points
choose one job per chain. The two next chain jobs $c_1,c_2$ are shared
private successors if the extended intervals satisfy the tests.
The lower corner $z_0$ determines the common equality to be tested.}
\label{fig:cube}
\end{figure}

\paragraph{Choosing cubes.}
Pad each chain on the right to the same power of two and
subdivide the product into dyadic cubes. Here a cube is
simply the Cartesian product of $l$ consecutive intervals
of positions of the same length $H$, one interval per chain.
For example, if $l=2$, intervals $[1,2]$ and $[5,6]$
give four possible low parts of a slot; the two jobs at
positions 3 and 7 respectively form the potential common
set $C$. The term cube does not refer to a geometric
packing problem. Begin with the whole padded product. The children halve
all coordinate intervals simultaneously. Write $H$ for the
side length, $z_0$ for the lower corner and $C$ for the $l$ jobs
just beyond the upper endpoints on their chains. Use the
following tests.
\begin{enumerate}
\item All intervals extended one step to the right contain
only real low jobs, and all jobs on different axes in these
extended intervals are incomparable.
\item All extended intervals are contained in $F$.
\item All jobs of $L_{z_0}$ descend from $p_-$.
\end{enumerate}
Every required singleton passes. In fact each low job of
the slot has an immediate next job in its chain that is an
assigned private successor. Those next jobs are low and
belong to $F$. Distinct low slot members are incomparable.
A next job on one chain is incomparable with the original
low job on another chain: one direction would contradict
privacy, and the other would contradict incomparability of
the original low jobs. If two next jobs were comparable, the
later would have another low predecessor in the slot by
transitivity, contradicting privacy. Finally every original
low slot member descends from $p_-$ by (L). This establishes
all three singleton tests. Every subcube of a passing cube passes: its extended intervals
are contained in the extended intervals of the parent (also
at the right endpoint), and its lower corner is coordinatewise
no earlier than that of the parent. Since descendants of $p_-$
form an upset, the last test persists. Take maximal passing cubes, so that one
of the three tests fails on the parent. The padded root fails
the extension test. Specify a failing test, and the axis or
ordered pair of axes causing the failure. There are only
constantly many choices. Each $c\in C$ is a private successor
at every point of the cube.

\paragraph{Counting the cubes.}
For each chain tuple at side length $H$ there are
$O_m((T/H)^l)$ cubes. The dyadic intervals at a fixed length
partition each axis, so each axis has $O(T/H)$ possible
positions. We need to count only maximal passing cubes,
whose parent fails some test. The parent and its specified
failure will save a factor in one of these counts. Specifying a parent failure saves a
factor $T/H$ in one of the following three counts.
\begin{enumerate}
\item For the first test this saves the factor in the number
of cubes, independently of $F,p$. A one-axis failure is a
prefix cutoff, giving constantly many choices on that axis.
For two axes the relation that the first job precedes the second
is a prefix in the first index and a suffix in the second.
Its boundary in a grid of side $O(T/H)$ is a monotone staircase
of length $O(T/H)$: when the first-axis index increases,
the first second-axis position comparable in the indicated
direction cannot decrease. Hence the corresponding coarse
grid boundary has at most a constant times $T/H$ horizontal
and vertical steps. The same property holds for the reverse
direction of comparability by interchanging axes. A failing parent contains a related pair on
its extended intervals and an unrelated pair in the child.
The projected parent therefore meets this staircase or is
within one grid cell of it. One may treat padded positions by
continuing the last real job for this comparison. The other
$l-2$ indices are free. Each parent has constantly many children.
\item For the second test, at each fixed $F$ the specified axis
has a prefix cutoff, since $F$ is an ideal. Again only constantly
many choices on that axis are possible.
\item For the third test, at each fixed $p$ there is a suffix
cutoff on the specified axis. On that axis choose a low member
$a$ of $p$ preceding the job at the child's lower endpoint.
It does not precede the job at the parent's lower endpoint.
This gives the same count even if just $a$ is specified.
\end{enumerate}
In counting parent failures we can use just one witness, so
a parent failing several tests causes no problem. For the
third test use the indicated change for $a$ alone, which is
sufficient to cover all required cubes.

\paragraph{A test at the lower corner.}
We now separate the tests depending on $p$ from those
depending on $F$. The common private successors $C$ are
fixed throughout a passing cube, but the original low slot
jobs $L_z$ vary with its point. Put
$J_z=J\setminus(R_h\cup\widehat D_{L_z}\cup P_C)$.
This set grows coordinatewise: if we increase a coordinate
along a chain, the closed successor set of its job can only
shrink, while $R_h$ and $P_C$ are fixed. We always require
$\beta\subseteq F$. The condition needed to recover the low
gap by \eqref{eq:compress} is
\begin{equation}\label{eq:colors}
 D_{p_-}\cap J_z\cap F=D_{p_-}\cap J_z\cap P_\beta .
\end{equation}
Indeed $P_{L_z}\subseteq P_C$, the low part of
$\widehat D_q$ is the low part of $\widehat D_{L_z}$,
and the inclusion from right to left follows from the ideal
property. Required moves satisfy the other inclusion by
Lemma~\ref{lem:private}. Crucially,
\[
 J_z\setminus J_{z_0}\subseteq \widehat D_{L_{z_0}}\subseteq D_{p_-}.
\]
To justify the second inclusion, every member of $L_{z_0}$
is a strict successor of some member of $p_-$ by the third
test, and $D_{p_-}$ is successor-closed. Thus on the
difference $J_z\setminus J_{z_0}$ the intersection with
$D_{p_-}$ is redundant and we can check equality using
only $F,\beta,z$ and the cube.
The only remaining equality is at the fixed lower corner
$z_0$. This now depends on $p$ but not on the point $z$. This is why the third cube test is imposed.

\paragraph{Exceptional points and frequent values.}
Choose $k-1$ variable row positions besides the maximum active
member, including a low job, using the specified $a$ in case
of a third-test failure. Let $A'$ be the low members in these positions.
The remaining low jobs, to be fixed in the product, are
denoted by $A_0$, so $D_{p_-}=D_{A'}\cup D_{A_0}$.
We can test equality at the lower corner separately for
each of these two predecessor lists and take their union. For fixed $F$ and these positions the number of
cubes per chain tuple is $O_m((T/H)^{l-1})$ in all three cases.
For $m\ge4$, if $H<N^{1-2\tau}$ list all their points and choices of
$\beta$ as exceptions. The count at this length is at most
\[
 O_m(N^{l\tau+m-l}T^{l-1}H)=O_m(N^{m-\tau}).
\]
For longer cubes (also when $m=3$) write $H=N^{1-2\tau+x}$, $0\le x\le\tau$,
allowing constant factors at the ends. For $m\ge4$, for each cube and $A'$
classify $\beta$ by the root identifier of
$D_{A'}\cap J_{z_0}\cap P_\beta$. A value is frequent if it
occurs at least $N^{m-l-x}$ times, before imposing membership
in $F$. There are $O_m(N^x)$ frequent values because there are
at most $O_m(N^{m-l})$ possible choices of the high part
$\beta$, and each contributes to exactly one identifier.
This count does not depend on $F$. An infrequent value has
fewer than $N^{m-l-x}$ choices of $\beta$, so its matches
can be enumerated directly. This threshold provides a
tradeoff: either the number of matches with an ideal is
small or the number of different identifiers to be added
to a row description is small.
For $m\ge4$, if $D_{A'}\cap J_{z_0}\cap F$ is infrequent, list all matching
$\beta$ and all points of this cube as exceptions. The bound is
\[
 O_m(N^{l\tau+m-l-x}T^{l-1}H)=O_m(N^{m-\tau}).
\]
These are lists of the type already evaluated. They need no
$Q$. 

\paragraph{Two frequency tests for three machines.}
Here $k=3$. For the short cubes with $H<N^{1-2\tau}$,
the preceding count needs just one low member of $p$,
choosing the cutoff witness $a$ for a third-test failure.
Thus, by the same count $O(N^{l\tau+m-l}T^{l-1}H)$,
the first list bound applies. Generate these lists for every choice of
the indicated low member; a list may contain extra candidates, as soundness is guaranteed by
the ordinary Rule-2 join tests, which are still imposed. On longer cubes modify
the frequency test as follows, writing $\nu=\tau-x$.
\begin{itemize}
\item If $l=1$, use a separate value for each low member
of $p$, with frequency threshold $N^{m-l-\tau}$.
Even ignoring parent failures, at most $O(N^l)$ points
at a length times $N^{m-l-\tau}$ matches per point enter
the list for that member. This is the first list bound.
If any single low-member value is infrequent, this candidate
is covered by its first-type list. Otherwise keep a tuple of at most two frequent values on the row,
with $O(N^{2\tau})$ possibilities. Test them separately
and use their union as $Z'$. In detail, equality at the
lower corner for each low member follows from \eqref{eq:colors}
by intersecting with its descendant set. Conversely, if the
individual equalities hold then their union is the required equality.
Keep the tuple itself as the row label, so that each equality
can be checked separately.
\item If $l=2$, use one joint value for all low row members,
with frequency threshold $N^{m-l-v'}$, where
$v'=\kappa-\nu$. Since $0\le\nu\le\tau<\kappa$, the exponent $v'$ is
positive. There are at most $O(N^{v'})$ frequent
values by dividing the number of possible high parts, $O(N^{m-l})$,
by the threshold. In this case $m-l=1$, so $\beta$ is a single job. Per pair of specified positions the count of points
over the cubes including all chain choices is at most
$O(N^{l\tau}T^{l-1}H)=O(N^{l-\nu})$.
Multiplication by the frequency threshold therefore gives
$O(N^{m-\kappa})$ infrequent matches in total. Since the two prescribed row members include the necessary
low cutoff witness, this bound is independent of the remaining
maximum active member. Take the union over all these cubes at
the chosen length. These are precisely the second-type lists
evaluated above by grouping by the unique high job $\beta$.
Neither list construction uses $Q$ or a witness schedule.
\end{itemize}
For either machine-count case, at each length there are $O_m(N^l)$
cubes including all chain choices. Quadratic work for every $F,h$,
assignment of the $k-1$ positions, $\beta$ and cube costs at most
exponent $2w+1+(k-1)+m+2$. Counts of frequent values can be formed
by sorting. Expand only the cubes passing the list tests, and enumerate
only the matching high parts in the infrequent buckets.

\paragraph{The product.}
Fix the $m-k$ remaining row jobs. Fix a chain tuple, a cube
of side $H$ and a specified parent failure. Test the first
cube condition globally, the second on the column and the
third on the row, including the specified failure on its
corresponding side. The rows consist of the $k$ variable jobs and a frequent
value $Z'$ for $A'$ (or the tuple of values in the special
case). The columns are the $F$ descriptions and the generator
of $K$. A fixed $Q$ and threshold $h$ are also part of the
product specification. The common indices are $(\beta,z)$
with $z$ in the cube, of population exponent
$b=m-l+l(1-2\tau+x)$. Use the following tests.
\begin{itemize}
\item On the row and common index, test the value for
$P_\beta$, slot validity, tracing and the membership of $q$
using the row's high and low expressions apart from $F$.
Use the ordinary high part of $G$ and the low part given
by \eqref{eq:compress}. Test their combined size and feasibility.
\item On the common index and column, test $q\subseteq F$,
the equality on $J_z\setminus J_{z_0}$, the endpoint
equalities for all fixed low members of $p$, and the ordinary
tests on $K$ and the second input.
\item On the output, check $Z'=D_{A'}\cap J_{z_0}\cap F$
and use the actual output key. This last test does not
depend on the common index.
\end{itemize}
Consequently every accepted witness uses the actual gap.
Indeed the row test makes the claimed lower-corner value
equal to $D_{A'}\cap J_{z_0}\cap P_\beta$, while the
output test makes the same value equal to
$D_{A'}\cap J_{z_0}\cap F$. The column test proves
the analogous equality for $A_0$ and the equality on
$J_z\setminus J_{z_0}$. Taking unions gives
\eqref{eq:colors}. Together with the ordinary membership,
tracing and $K$ tests, this ensures that the low input
computed without $F$ is exactly its actual low part, and
its high input is the actual high part from
Section~\ref{sec:fast}. Soundness therefore follows from
the extended Rule~2, not from an assumption about the
provenance of the descriptors. All required private cases outside the
exceptional lists are included. The factor keys for the modified
low part can be tabulated independently of $Q,F$ by scanning
the jobs for each $p,q,C,h$, at exponent at most $2m+w+2$.
The test on the difference can be precomputed without $Q,p$
by scanning once per $F,h,q,H$, since $q$ determines its
chain tuple and cube at each length.

\paragraph{Scheduling the product by output size.}
Here it is useful to avoid paying for all possible times.
The actual output size is a sum of a row weight and a column
weight on every valid join. To see this, write $A_0$ for the
fixed low row jobs, $Z_0=L_{z_0}$ and
$B_0=\widehat D_{Z_0}$, $B_1=P_C\setminus B_0$.
All of $B_0$ descends from $p_-$, by the third cube test. Also $B_1\subseteq F$. Thus the low count
in the first tail is the sum of
\[
 \underbrace{|B_0\cap F\setminus R_h|+
 |D_{A_0}\cap J_{z_0}\cap F|}_{\text{column}}
 \quad+\quad
 \underbrace{|B_1\cap D_{p_-}\setminus R_h|
               +|Z'\setminus D_{A_0}|}_{\text{row}}.
\]
The disjoint regions $B_0,B_1,J_{z_0}$, restricted to low
ranks, partition the low jobs. The first is wholly covered
by $p_-$; the second is wholly contained in $F$; in the
third, membership is in the union of the descendants of
the fixed and variable low jobs. Its fixed part is counted
on the column and the remaining part on the row, where the
output equality permits use of $Z'$. Thus no job is counted
twice. The high count is obtained by excluding the
earlier high jobs, as usual. The high count is
$|Q\cap F\cap R_h|-|Q\cap\widehat P_p\cap R_h|$,
a column term minus a row term, by tracing into $q\subseteq F$.
Subtract $|K|$ on the column. All these counts can be precomputed
without enumerating output pairs. The low terms need no $Q$,
and the high terms are single-label or single-slot counts.
For instance even scanning the jobs for all $F,h,p_-$,
cubes, and one generator of $K$
costs exponent at most $2w+1+w+w+1+1=4w+3$ up to logarithms.
For row values tabulate the subtraction from $Z'$ while
enumerating representative $\beta$ and the cube. For the two-value
variant the union can instead be tabulated directly, scanning
the jobs for each cube and each pair of frequent values and
low row assignment. This needs at most exponent $2w+3$,
including the threshold.

Use bins of width $\max(1,\lfloor\Delta/4\rfloor)$ on these
two weights, allowing signed integers. Evaluate just after
the sum of lower endpoints minus one is finalized. Let $s_0$ be the sum of the lower endpoints and let $l_0$
be the bin width. On a valid join the output size is in
$[s_0,s_0+2(l_0-1)]$. Since both inputs are at least
$\Delta-1$, either input is at most
$s_0+2(l_0-1)-m-(\Delta-1)\le s_0-1$.
Thus both inputs are finalized at the specified time and
the output has not yet been finalized. Skip impossible
times and zero all factor entries that would use unfinished
inputs.
Use parts within bins. Put $\nu=\tau-x$, so $T/H$ has
exponent $\nu$. The exponent $v'$ for the number of row values is $x$ for $m\ge4$.
For $m=3$ it is $2\tau$ if $l=1$ and $\kappa-\nu$ if $l=2$. Before using parent failures take
row and column part exponents $k+v'-\delta,2w+1-\delta$.
There are $O_m(N^\delta)$ bins on each side.

A first-test failure reduces the number of cubes by a
factor $N^\nu$. A second-test failure instead reduces the
summed column population over cubes by that factor. In this
case decrease the column part exponent by $\nu$. For a
third-test failure do the same on the row side. Indeed each
assignment of the row jobs has the reduced cube count, and
at most $O_m(N^{v'})$ frequent values per cube. These
reductions apply at fixed values of the other $m-k$ row jobs.
The padded counts obey the same bounds since the padding per
cube is at most the number of bins times the reduced part size.
These lists can be formed by testing individual rows and
columns even before taking the reduction. To see the cost,
the number of cubes at one length including chain tuples is
at most exponent $m-b$, where $b\ge1$. Including the $m-k$
fixed jobs, unfiltered enumeration therefore has exponent
at most $m-b+m-k+\max(k+v',2w+1)\le 2m+2w-1$
apart from $Q,h$. Membership and parent tests use precomputed
chain cutoffs.

\paragraph{Arithmetic cost.}
The exact part sizes, exponent substitution and numerical bounds
are given in Section~\ref{sec:arithappendix}. They establish saving
at least $\sigma$ for every long-input product, including both three-machine frequency tests. A reader interested only in the structural
construction can proceed directly to the summary of the costs.

\subsection{Combining the bounds}
For reference, the table collects the guaranteed savings from
$d=8m-6$ before exponent slack. The bounds in each column
apply to all instances for that machine count. The smaller input
and its size are parameters of a join within the same algorithm.
\[
\begin{array}{lccc}
\toprule
\text{Family of products} & m=3 & m=4 & m\ge5\\
\midrule
\text{Separators} & 2/3-1/5 & 2/3-1/20 & 1/2\\
\text{Small gaps} & .425 & .50 & .50\\
\text{Short rows and prescribed jobs, remaining joins}
 & .425 & .50 & .50\\
\text{Small remaining schedules in class I} & .425 & .50 & .50\\
\text{Exceptional lists} & .425 & .50 & .50\\
\text{Products of chain intervals} & .425 & .50 & .50\\
\bottomrule
\end{array}
\]
For the last family the calculation omitted $Q,h$.
Restoring them adds $4w$ to $2m+2w-\sigma$, giving
$d-\sigma$. For the preceding four families the group count
and threshold together contribute $6w$ to $2m-\sigma$,
again giving $d-\sigma$. The calculation for small gaps that
selects thresholds jointly already counts that threshold once.

\paragraph{Consolidated fast evaluation.}
The following pseudocode is the evaluation order of the fast algorithm.
The product constructors are exactly the list and bin constructions
specified in Sections~\ref{sec:splitcost}--\ref{sec:private}; the
structural proof only establishes that their union contains sufficient
joins. Every product includes its common-index list, its factor tests,
its output tests and its scheduled cardinality.
\begin{center}\small
\begin{minipage}{.96\linewidth}\hrule\smallskip
\textbf{Algorithm 2: Fast decision at deadline $T$}\par
\begin{enumerate}[nosep,leftmargin=2em]
\item Pad and compute the transitive closure, ranks, description lists
and set dictionaries in both time directions.
\item Generate separator products using the restricted boundary lists
and bins for the smaller input (Section~\ref{sec:splitcost}).
\item Generate Rule-2 product groups: fix $Q,F$ and all but one generator
of $K$; try the two size orders and dyadic size scales.
\begin{enumerate}[nosep,label=(\alph*)]
\item Include marked products for small gaps and direct joins with
shortened rows or prescribed jobs (Section~\ref{sec:time}).
\item Include the small-tail class-I products and exceptional lists, grouping second-type lists by their single high job.
\item For the remaining class-I joins, use extracted chains, maximal
passing cubes, infrequent matches as exceptions, and the frequent-value
products (Section~\ref{sec:private}).
\end{enumerate}
\item Queue each product by its evaluation cardinality. Initialize only the
empty set to true. At the scheduled size, fill the two Boolean factors
using the finalized input flags, multiply, and apply the output tests.
For each new true entry store the product and its output indices.
\item If $\operatorname{Full}(J)$ is false, reject. Otherwise recover a
common index for every visited positive entry, recursively recover the
two inputs by Lemma~\ref{lem:reconstruction} and concatenate in the
original direction, interchanging the input schedules for a reversed join.
\end{enumerate}\smallskip\hrule\end{minipage}
\end{center}
An output produced before its own cardinality may be stored immediately,
but will be used only when its input size is finalized. All valid
products are evaluated after both input sizes and before their output
size, by the size-bin arguments. Thus the algorithm never reads an
unfinalized input flag as if it were final.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
We summarize the complete decision procedure for a trial
deadline before analyzing optimization.
\begin{enumerate}
\item If $mT<n$, reject. Otherwise pad to $N=mT$,
compute the transitive closure and a topological ordering.
Enumerate the two ideal/upset families in both directions
and build the canonical set dictionaries.
\item Generate the restricted lists of Section~\ref{sec:change}
and the groups of products of Sections~\ref{sec:splitcost}--\ref{sec:private},
including the dyadic scales, size bins, chain decompositions
and evaluation times. This step uses only the input data,
not a feasible schedule.
\item Starting with only the empty entry true, evaluate the
products in increasing cardinality as specified in
Section~\ref{sec:fast}. Check the output validity tests and
record successful decompositions.
\item Accept precisely when the entry for $J$ is true, and if
required reconstruct the list of slots.
\end{enumerate}
Sections~\ref{sec:setup}--\ref{sec:closure} give sound joins
and a decomposition. Section~\ref{sec:change} gives a sufficient
subset with the same induction on the size of the interval.
The modified joins use the same remaining sets, or split a
merged interval into its two smaller inputs. The evaluations in
Sections~\ref{sec:fast}--\ref{sec:private} use only finalized
smaller sizes and cost $O_{m,\epsilon}(N^{d-\sigma+\epsilon/2})$
per deadline, allocating the slack among rounding, arithmetic
and logarithms. Store the product and output position on the
first successful certification of each nonempty set. Scanning
the common indices of this product recovers a successful split. For each chosen slot use Lemma~\ref{lem:reconstruction}, with the
primary or local direction of that join recorded explicitly.
There are at most $N/m$ nonempty splits with multiplicity,
each accounting for a distinct slot. This reconstruction is
within the same time bound. The output list can be produced by visiting
the two children in their original-time order and writing the separating
slot between them, without copying partial lists.
Read the input once in $O(|I|)$ time. By monotonicity use
binary search on the deadline, with $N\le mn$, and delete
the padding jobs in the optimum schedule. The remaining slack absorbs the search factor. The following
subsection explicitly bounds the constants and all rounding
and logarithmic factors.
\end{proof}

\subsection{An intermediate bound from published rectangular algorithms}
We now prove Theorem~\ref{thm:published} without using the 2026
rectangular results. Merely subdividing into square products of
exponent $2.371339$ from~\cite{adw} would add at most $0.372m$ to
the exponent in Theorem~\ref{thm:main}. The actual shapes admit a
better analysis using the rectangular exponent bounds in Table~1
of~\cite{oldmm,adw}. We use the following four safe upper bounds:
\[
\begin{array}{c|cccc}
(a,b,c)&(1,1,1)&(2,1,1)&(3,1,1)&(1,1,1/2)\\\hline
\omega(a,b,c)&2.372&3.251&4.199&2.043
\end{array}
\]
The first, second and fourth entries follow by rounding upwards the
2025 bounds $2.371339$, $3.250035$ and $2.042776$; the third follows
from the 2024 bound $4.198809$. These works use asymptotic tensor
rank and apply in characteristic zero. The bit-arithmetic conversion
in Section~\ref{sec:fast} therefore applies also to these estimates.

\begin{lemma}[Combining published rectangular shapes]\label{lem:publishedmm}
For $A\ge B\ge C>0$, put
\[
 u=(2C-A)_+,\quad v=\min(B-C,C-u),\quad
 t=C-u-v,\quad z=\min(t,(A-2C)_+),
\]
where $x_+=\max(x,0)$. Then
\[
 \omega(A,B,C)\le A+B+E_{\rm pub}(A,B,C),\qquad
 E_{\rm pub}=.251C+.121u-.165v-.052z .
\]
In addition $\omega(A,B,C)\le A+B+.372C$.
\end{lemma}
\begin{proof}
The tensor product of matrix multiplication tensors multiplies their
three dimensions coordinatewise, so exponent vectors add. In
particular, weighted sums of upper-bound shapes and their exponents
remain valid, first for rational weights by taking powers and then
with arbitrarily small rounding slack for real weights. A shape
$(x,y,0)$ costs exponent $x+y$ by the entrywise outer product.

The four nonnegative weights $u,t-z,z,2v$ multiply the shapes
$(1,1,1)$, $(2,1,1)$, $(3,1,1)$ and $(1,1,1/2)$, respectively. Their sum has
dimensions $(2C-u+z,C+v,C)$. The first two coordinates are at most
$A,B$: this follows immediately from the definitions of $u,z$ and
$v$. Fill the remaining outer dimensions by a shape $(x,y,0)$.
The cost above the outer sum is obtained by adding the individual
excesses $0.372u+0.251(t-z)+0.199z+0.086v$.
Substitute $t=C-u-v$ to get the displayed expression. The last
bound in the lemma instead uses $C(1,1,1)$ and fills the remaining
outer dimensions by an outer product.
\end{proof}
For each product family, the list construction, padding and evaluation
schedule from the earlier analysis remain unchanged. Only the arithmetic
excess is replaced. In all cases below $S$ denotes the saving from $d$
\emph{before} charging the arithmetic excess; a product family with
excess $E'$ thus has exponent at most $d-S+E'$.

\paragraph{Separators.}
The four shapes, after sorting the two outer exponents, are obtained
from the pairs listed in Section~\ref{sec:splitcost} and $C=m$.
For $m=3,4$ the pre-arithmetic saving is $S=2/3$. Substituting each
pair into Lemma~\ref{lem:publishedmm} gives the following bounds
(the outer coordinates in the table are sorted).
\[
\begin{array}{c|c|c|c}
m&A&B&E_{\rm pub}\text{ at most}\\\hline
3&22/3&10/3&.629\\
3&19/3&13/3&.516\\
3&19/3&13/3&.516\\
3&16/3&16/3&.449\\\hline
4&34/3&16/3&.646\\
4&31/3&19/3&.533\\
4&28/3&22/3&.420\\
4&25/3&25/3&.344
\end{array}
\]
The repeated three-machine pair arises once in each class. For example,
for $(22/3,10/3,3)$ one has $u=0,v=1/3,t=8/3,z=4/3$,
so $E_{\rm pub}=.753-.055-.052(4/3)<.629$.
The remaining entries follow from the same formulas; the companion
script checks the exact rational bounds for all four pairs.
In particular the separator saving is at least $.038$ for $m=3$ (the first row has exact excess $943/1500$, and the other rows have smaller excess)
and greater than $.02$ for $m=4$.

For $m\ge5$ we have $\lambda=1/2$ and $S=1/2$. The ordered pairs
before or after exchanging orientations are
$(4w-.5,2w-.5)$, $(4w-1.5,2w+.5)$,
$(3w+.5,3w-1.5)$ and $(3w-.5,3w-.5)$.
Each has $A\ge2m$ and $B\ge 2m-2.5$. Hence $u=0$ and
$v=\min(B-m,m)\ge m-2.5$, so $t\le2.5$.
For the first two pairs $A-2m\ge2m-5.5\ge4.5$, so $z=t$.
For the last two pairs, $B\ge3m-4.5\ge2m$ when $m\ge5$,
so $v=m,t=z=0$. Thus in every case $z=t$, and
\[
 E_{\rm pub}\le .199t+.086(m-t)\le .086m+.2825.
\]
Subtracting the population saving $1/2$ yields total exponent
$d+.086m-.2175$.

\paragraph{Rule-2 products other than long chain products.}
The third exponent is at most one in all such products, including
small gaps, short rows, small tails and exceptional lists.
The arithmetic-free saving is at least $\sigma$ by the preceding
analysis (each previously charged excess was nonnegative). Thus
Lemma~\ref{lem:publishedmm} bounds the new excess by $.372$.
The remaining saving is at least $.425-.372=.053$ for three
machines and $.5-.372=.128$ otherwise. Directly enumerated joins
need no matrix multiplication.

\paragraph{Long chain products.}
For these products use exactly the choices of common part exponent
$b_0$ in Section~\ref{sec:arithappendix}. Here $C=b_0$, the outer
exponents are at least the two stated lower bounds $a,c$,
and $b_0\le a,c$. In bounding $E_{\rm pub}$ it suffices to use the
given lower bounds for the outer dimensions: multiplying by a shape
$(x,y,0)$ handles any additional outer coordinates without increasing
excess. Use $A=c,B=a$ for the following table. Whenever $A\ge2C$, $u=0$; dropping the nonpositive $-.052z$ term gives the conservative upper bound $.251C-.165\min(B-C,C)$. In the two remaining cases the term $.121u$ is also bounded explicitly.
\[
\begin{array}{l|c|c}
\text{Case}&S=b_0-1-v'+\nu&\text{upper bound on }E_{\rm pub}\\\hline
m\ge4,\ k=3&.5&.337\\
m=4,\ k=2&.5+.5x&.251+.6275x\\
m=3,\ g\text{ smaller},\ l=1&.5225&.457\\
m=3,\ g\text{ smaller},\ l=2&.4264&.336\\
m=3,\ u\text{ smaller},\ l=1&.62&.549\\
m=3,\ u\text{ smaller},\ l=2&.46&.343
\end{array}
\]
For $k=3,m\ge4$, $C=1+2x\le2$ and $B-C\ge1$, so the bound is
$.251(2)-.165=.337$. For $k=2,m=4$, $C=1+2.5x$, drop the
$v$-saving; $S-E_{\rm pub}\ge .249-.1275x\ge .18525$.
For three machines substitute the four limiting shapes in
Section~\ref{sec:arithappendix}; here $C=b$, $A=c$, $B=a$.
In the first row for $m=3$ we have $C\le2.5075$,
$u=(x-.2355)_+\le.257$, and $v=1.2355$. Thus
$E_{\rm pub}\le .251(2.5075)+.121(.257)-.165(1.2355)=.456622$.
For the second row $C\le2.015$, $u=0$ and $v\ge1.03$, so
$E_{\rm pub}\le .251(2.015)-.165(1.03)=.335815$.
For the third row $C\le2.54$, $u=.07+x\le.53$, $v=.93$;
the bound is $.251(2.54)+.121(.53)-.165(.93)=.54822$.
For the fourth row $C\le2.08$, $u=0$, $v\ge1.09$,
giving $.251(2.08)-.165(1.09)=.34223$.
In each case the negative term $-.052z$ was omitted. The savings
are all greater than $.038$ for $m=3$ and $.02$ for $m\ge4$.

\begin{proof}[Proof of Theorem~\ref{thm:published}]
The preceding three calculations bound the arithmetic cost of every
product family with the published rectangular bounds. The separator
family and the Rule-2 families exhaust the accelerated algorithm.
For $m=3$ the smallest guaranteed saving is at least $.038$, and for
$m=4$ it is at least $.02$. For $m\ge5$ the separator bound is
$d+.086m-.2175$, which is larger than $d$; the other families
have exponent below $d$. All list-generation and set-operation
bounds, as well as binary search and reconstruction, remain valid.
The rational interpolation, exponent rounding and exact arithmetic
can be handled with arbitrarily small positive slack in the same
way as in Section~\ref{sec:parameter-dependence}, using the published
rank bounds in place of \eqref{eq:omega}. This proves the theorem.
\end{proof}
The resulting three-machine exponent is $17.962+\epsilon$ rather than
$18.691+\epsilon$ from the square-only comparison. The four-machine
exponent is $25.98+\epsilon$ rather than $26.988+\epsilon$. No claim
that the published-rectangular analysis is optimal is made.

\paragraph{Space and reconstruction.}
The time analyses count the generation, writing and reading of all
records, matrices and set identifiers. An implementation may retain
all generated records, the table entries and one witness pointer
per true entry, using no more words than the number of elementary
operations that write them. Recursive multiplication can allocate
its working arrays when first written and release them at the end
of the product. The search over formulas uses at most its own time
bound in space. Thus the fast algorithm uses
$O(|I|)+O_{m,\epsilon}(n^{8m-6-\sigma_m+\epsilon})$ words, a conservative
space bound.

It is useful to distinguish the number of distinct true entries
of the dynamic program from the storage for auxiliary data.
Recall that $d=8m-6$, $w=m-1$ and that $\lambda=2/3$ for
$m=3,4$ and $\lambda=1/2$ otherwise. By the population bound in
Section~\ref{sec:splitcost}, all restricted Rule-1 output pairs
together number $O_m(N^{d-\lambda})$ up to logarithmic factors.
For Rule~2, the output depends only on the joint data
$Q,F,K$, the rank threshold and the row slot (or its shortened
description). As shown in Section~\ref{sec:fast}, there are
$O_m(N^{6w+m+1})$ such choices; including the direction and the
constant number of roles of the slot jobs does not change this
bound. Since $6w+m+1=7m-5<d-\lambda$ for $m\ge3$, the number of
distinct nonempty job sets ever certified is at most
$O_m(N^{d-\lambda})$ up to logarithmic factors.

A sparse table can therefore retain just the true entries and
one witness pointer per entry, as well as deduplicate deferred
certificates by their output identifiers. This counts table
records, not the storage needed to construct their identifiers.
Products scheduled at a given evaluation size can be evaluated
one after another and their temporary arrays discarded; a
successful output retains its decomposition or a reference to
the product description. This does not by itself establish the
same space bound for the complete algorithm: the canonical set
dictionaries, the descriptions of products at future sizes,
and the storage for an individual product must also be bounded.
We retain the conservative word-space bound above.

For a given deadline the saved root pointer recursively determines
its two children and inserted slot. The two child sets partition the
remaining jobs; hence at most $T$ inserted slots are visited, and
no job is reconstructed twice.

\subsection{Dependence on the fixed parameters}\label{sec:parameter-dependence}
The algorithm uses fixed-shape rectangular bilinear formulas
and a finite number of rational approximations to shape
parameters. We now specify the constant in the running time
in terms of a finite, terminating search. No quantitative
base-size bound for the general rectangular multiplication theorem
is assumed.

Write $k_0=k_\epsilon$ and put $\xi=1/(16k_0)$,
$D=10^{12}m^8 k_0$. Use the rational grid
\[
 \mathcal S=\{(a,b,c):a,b,c\in
 \{j/D:D/2\le j\le (8m+1)D,\ j\in\mathbb Z\},
 \ a,b\ge c\}.
\]
All shapes in the time analysis, after permuting dimensions,
have coordinates in $[1/2,8m]$. To implement the powers of
$N$ that depend on $\delta,x$, first locate these parameters
between consecutive multiples of $1/D$ by comparisons of
integer powers. For each shape, round its coordinates upwards
to grid points at distance at most $10/D$ from the original
coordinates, adding padding if necessary. The expressions for
part exponents are affine functions of these parameters, with
slopes of absolute value at most $m+2$; if needed, locate the
parameters on the finer grid of mesh $1/(mD)$ first. In
particular the final error in any part exponent is at most
$10/D$. The case tests involving the exact rational cutoffs
can use comparisons of integer powers directly. Rounding
dimensions upward preserves coverage of every product.

Here is a quantitative bound on the rounding loss. Write
$E(a,b,c)=((a+b)c-ab)_+^2/(4abc)$, where $r_+=\max(r,0)$.
On the cube $[1/2,8m+1]^3$, the numerator before squaring
has absolute value at most $3(8m+1)^2$, each of its partial
derivatives has absolute value at most $2(8m+1)$, and
$4abc\ge1/2$. Differentiating $E$ on the regions where
the positive part is zero or nonzero shows that every
partial derivative is bounded by $10^7m^4$ in absolute
value (use also $1/a,1/b,1/c\le2$). The positive-part
square is differentiable at zero. Thus changing all three
coordinates by at most $10/D$ changes $a+b+E$ by at
most $3\cdot10^8m^4/D<\xi$. The exponent counts outside
a matrix multiplication are sums of the part exponents and
population exponents; the explicitly displayed counts have
fewer than $100m$ terms of this size. Their rounding losses
are also less than $\xi$. Sorting the shape coordinates
does not increase the maximum rounding error. Hence these
roundings can be covered by $2\xi$ in the exponent.

For each rational shape $(a,b,c)\in\mathcal S$, let
$\theta(a,b,c)=a+b+E(a,b,c)$. Define $B_*(m,k_0)$
by the following search. For $h=2,3,\ldots$, test, for every
shape in $\mathcal S$, whether some integer base
$2\le B\le h$ with $B^a,B^b,B^c$ integral has a rational
bilinear formula of rank at most $B^{\theta(a,b,c)+\xi}$,
whose coefficient numerators have absolute values at most
$h$ and whose positive denominators are at most $h$.
Enumerate all such coefficient arrays and verify every
coefficient of the output polynomials using exact arithmetic.
The tests for any $h$ are finite, and the rank bound in
\eqref{eq:omega} implies that they eventually all succeed,
by taking sufficiently large perfect power bases. Let $B_*$
be the first successful $h$.

Set $U=D+m+k_0+B_*$ and define
\begin{equation}\label{eq:explicit-f}
                 f(m,k_0)=2^{U^{10000m}}.
\end{equation}
This very generous bound includes the preprocessing needed
to find the formulas themselves. For clarity we justify its
size. At a search step $h$, the three dimensions are bounded
by $h^{8m+1}$, and the rank by $h^{24m+4}$, since the elementary
matrix product has rank at most $B^{a+b+c}$. Each of the
three arrays therefore has at most $h^{40m+6}$ entries,
and each rational coefficient has at most $(2h+1)h$
representations. There are at most $((8m+1)D)^3$ shapes.
Clearing denominators by forming their product increases
the bit length by at most the number of array entries
times $O(\log(h))$. Verifying all coefficients by ordinary
integer arithmetic, including tests of rational powers
by raising to a common denominator, takes a polynomial
in $U^{O(m)}$ operations per array. For the rational
powers the denominators are bounded by a polynomial in
$D,m,k_0$. In particular the enumeration and verification
over all bases, ranks, arrays, shapes and steps through $B_*$
are bounded by $2^{U^{500m}}$ bit operations.

For any found formula, clearing denominators and applying
it recursively on padded blocks as in Section~\ref{sec:fast}
gives products of base size parameter $x$ in
$O(U^{500m}x^{\theta+2\xi})$ word operations. To see the
slack, the rank is at most $B^{\theta+\xi}$ and the linear
work at each recursive level is bounded by a constant
times the number of scalar matrix entries. Summing over
$O(\log(x))$ levels costs at most an additional $x^\xi$
times a constant depending on $k_0$. The coefficient arrays
have fixed size and their integer coefficients after scaling
have at most $U^{100m}$ bits. Each recursive level
increases the length of an intermediate number by at most
$O(U^{100m})$ bits. Consequently every intermediate integer has $O(U^{200m}\log(n))$
bits. On the word RAM, represent it by $O(U^{200m})$ words of
$O(\log(n))$ bits, rather than a single unusually long word.
Addition and ordinary multiplication on these fixed-length arrays
cost $O(U^{400m})$ word operations (schoolbook multiplication).
The same representation handles the grid comparisons, with at
most $O(U^{1000m})$ words. The resulting additional polynomial
factor in $U$ is absorbed by $2^{U^{500m}}$. Ordinary addresses of
polynomial-size tables require only $O_m(\log(n))$ bits, not a
word length depending on the formula search.

All other constants arise from enumeration of tuples of at
most $O(m)$ jobs or null symbols, the fixed role choices
of slots and generators, rounding part sizes and the
elementary set and list operations described in the proof.
For example at most $m!$ orderings of the members of a
slot need be considered, and the number of possibilities for
all role choices, set sizes and axes per group is bounded
by $2^{1000m^2}$. The grid has size polynomial in $D,m$.
The number of powers of two for a size scale or chain
length is $O(\log(N))$ each, the covering estimate adds
a logarithmic factor and the balanced dictionaries and
sorting contribute at most logarithm-squared costs per
operation. Even charging extra logarithms for the rank
scans, integer comparisons, bin formation and deadline
search, these factors are covered by $(\log(N))^{20}$.
Integer powers with denominators bounded by $O(mD)$
can be computed by repeated squaring with multiword integers of
$O_{m,k_0}(\log(n))$ bits in the representation just described.
Thus the remaining nonlogarithmic factors are covered by
$2^{U^{500m}}$.

Finally $N\le mn$, and for $n\ge2$,
$\log(mn)\le(1+\log(m))\log(n)$.
Using the maximum of $t^{20}e^{-t/(4k_0)}$ for $t\ge0$
gives
\[
 (\log(n))^{20}\le
 \left(\frac{80k_0}{e\ln2}\right)^{20}n^{1/(4k_0)}.
\]
The slack $2\xi$ for rounding plus $2\xi$ for arithmetic
and $1/(4k_0)$ for logarithms totals $1/(2k_0)\le\epsilon$.
The remaining constants, including the conversion from $N$ to
$n$ and the formula search, are dominated by \eqref{eq:explicit-f}
with an absolute constant in the outer $O$-notation.
This completes the proof of the parameter dependence.
The expression \eqref{eq:explicit-f} is a computable function,
not an elementary closed-form estimate in $m,1/\epsilon$.
The existence of a terminating search does not show that the
resulting function is non-elementary. We simply do not establish
an elementary upper bound on the search parameter $B_*$.

More precisely, suppose one has a quantitative rank construction
for every shape of the finite grid $\mathcal S$ with the
allowed rank slack $\xi$. Suppose it gives a base of size at most
$H(m,k_0)$ and rational coefficients whose numerators and positive
denominators have binary length at most $L(m,k_0)$, uniformly over
the grid. Then the search succeeds by
$h=\max\{2,H(m,k_0),2^{L(m,k_0)}\}$. If both $H$ and $L$
have elementary upper bounds in the parameters, the same is true
of $B_*$ and hence of~\eqref{eq:explicit-f}. This observation
requires bounds on exact rational formulas (or bounds on the
size and coefficient growth of a conversion to such formulas),
not just an asymptotic rank exponent. A constructive version
could also provide the formulas directly instead of enumerating
the arrays. We do not assume any such quantitative bounds in
this paper.

For Theorem~\ref{thm:published}, the same definition gives an explicit
computable function $f_{\rm pub}(m,k_0)$: in the search for $B_*$ replace
$\theta(a,b,c)$ by $a+b+\min\{.372c,E_{\rm pub}(A,B,c)\}$, where
$A=\max(a,b)$ and $B=\min(a,b)$. Denote the first successful search bound
by $B_{\rm pub}$ and use $U_{\rm pub}=D+m+k_0+B_{\rm pub}$ in
\eqref{eq:explicit-f}. This search terminates by
Lemma~\ref{lem:publishedmm}. The maximum, minimum and affine expressions
in that lemma are Lipschitz continuous; in particular each of $u,v,t,z$
changes by at most ten times the maximum change in $a,b,c$. The
published exponent therefore changes by at most twenty times that
maximum change, so the same grid and rounding allowance suffice.
All arithmetic and enumeration estimates above apply unchanged.
The same sufficient quantitative conditions for an elementary
estimate apply to $B_{\rm pub}$ and $f_{\rm pub}$.

\section{Numerical details for the long-input products}\label{sec:arithappendix}
The structural proof and the enumeration of product factors do not
use these numerical choices. This section verifies the final choice
of part sizes. 
For three machines the new two frequency thresholds permit taking the
entire common-index list as one part. We show the numerical margins
explicitly, because the improvement is small.

\paragraph{Arithmetic check.}
The following calculation concludes the analysis; its purpose
is solely to bound the number of arithmetic operations.
We have fixed the structural tests and the time of each
product. The only remaining choices are its part sizes.
Use a common part exponent $b_0\le b$, splitting the
common dimension and taking a Boolean union. Put
\[
 a=k+v'-\delta-\nu,\qquad c=2w+1-\delta-\nu .
\]
These are lower bounds on the actual outer part exponents.
Choose $b_0\le a,c$. Bound the excess $E$ in \eqref{eq:omega}
using $a,c$ since increasing an outer exponent cannot increase
it. This follows also by writing twice its square root as
\[
 \max\{0,\sqrt{b_0c/a}+\sqrt{b_0a/c}-\sqrt{ac/b_0}\}.
\]
For each common-index part the rectangular theorem bounds the
cost by the product of the two outer dimensions times
$N^E$, up to exponent slack. Partitioning the common indices
uses $O(N^{b-b_0})$ parts. There are $O_m(N^{m-b})$
cubes and chain choices, and $O_m(N^{m-k})$ choices of
fixed row jobs. The row population bound is $N^{k+v'}$,
the column population bound $N^{2w+1}$, and the parent
failure saves $N^\nu$ from one of these three counts.
Multiplying these factors, the cost apart from $Q,h$ has
exponent at most
\begin{align*}
 &(m-b)+(m-k)+(k+v')+(2w+1)-\nu+(b-b_0)+E\\
 &\hspace{35mm}=2m+2w-(b_0-1-v'+\nu-E).
\end{align*}
Here we use the parent saving just once. The products include
the cost of reading both factors and taking the Boolean unions.
We verify $b_0-1-v'+\nu-E\ge\sigma$ using the largest
$\delta$ for the relevant range. The lower bound
$b\ge1+w(1-2\tau+x)$ follows from $l\le w$.

\begin{itemize}
\item For $m\ge4$ with $k=3$ take $b_0=1+2x$.
We have $a\ge2+2x,\ c\ge6+x$. The inequality
$ac\ge(a+c)b_0$ is weakest at these lower bounds, since
$a,c\ge b_0$. At the lower bounds, the difference equals
$4-5x-4x^2\ge1/2$ for $0\le x\le1/2$.
Hence $E=0$, and $b_0-1-v'+\nu=1/2$.
\item For $m=4$ and $k=2$ take $b_0=1+2.5x$.
Use $a=1.25+2x$, $c=6.25+x$. Then $b_0\le a$.
Replace $c$ by $6.25$ in the excess. Then
$(a+6.25)b_0-6.25a=-.3125+8.25x+5x^2$.
Hence $E\le x/2$ since
\[
  2a\cdot6.25 b_0-x(8.25+5x)^2
    =15.625-4x-20x^2-25x^3>0
\]
on $[0,.5]$. This leaves a saving of $1/2$.
\item For three machines take $b_0=b$. The limiting
dimensions and the savings before excess are as follows.
In each row $0\le x\le\tau$. For example, in the second row
$\tau=.4925$, $\delta\le.242$, $v'=\kappa-\nu$, and
$\nu=.4925-x$. Consequently
$a=3+.5886-.242-2(.4925-x)=2.3616+2x$ and
$b=1+2(1-2(.4925)+x)=1.03+2x$. The pre-arithmetic
saving is $b-1-v'+\nu=.4264$. The other rows are obtained
by exactly the same substitutions, using $v'=2\tau$ for $l=1$.
\[
\begin{array}{cc|ccc|cc}
\text{smaller}&l&a&b&c& b-1-v'+\nu&E\text{ at }x=\tau\\\hline
g&1&3.2505+x&2.015+x&4.2655+x&.5225&<.070\\
g&2&2.3616+2x&1.03+2x&4.2655+x&.4264&<.0013\\
u&1&3.01+x&2.08+x&4.09+x&.62&<.131\\
u&2&2.25+2x&1.16+2x&4.09+x&.46&<.023
\end{array}
\]
In each case $b\le a,c$ and the endpoint maximizes the excess.
Indeed write $a=b+A$, $c=b+B$ with $A>0$ constant and
$B>0$ nonincreasing. The positive square root of the excess is
\[
 \frac{\sqrt b}{2}\,
 \frac{(1-AB/b^2)_+}{\sqrt{(1+A/b)(1+B/b)}} .
\]
Every factor is nondecreasing: $b$ increases, $A$ is fixed, and
$B$ is positive and nonincreasing. Thus $AB/b^2$, $A/b$ and $B/b$
are nonincreasing, which proves the endpoint bound without sampling.
The endpoint excesses can be checked directly by substituting the
rational constants into \eqref{eq:omega}; their respective upper
bounds are shown in the final column. In the tightest row the
saving is greater than $.4264-.0013=.4251>.425$.
The other rows give savings above $.4525$, $.489$ and $.437$,
respectively. This proves the claimed saving for $m=3$.
\end{itemize}
All choices depending on $x$ admit the same rational rounding
as those depending on $\delta$. All decimals in the analysis
are rational numbers, not numerical approximations.
In particular the inequalities here have been estimated by
rational endpoint bounds. For the zero-excess cases the
inequality is non-strict; rounding dimensions may introduce
a positive excess, but this will be covered by the explicitly
allowed exponent slack.

\subsection{Summary of the numerical constraints}
The table below gives representative constraints that determine the
cutoffs; $E(a,b,c)$ is the excess in \eqref{eq:omega}. Decimal values
are exact rationals. For the zero-excess cases the algebraic
criterion $ab\ge(a+b)c$ applies. For strict bounds the accompanying
script checks rational interval enclosures, not just sampled points.
\begin{center}\small
\begin{tabular}{@{}p{.34\linewidth}p{.47\linewidth}@{}}\toprule
Range or constant & Constraint used\\\midrule
Separator: $\lambda=2/3$ ($m=3,4$) & $E<1/5$ for $m=3$, $E<1/20$ for $m=4$\\
Separator: $\lambda=1/2$ ($m\ge5$) & $(4w-1/2)(2w-1/2)\ge(6w-1)(w+1)$\\
Small gap, $m=3$, $\delta\ge.242$ & $2\delta-\delta^2\ge .425436>.425$\\
Small gap, $m\ge4$, $\delta\ge1/4$ & $2\delta\ge1/2$\\
Small tail, $m=3$, $\delta\in[.45,.49]$ & $E(2-\delta,3-2\delta,1)<.02$\\
Small tail, next two ranges & $E<.04$ on $[.49,.55]$; $E<.09$ on $[.55,.715]$\\
Small tail, $\delta>.715$ & $2\delta-1>.43$\\
First-type exceptional list, $g$ smaller & $\tau=.4925$, excess/time loss at most $.0675$\\
First-type exceptional list, $u$ smaller & $\tau=.46$, $E<.013$ up to $.45$\\
Second-type pooled lists & $\kappa=.5886$ or $.62$; loss below $.1636$ or $.182$, respectively\\
Long products, $m=3$ & four endpoint excesses in the preceding table\\\bottomrule
\end{tabular}
\end{center}
For example, the first separator pair for $m=3$ is
$(22/3,10/3,3)$. The positive numerator before squaring equals
$32-220/9=68/9$, and the denominator is $4(22/3)(10/3)3=880/3$.
The excess is therefore $4624/23760<1/5$. For $m\ge5$, put $w=m-1$;
the difference in the second row equals $2w^2-8w+5/4$, positive at
$w=4$ and increasing thereafter. This gives zero excess.
For the small-gap cutoff, $.242$ gives
$2(.242)-(.242)^2=.425436$, and the function $2d-d^2$ increases
for $0\le d\le1$. For the tight cases in the long-input calculation
we use the polynomial inequalities proved above. The verification
script bounds a strict excess on a rational interval $[x_0,x_1]$ as
follows: if $a_0\le a\le a_1$, $b_0\le b\le b_1$ and
$c_0\le c\le c_1$ with $c$ the smallest, then
\[
 E(a,b,c)\le \frac{\max\{(a_1+b_1)c_1-a_0b_0,0\}^2}{4a_0b_0c_0}.
\]
Both numerator and denominator were bounded in the required directions;
the script checks every subinterval covering the stated range and every
possible choice of smallest coordinate where their ranges overlap.

\section{Small-instance verification and notation}\label{sec:checks}
\subsection{Independent computation of the direct dynamic program}
We implemented both rules of Algorithm~1 using bit masks for job sets.
In the test implementation entries are evaluated recursively on demand
and memoized, which is equivalent to increasing-cardinality evaluation
because each child has strictly fewer jobs than its parent. The code
enumerates the unrestricted description families, not the lexicographic
witness schedules. It uses a necessary height test: a chain of more than
$|W|/m$ jobs prevents a full schedule of $W$. This pruning follows
from strict precedence and is independent of the structural proof.

For comparison we implemented a separate exhaustive algorithm. For a
remaining job set $W$, it computes all jobs of $W$ with no predecessor
in $W$, tries every $m$-element subset of them as the first slot,
and recursively tests the remaining jobs. The empty set succeeds. This
algorithm is correct because every first slot consists of minimal jobs;
conversely any schedule of the remaining jobs can follow such a slot.
It does not use either description family. The reference result is not
used to prune the tested dynamic program.

With $m=3$ we tested five independent random graphs for each of
$N=6,9,12,15$, with edge probabilities $0,.12,.28,.5,.75$ and a fixed
seed. Edges occur only from smaller to larger job indices. The two
algorithms agreed on all 20 test instances (9 feasible and 11
infeasible). We also tested the instance in which all other jobs
precede a single final job, for $N=6,9,12$. Its height is only two but
it is infeasible at $T=N/3$: the final slot can contain only the final
job after all others have finished. The two methods agreed on all
three instances. These latter tests exercise the join enumeration
rather than rejection by the chain-length test. The tests include
successful Rule-2 joins, in particular on the random graphs with
$N=9,12,15$.

Each successful test also stores the two children, inserted slot
and direction. The reconstruction routine implements
Lemma~\ref{lem:reconstruction} and independently checks the sizes
of its slots, job multiplicities, and every precedence relation.
The companion files \texttt{verify\_unit\_jobs.py} and
\texttt{verification\_results.txt} record the code and results;
\texttt{check\_unit\_job\_constants.py} and \texttt{check\_published\_mm.py} check the numerical inequalities, including the pooled-list and two-frequency bounds.
The regression tests also exercise a reversed join with a nontrivial
child and mixed directions in nested joins. These experiments do not
prove completeness on untested instances.

\subsection{Targeted checks of the reductions in Part II}
We also tested local identities and filters from the accelerated
algorithm. For these checks we constructed small precedence orders
satisfying the relevant local premises, represented all job sets
explicitly, and compared the reduced expressions with the unreduced
ones. The tests use fixed seeds.

\begin{itemize}
\item \emph{Class II.} Three examples of 18 jobs each exercise
the merging of consecutive gaps, a change to the threshold at an
anchor job, and the deletion of a low-ranked job in a shortened
row. The tests compare the old and new tail sets, check the
disjoint partition of the remaining jobs, and test the partition
with two choices of the excluded set $K$ in each example.
\item \emph{Class I.} In 120 small precedence orders with one or
two designated chains, we check the private-successor compression
test, comparability and lower-corner conditions, and the identity
that separates the low-job counts. The 451 tested cube points
include 309 positive and 142 negative compression tests.
\item \emph{Pooled lists and size bins.} In 35 small precedence
orders we compare the locally admissible joins with the joins
covered by the pooled lists, checking that the required common
indices are retained. The checks cover 280 pooled groups and
7,867 joins, including 5,562 with the gap smaller and 2,305 with
the remaining tail smaller. For each of these joins we also check
the size-bin and evaluation-size inequalities.
\end{itemize}

All these checks succeeded. The companion program
\texttt{verify\_part\_II.py} and the file
\texttt{part\_II\_checks.txt} specify the fixtures, tested
assertions and results. These are local checks of the identities
and candidate coverage under the stated premises, not an
implementation of the global block construction, the lexicographic
normalization or the full accelerated dynamic program. In
particular, no claim of an end-to-end computational verification
of Part II is made.

As an additional arithmetic check, the script
\texttt{check\_full\_intervals.py} verifies eleven of the
three-machine exponent inequalities over their entire rational
parameter intervals. If the two outer exponents are $a,b$ and
the common exponent is $c$, a saving $S$ before multiplication
suffices if
\[
  4abc(S-\sigma_3)-((a+b)c-ab)^2\ge0
\]
where $(a+b)c-ab>0$, and $S\ge\sigma_3$ otherwise.
The script converts these polynomials to the Bernstein basis on
rational subintervals. Nonnegative coefficients certify
nonnegativity throughout the subinterval, since the basis
polynomials are nonnegative there. It uses exact rational
arithmetic and verifies a covering of every stated interval.
All eleven checks succeeded. The analytic proofs in the
manuscript, rather than the tests, establish the running times.

\subsection{Notation and terminology at a glance}
\begin{center}\small
\begin{tabular}{@{}p{.28\linewidth}p{.64\linewidth}@{}}\toprule
Symbol & Meaning\\\midrule
$n,m,T,N,|I|$ & Original jobs, machines, trial deadline, padded jobs $mT$, input length\\
$P_C,D_C$ & Strict predecessors and successors of members of $C$; hats include $C$\\
$\rho,R_h$ & Topological rank and jobs of rank at least $h$\\
$a,b,A,B$ & Boundary slots and their supports (one job omitted)\\
$v,\Lambda,\Xi$ & Separating slot and its intersections with $Y$ and $X$\\
$Q,V,F,K$ & Upset, ideal, local ideal, excluded future portion of $F$\\
$p,q,G$ & Consecutive recorded boundaries and the gap between them\\
$h,j_h$ & Old threshold and job of rank $h$\\
$T_h(p)$ & Future portion of $F$, including $K$, selected by the row\\
$g,u$ & Numbers of jobs in gap and remaining input\\
$w,d,\sigma,\lambda$ & $m-1$, $8m-6$, target saving and separator population saving\\
$\Delta,\delta$ & Size-bin width and exponent of $N/\Delta$\\
$\tau,\kappa$ & Chain parameter, second-type exceptional-list saving\\
$k,l,H,x$ & Variable row count, low chain count, cube side length, its exponent offset\\
$\beta,z,z_0$ & High members of common slot, point in cube, lower corner\\
$A',A_0,Z'$ & Variable/fixed low row members, lower-corner identifier\\
$E,b_0,\nu,v'$ & Arithmetic excess, common part exponent, parent-failure saving, row-label exponent\\
$D,B_*,U$ & Rational grid denominator, terminating search bound, constant in parameter bound\\\bottomrule
\end{tabular}
\end{center}
\noindent An \emph{active} boundary contains at least one high job in $Q$;
a \emph{passing} slot covers every future small job of $F$ by its
successors. A \emph{trace} is a sequence of slots selected by successive
exceptions to this test. A \emph{block} merges consecutive original
moves, preserving all jobs. A \emph{private successor} of a low slot
member descends from it and from no other low slot member. A \emph{mark}
is a designated slot job used to constrain lists, or a labeled trie
branch in the counting lemma (these are separate uses). A \emph{cube}
is the product of equal-length intervals on different chains; a
\emph{frequent value} is a lower-corner identifier represented by
at least the specified number of high-slot choices. See the reversal
dictionary immediately before the separator lemma.

\section{Conclusions and open problems}\label{sec:conclusion}
We have given a deterministic exact algorithm for scheduling unit jobs
with arbitrary precedence constraints on a fixed number $m\ge3$ of
identical machines. Theorem~\ref{thm:direct} establishes a purely combinatorial linear exponent $9m-5$ with a logarithmic factor. The basic structural result is that two boundary slots,
a rank threshold and at most $6(m-1)-1$ further job indices
suffice to represent the intervals needed by the recursion.
The additional reductions use shorter descriptions or smaller
lists of boundary slots, in different ways on the two sides
of a separating slot. Grouping the Boolean products yields
a running time of
$O(|I|)+O_{m,\epsilon}(n^{8m-6-\sigma_m+\epsilon})$ for each fixed $\epsilon>0$,
where $\sigma_3=17/40$ and $\sigma_m=1/2$ for $m\ge4$,
including $O(|I|)+O_\epsilon(n^{17.575+\epsilon})$ for three
machines. The published rectangular algorithms alone give the
intermediate exponents $17.962+\epsilon$ and $25.98+\epsilon$ on
three and four machines, respectively, and the bound in
Theorem~\ref{thm:published} for all fixed $m\ge5$.

Several questions remain. What is the smallest possible dependence
of the exponent on $m$? Can one obtain a smaller exponent
for three machines? Can the running time of
Theorem~\ref{thm:main} be achieved by a combinatorial algorithm
without fast matrix multiplication? How close are the achievable
running times to conditional lower bounds?

\paragraph{Funding.}
Funded by the Deutsche Forschungsgemeinschaft (DFG, German Research
Foundation) -- Project number 453769249,
\href{https://gepris.dfg.de/project/453769249/8?lang=en}
{\emph{Fine-grained complexity and algorithms for scheduling and packing}}.

\paragraph{AI Use.}
The author worked on the scheduling problem since September 2026
and obtained a polynomial-time algorithm with running time
$f(m)n^{O(m^2)}$. He conjectured that the exponent could be reduced
to a linear function of $m$. In this work, attempts using Astra 6.2
did not achieve such a running time, whereas Astra 6.3 helped
design an algorithm with running time $f(m)n^{O(m)}$.
AI assistance was also used in developing the subsequent improvements
and in writing and editing the manuscript.
The AI assistance included developing proof ideas, drafting arguments,
checking numerical bounds, writing the small-instance verification code,
and revising the exposition. Computational checks described in this
paper are sanity checks and do not replace the mathematical proofs.

\end{document}